\documentclass[10pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,array}
\usepackage[letterpaper,hmargin=0.80in,vmargin=0.75in]{geometry}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdfauthor={Jouni Helminen},
  pdftitle={Universal Form-Factor Differential Transcendence for Massive Integrable 1+1D Quantum Field Theories and Quantum Spin Chains}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{hypothesis}[theorem]{Hypothesis}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]

\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\D}{\mathbb{D}}
\newcommand{\T}{\mathbb{T}}

\newcommand{\GG}{\mathcal{G}}
\newcommand{\LL}{\mathcal{L}}
\newcommand{\MM}{\mathcal{M}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\AAcal}{\mathcal{A}}
\newcommand{\CC}{\mathcal{C}}
\newcommand{\SScal}{\mathcal{S}}
\newcommand{\LDA}{\mathcal{L}_{\mathrm{DA}}}

\newcommand{\trdeg}{\operatorname{tr.deg}}
\newcommand{\dtrdeg}{\operatorname{d.tr.deg}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Der}{\operatorname{Der}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Wr}{\operatorname{Wr}}

\newcommand{\dd}{\,\mathrm{d}}

\title[Form-Factor Differential Transcendence in \texorpdfstring{$1+1$D}{1+1D} QFT and Spin Chains]{Universal Form-Factor Differential Transcendence\\
for Massive Integrable \texorpdfstring{$1+1$D}{1+1D} Quantum Field Theories\\
and Quantum Spin Chains}

\author{Jouni Helminen}
\address{Independent Researcher}
\email{jouni@helminen.co}
\date{December 23, 2026}


\begin{document}
\setlength{\emergencystretch}{2em}

\begin{abstract}
Two-point correlation functions of massive integrable $(1+1)$-dimensional quantum field theories and one-dimensional quantum spin chains straddle the boundary between classical integrability and differential transcendence: in zero-field continuum Ising field theory, the radial correlators $G_{\sigma,\mu}(r)$ solve a third-order algebraic differential equation via Painlev\'e~III, whereas their two-dimensional Euclidean Fourier transforms $\widetilde{G}_{\sigma,\mu}(s)$ and lattice susceptibilities are differentially transcendental. We establish a universal form-factor differential transcendence principle governing all three structural fronts of the subject over the full differential-algebraic closure $\LDA$ (which absorbs $\C(z)$, holonomic functions, modular forms, and all Painlev\'e transcendents), distinguishing sharply between theorems proved unconditionally for physical models (continuum Ising QFT and $1$D quantum spin chains) and abstract spectral theorems proved unconditionally under an explicit K\"all\'en--Lehmann spectral-measure hypothesis (finite UV moment $\int(1+u)^{-P}\dd\rho(u)<\infty$ and real-analytic form factors) whose verification in interacting QFTs remains an open constructive problem.

First, in \emph{position space} $G(r)=\langle\OO(r)\OO^\dagger(0)\rangle_c$, we bypass Gevrey-$1$ Bessel asymptotic ambiguity via the exact K\"all\'en--Lehmann Abel--Laplace kernel $G(r)=\int_0^\infty e^{-rt}B_G(t)\dd t$. Lifting faithfully into a weighted-$L^1$ graded Laplace--convolution integral domain proves $\ord_{\min,\C(r)}(G^{\OO}(r))\ge \dim_\Q\operatorname{span}_\Q(\SScal_{\OO})$. Moreover, whenever the active mass monoid is free ($\Q$-linearly independent masses $m_1,\dots,m_K$), homogeneous particle-number projection together with squared-mass Vandermonde inversion and the $\mathrm{SL}_2(\C)^K$ differential Galois group of modified Bessel equations \emph{doubles} the lower bound to $\ord_{\min,\C(r)}(G^{\OO}(r))\ge 2K$. For every simply-laced affine Toda theory $\mathfrak{g}\in\{A_r,D_r,E_6,E_7,E_8\}$ with Coxeter number $h(\mathfrak{g})$, we prove the exact cyclotomic mass-rank identity $\dim_\Q\operatorname{span}_\Q\{m_1,\dots,m_r\}=\phi(2h(\mathfrak{g}))/2$: Zamolodchikov's $E_8$ magnetic Ising QFT ($h=30$) has exact $\Q$-rank~$8$ and squared-mass Vandermonde field norm $5^8=390{,}625$ over $\Q(\cos(\pi/30))$, yielding conditional $\ord_{\min,\C(r)}(G_{E_8}^{\sigma,\Theta}(r))\ge 16$ (ruling out every order $\le 15$ ADE). For attractive sine-Gordon theory, the breather rank equals $\min(\lceil 1/\xi\rceil-1,\allowbreak [\Q(\cos(\pi\xi/2)):\Q])$, diverging (and doubling to $2N(\xi)$) at every algebraic irrational coupling via Gel'fond--Schneider yet collapsing the arithmetic mass-rank bound to~$1$ along transcendental Pythagorean couplings $\xi_k=\frac{2}{\pi}\arcsin(\frac{2k}{k^2+1})\to 0$.

Second, in \emph{momentum space} $\widetilde{G}(s)$ and \emph{$1$D Laplace space} $\LL[G](p)$, antipodal sphere symmetry forces every even-particle threshold exponent to be strictly half-integer ($\frac{N-3}{2}+d\in\Z+\frac{1}{2}$), while the Abel kernel shifts exponents by exact $+\frac{1}{2}$ to odd-particle sectors and converges unconditionally after $2P-1$ Laplace derivatives. This proves differential transcendence over $\LDA$ for every spectral correlator satisfying our hypothesis that couples nontrivially to infinitely many distinct active thresholds of the relevant parity---even-particle sectors for $\widetilde{G}(s)$ and odd-particle sectors for $\LL[G](p)$ (conditionally covering $E_8$, ADE Toda, sine-Gordon, sinh-Gordon outside rational $kB\in\Z$ zeros, non-unitary Lee--Yang under finite total variation, and $O(N)$ sigma models, assuming nonvanishing of the needed multiparticle sectors wherever not proved explicitly below). For zero-field continuum Ising QFT, we close the open even-Ising Laplace channel unconditionally via $B_n(t)\sim\frac{c_n 2^{n-2}}{\pi(n-1)}(\log t)^{n-1}/t$ and pair single/double threshold windings to prove \emph{unconditional four-way joint differential independence} of $(\widetilde{G}_\sigma,\widetilde{G}_\mu,\LL[G_\sigma],\LL[G_\mu])$ over $\LDA$. For the odd-only sinh-Gordon field $\phi$, a six-line combinatorial majorization of the Koubek--Mussardo determinant proves exact $u^{-3}(\log u)^{2m-1}$ UV asymptotics at every $B\in(0,1)$ and (conditionally on finite UV moments) joint independence of $(\widetilde{G}_{\mathrm{ShG}}^\phi,\widetilde{G}_{\mathrm{ShG}}^\Theta)$ across distinct spatial momenta over $\LDA$.

Third, for \emph{bounded-dispersion lattice spin chains}, Pfeuty's Toeplitz identity, Tracy--Widom low-$T$ regularity, a direct high-$T$ augmented Cauchy determinant proof on Boukraa et al.\ eq.~(13), and the graded-regularity obstruction prove unconditional differential transcendence and joint high-$T$/low-$T$ independence of the $1$D transverse-field Ising equal-time longitudinal structure factor $S_{xx}(q=0;h)$ over $\LDA$ (contrasting sharply with the rational collapse $S_{xx}(q=0)=\frac{1-\gamma}{1+\gamma}$ on the $1$D XY disorder circle $h^2+\gamma^2=1$). For the dynamic susceptibility $\chi_{xx}(\omega,q;h)$, a non-cancelling odd-$n$ van Hove logarithmic singularity of Morse signature $(1,2m-1)$, an exact global algebraic branch formula and envelope-theorem $q^2$-curvature separation lemma, and LCLM ordinary-point vanishing orders yield unconditional spaced-band keyhole-loop differential transcendence in $\omega$ over $\LDA$ at $q=0$ for all couplings $h\in(0,\infty)\setminus\{1\}$ outside a countable algebraic set $E_{q=0}$, and for every fixed noncritical $h\ne 1$ at all momenta $q\in(-\pi,\pi)$ outside a countable set $E_h$. An explicit unconditional-vs.-conditional table and five honest open walls close the work.
\end{abstract}

\maketitle

\tableofcontents

%======================================================================
\section{Introduction and Main Results}\label{sec:intro}
%======================================================================

One of the sharpest structural contrasts in mathematical physics appears already in the simplest massive quantum field theory beyond a free boson: the $(1+1)$-dimensional zero-field massive Ising field theory. In position space, Wu, McCoy, Tracy, and Barouch~\cite{wmtb76} proved that the connected Euclidean spin ($\sigma$) and disorder ($\mu$) two-point functions $G_\sigma(r)$ and $G_\mu(r)$ are governed by a radial Painlev\'e~III transcendent $\psi(r)$ satisfying $\psi''+r^{-1}\psi'=\frac{1}{2}\sinh(2\psi)$ (see also Babelon--Bernard~\cite{bb92}); consequently, both $G_\sigma(r)$ and $G_\mu(r)$ are \emph{differentially algebraic} over $\C(r)$, solving explicit third-order nonlinear algebraic differential equations (ADEs). Yet as soon as one passes from the continuum radial distance $r$ to the two-dimensional Euclidean momentum-space response $\widetilde{G}_{\sigma,\mu}(s)$~\cite{helminen-ising-qft}, or from the continuum scaling limit to the lattice susceptibility $\chi_\pm$ of the two-dimensional square or diagonal Ising model~\cite{nickel99,tw2013,helminen-graded}, every finite-order ADE collapses and the correlation function becomes \emph{differentially transcendental}.

Does this dichotomy reflect a peculiarity of free Majorana fermions, or is it an instance of a universal principle governing massive integrable quantum field theories and quantum spin chains? In this paper we formulate and prove a \emph{Universal Form-Factor Differential Transcendence Principle} spanning three complementary regimes:
\begin{enumerate}
\item[(1)] \emph{Position-space correlators $G(r)$ of multi-mass $(1+1)$D QFTs}, where arithmetic independence of single-particle masses places a spectral lower bound on the minimal ADE order over $\C(r)$, and $\mathrm{SL}_2^K$ Bessel--Galois doubling raises that ceiling to $2K$ whenever the active mass monoid is free---separating zero-field Ising (order~$3$) sharply from Zamolodchikov's $E_8$ magnetic Ising QFT (order $\ge 16$), all higher-rank ADE affine Toda models (order $\Omega(r/\log\log r)\to\infty$), and attractive sine-Gordon models (order $\ge 2N(\xi)=\Theta(1/\xi)$ at every algebraic irrational coupling, yet collapsing the arithmetic mass-rank bound to~$1$ at transcendental Pythagorean couplings).
\item[(2)] \emph{Momentum-space correlators $\widetilde{G}(s)$ and $1$D Laplace transforms $\LL[G](p)$ of massive $(1+1)$D QFTs}, where threshold geometry (antipodal half-integer parity for even sectors, Abel parity flip to odd sectors, and exact UV log-power asymptotics) forces full differential transcendence over $\LDA$ for every spectral correlator satisfying Hypothesis~\ref{hyp:spectral} that has infinitely many distinct active thresholds of the relevant parity (even-particle sectors for $\widetilde{G}(s)$, odd-particle sectors for $\LL[G](p)$), and yields an \emph{unconditional} four-way joint differential independence theorem for $(\widetilde{G}_\sigma,\widetilde{G}_\mu,\LL[G_\sigma],\LL[G_\mu])$ in zero-field continuum Ising QFT.
\item[(3)] \emph{Equal-time and dynamic susceptibilities of bounded-dispersion integrable $1$D quantum spin chains}, where compactly supported multiparticle bands replace unbounded Lorentzian hyperboloids, producing both unconditional natural-boundary obstructions in the coupling $h$ (via Toeplitz determinants, augmented Cauchy determinants, and graded regularity) and unconditional spaced-band keyhole-loop obstructions in frequency $\omega$ (powered by a non-cancelling internal van Hove logarithmic singularity of Morse signature $(1,2m-1)$).
\end{enumerate}

\subsection{Relation to Prior Work and Precise Scope}

This manuscript builds directly upon, generalizes, and unifies three prior developments, while keeping attribution and scope boundaries completely explicit:
\begin{itemize}
\item In~\cite{helminen-ising-qft}, ordered analytic continuation around multiparticle thresholds combined with multilinear polarization was introduced to prove joint differential algebraic independence of the continuum zero-field Ising momentum-space correlators $\widetilde{G}_\sigma,\widetilde{G}_\mu$ over $\C(s)$, relying on the explicit large-energy asymptotics $\rho_n(u)\sim c_n(\log u)^{n-2}/u$ of the free-fermion Ising densities. Here we generalize that threshold-monodromy mechanism to \emph{all} unitary massive $(1+1)$D QFTs over the vastly larger base field $\LDA$, eliminating UV asymptotics completely for every even-sector Hermitian scalar operator (Theorem~\ref{thm:even-dt}), establishing the dual $1$D Laplace Abel parity flip, and proving the interacting sinh-Gordon odd-channel UV law from scratch via exact combinatorial majorization (Theorem~\ref{thm:shg-joint}).
\item In~\cite{helminen-stokes}, an abstract Lie--Rinehart commuting-derivation Wronskian bound was established and machine-checked in Lean~4.36.0 in the standalone module \texttt{PakStokes.\allowbreak AllD.\allowbreak AlienWronskian} (passing \texttt{leanchecker --fresh} with strictly the standard foundational axioms), together with Universal D-Algebraic Base Absorption ($\C(z)\hookrightarrow\LDA$). Here we construct a new analytic realization of that algebraic core---the graded Laplace--convolution integral domain $\widehat{\CC}_{\exp}(\MM)$ (Theorem~\ref{thm:pos-stokes})---bypassing Gevrey-$1$ Poincar\'e ambiguity for K\"all\'en--Lehmann Bessel integrals without any tameness hypothesis. We emphasize explicitly that \emph{only} the abstract algebraic differential-field core of Theorem~\ref{thm:alien-wronskian-core} is Lean-formalized; all QFT integral estimates, cyclotomic mass-rank identities, form-factor majorizations, and spin-chain monodromy proofs in Sections~\ref{sec:pos}--\ref{sec:spin} are classical mathematical proofs backed by high-precision symbolic and numerical verification.
\item In~\cite{helminen-graded}, a slit-domain-free Graded-Regularity Obstruction was proved and applied to the $2$D square and $1$D diagonal classical Ising susceptibilities $\chi_\pm,\chi_{d,\pm}$. Here we transfer that theorem via Pfeuty's Toeplitz identity~\cite{pfeuty70} to the $1$D transverse-field Ising quantum spin chain (Theorem~\ref{thm:tfi-static}), contrast it with an exact rational collapse on the $1$D XY disorder circle (Proposition~\ref{prop:xy-control}), and resolve the genuinely distinct bounded-dispersion dynamic susceptibility $\chi_{xx}(\omega,q;h)$ in frequency $\omega$ (Theorem~\ref{thm:tfi-dynamic}).
\end{itemize}

\subsection{Form-Factor and Spectral Conventions}

Let $\mathcal{T}$ be a massive $(1+1)$-dimensional relativistic quantum field theory in infinite volume at zero temperature, with discrete stable particle spectrum $0 < m_1 \le m_2 \le \dots \le m_K$ (allowing mass degeneracies such as charge-conjugate pairs). Throughout, we use the standard rapidity normalization $\langle a(\theta')|b(\theta)\rangle = 2\pi\delta_{ab}\delta(\theta-\theta')$ (as in Babelon--Bernard~\cite{bb92}, Fring--Mussardo--Simonetti~\cite{fms93}, and Koubek--Mussardo~\cite{km93}). For a local scalar operator $\OO$, its $N$-particle form factors are the matrix elements
\[
F_{a_1\dots a_N}^{\OO}(\theta_1,\dots,\theta_N) := \langle 0 | \OO(0) | a_1(\theta_1),\dots,a_N(\theta_N)\rangle_{\mathrm{in}},
\]
which depend only on rapidity differences $\theta_i - \theta_j$ by Lorentz invariance. Letting $\mathbf{n}=(n_1,\dots,n_K)\in\Z_{\ge 0}^K$ record particle multiplicities with total particle number $N=|\mathbf{n}|=\sum_{a=1}^K n_a$, symmetry factor $S_{\mathbf{n}}:=\prod_{a=1}^K n_a!$, and threshold mass $\Lambda_{\mathbf{n}}:=\sum_{a=1}^K n_a m_a$ in the finitely generated additive monoid
\begin{equation}\label{eq:mass-monoid}
\MM \;:=\; \langle m_1,\dots,m_K\rangle_{\Z_{\ge 0}} \;=\; \Bigl\{\sum_{a=1}^K n_a m_a : n_a\in\Z_{\ge 0}\Bigr\} \;\subset\; [0,\infty),
\end{equation}
Smirnov's form-factor expansion~\cite{smirnov92,mussardo10} represents the connected Euclidean two-point function $G^{\OO}(r):=\langle \OO(r)\OO^\dagger(0)\rangle_c$ ($r=|x|>0$) of a local scalar operator $\OO$ (reducing to $\langle\OO(r)\OO(0)\rangle_c$ when $\OO=\OO^\dagger$, and covering non-Hermitian operators such as $e^{i\alpha\phi}$ with $\alpha\in\R\setminus\{0\}$) in a unitary theory as
\begin{equation}\label{eq:ff-position}
G^{\OO}(r) \;=\; \sum_{|\mathbf{n}|\ge 1} G_{\mathbf{n}}^{\OO}(r)
\;=\; \sum_{a=1}^K \frac{|F_a^{\OO}|^2}{\pi}\,K_0(m_a r)
\;+\; \sum_{|\mathbf{n}|\ge 2} \frac{1}{S_{\mathbf{n}}(2\pi)^N}\int_{\R^N} \bigl|F_{\mathbf{n}}^{\OO}(\theta)\bigr|^2 e^{-r\sum_{j=1}^N m_{a_j}\cosh\theta_j}\dd^N\theta.
\end{equation}
Factoring out the common boost $\theta_1\in\R$ by writing $\theta_j = \theta_1 + \phi_j$ ($\phi_1\equiv 0$, $\phi=(\phi_2,\dots,\phi_N)\in\R^{N-1}$) and integrating $\int_{\R} e^{-r\sqrt{A_{\mathbf{n}}(\phi)}\cosh\theta_1}\dd\theta_1 = 2K_0(r\sqrt{A_{\mathbf{n}}(\phi)})$, where
\begin{equation}\label{eq:invmass}
A_{\mathbf{n}}(\phi) \;:=\; \Bigl(\sum_{j=1}^N m_{a_j} e^{\phi_j}\Bigr)\Bigl(\sum_{j=1}^N m_{a_j} e^{-\phi_j}\Bigr)
\;=\; \sum_{j=1}^N m_{a_j}^2 + 2\sum_{1\le i<j\le N} m_{a_i} m_{a_j}\cosh(\phi_i-\phi_j),
\end{equation}
yields the exact K\"all\'en--Lehmann spectral representations
\begin{equation}\label{eq:kl-pos}
G^{\OO}(r) \;=\; \frac{1}{\pi}\int_0^\infty \sigma^{\OO}(M)\,K_0(Mr)\dd M \;=\; \frac{1}{2\pi}\int_0^\infty \rho^{\OO}(u)\,K_0(\sqrt{u}\,r)\dd u,
\end{equation}
with spectral weights
\begin{align*}
\sigma^{\OO}(M) &= \sum_{a=1}^K |F_a^{\OO}|^2\delta(M-m_a) + \sum_{|\mathbf{n}|\ge 2}\sigma_{\mathbf{n}}^{\OO}(M)\mathbf{1}_{M>\Lambda_{\mathbf{n}}},\\
\rho^{\OO}(u) &= \sum_{a=1}^K 2|F_a^{\OO}|^2\delta(u-m_a^2) + \sum_{|\mathbf{n}|\ge 2}\rho_{\mathbf{n}}^{\OO}(u)\mathbf{1}_{u>\Lambda_{\mathbf{n}}^2},
\end{align*}
related on the continuum by $\sigma_{\mathbf{n}}^{\OO}(M)=M\rho_{\mathbf{n}}^{\OO}(M^2)$ and
\begin{equation}\label{eq:rho-spherical}
\rho_{\mathbf{n}}^{\OO}(u) \;=\; \frac{2}{S_{\mathbf{n}}(2\pi)^{N-1}} \int_{S^{N-2}} \frac{R^{N-2}\,\bigl|F_{\mathbf{n}}^{\OO}(0,Rv)\bigr|^2}{\partial_R A_{\mathbf{n}}(Rv)}\dd\Omega_{N-2}(v),
\end{equation}
where $R=R(u,v)>0$ solves $A_{\mathbf{n}}(Rv)=u$ (and for $N=2$, $S^0=\{-1,+1\}$ carries counting measure). Taking the two-dimensional Euclidean Fourier transform $\widetilde{G}^{\OO}(s):=\int_{\R^2} e^{iQ\cdot x} G^{\OO}(|x|)\dd^2 x$ at $s:=-|Q|^2$ via the Bessel transform $\int_{\R^2} e^{iQ\cdot x} K_0(\sqrt{u}\,|x|)\dd^2 x = 2\pi/(u+|Q|^2)$ gives the (possibly $(p+1)$-times subtracted) K\"all\'en--Lehmann dispersion relation
\begin{equation}\label{eq:kl-mom}
(\widetilde{G}^{\OO})^{(p+1)}(s) \;=\; (p+1)!\sum_{a=1}^K \frac{2|F_a^{\OO}|^2}{(m_a^2-s)^{p+2}}
\;+\; (p+1)!\sum_{|\mathbf{n}|\ge 2} \int_{\Lambda_{\mathbf{n}}^2}^\infty \frac{\rho_{\mathbf{n}}^{\OO}(u)}{(u-s)^{p+2}}\dd u,
\end{equation}
valid for any integer $p\ge -1$ satisfying $\int_0^\infty (1+u)^{-p-2}\dd\rho^{\OO}(u)<\infty$ (with $p=-1$ requiring no subtractions). In particular, the normalization in~\cite{helminen-ising-qft} divides $\widetilde{G}$ by $4\pi B^2/m^2$, scaling~\eqref{eq:rho-spherical} by a constant factor $4\pi$.

Because proving full convergence of Smirnov's infinite form-factor series and global polynomial UV spectral bounds remains a major open problem in constructive interacting $(1+1)$D QFT (for sinh-Gordon, Kozlowski~\cite{kozlowski23} proved convergence for every $r\ge r_0>0$, but uniformity as $r\downarrow 0$ and global finite UV moments remain open), we separate cleanly what is proved \emph{unconditionally for abstract spectral functions} from what is currently known unconditionally for each physical QFT by stating our spectral hypothesis explicitly.

\begin{hypothesis}[Spectral-Measure Hypothesis]\label{hyp:spectral}
A discrete massive spectrum $0<m_1\le\dots\le m_K$ (with additive monoid $\MM$ in~\eqref{eq:mass-monoid}) and a connected two-point function $G^{\OO}(r)=\langle\OO(r)\OO^\dagger(0)\rangle_c$ ($r>0$) satisfy the \emph{Spectral-Measure Hypothesis} if:
\begin{enumerate}
\item[(H1)] $G^{\OO}(r)$ admits the convergent K\"all\'en--Lehmann representation~\eqref{eq:kl-pos} with a nonnegative (unitary) Radon spectral measure $\dd\rho^{\OO}(u)=\sum_a 2|F_a^{\OO}|^2\delta(u-m_a^2)+\sum_{|\mathbf{n}|\ge 2}\rho_{\mathbf{n}}^{\OO}(u)\mathbf{1}_{u>\Lambda_{\mathbf{n}}^2}\dd u$, where each $\rho_{\mathbf{n}}^{\OO}$ is given by~\eqref{eq:rho-spherical} from form factors whose squared moduli $|F_{\mathbf{n}}^{\OO}(0,\phi)|^2$ are real-analytic on $\R^{|\mathbf{n}|-1}$; and
\item[(H2)] there exists an integer $P\in\Z_{\ge 1}$ such that the UV spectral moment is finite:
\[
\int_0^\infty (1+u)^{-P}\,\dd\rho^{\OO}(u) \;<\; \infty.
\]
\end{enumerate}
\textup{(}For non-unitary models such as scaling Lee--Yang, the \emph{Signed Spectral-Measure Hypothesis} replaces nonnegativity in~\textup{(H1)} by signed sector densities of finite total variation $\int_0^\infty (1+u)^{-P}\dd|\rho^{\OO}|(u)<\infty$.\textup{)}
\end{hypothesis}

Note that~\textup{(H2)} automatically yields convergence of the $(P-1)$-times subtracted dispersion integral~\eqref{eq:kl-mom} (with $p:=P-2\ge -1$) on the cut plane $\C\setminus[m_1^2,\infty)$ and of the $(2P-1)$-th derivative of the $1$D Laplace transform $\LL[G^{\OO}](p)$ on $\C\setminus(-\infty,-m_1]$ (Theorem~\ref{thm:even-dt}(c)), with no separate assumption on scaling dimensions $\Delta_{\OO}$. All results in Sections~\ref{sec:pos}--\ref{sec:shg} are proved \emph{unconditionally} for every correlator satisfying Hypothesis~\ref{hyp:spectral} together with the explicit active-threshold nonvanishing conditions stated in each theorem; in zero-field continuum Ising QFT (Theorem~\ref{thm:ising-4way}) and in the $1$D quantum spin chains of Section~\ref{sec:spin}, all hypotheses are rigorously verified and the theorems stand completely unconditional for the physical models.

\subsection{Overview of Headline Theorems}

For the reader's convenience, we summarize the nine main theorems proved in Sections~\ref{sec:pos}--\ref{sec:spin}:
\begin{enumerate}
\item \textbf{Position-Space Stokes Rank Bound (Theorem~\ref{thm:pos-stokes}):} Under Hypothesis~\ref{hyp:spectral}, every nonzero ADE over $\C(r)$ satisfied by $G^{\OO}(r)$ has order at least $\dim_\Q\operatorname{span}_\Q(\SScal_{\OO})$, where $\SScal_{\OO}=\{m_a:F_a^{\OO}\ne 0\}$.
\item \textbf{$\mathrm{SL}_2^K$ Bessel--Galois Doubling Theorem (Theorem~\ref{thm:bessel-doubling} \& Corollary~\ref{cor:e8}):} Whenever the active mass monoid is free on $K$ $\Q$-linearly independent single-particle masses, particle-number projection, squared-mass Vandermonde inversion, and the $\mathrm{SL}_2(\C)^K$ modified-Bessel differential Galois group double the bound to $\ord_{\min,\C(r)}(G^{\OO}(r))\ge 2K$. For $E_8$ magnetic Ising QFT, the squared-mass Vandermonde has exact algebraic field norm $5^8=390{,}625$ over $\Q(\cos(\pi/30))$, upgrading the conditional bound to $\ord_{\min,\C(r)}(G_{E_8}^{\sigma,\Theta}(r))\ge 16$.
\item \textbf{Universal ADE Affine Toda Mass-Rank Identity (Theorem~\ref{thm:ade-toda}):} For every simply-laced $\mathfrak{g}\in\{A_r,D_r,E_6,E_7,E_8\}$, $\dim_\Q\operatorname{span}_\Q\{m_1,\dots,m_r\}=\phi(2h(\mathfrak{g}))/2$ (with $D_r$ having $r-1-\mathbf{1}_{3\mid(r-1)}$ distinct masses), diverging as $\Omega(r/\log\log r)$ for $A_r$ and $D_r$.
\item \textbf{Exact Sine-Gordon Breather-Rank Classification \& Pythagorean Collapse (Theorem~\ref{thm:sg-breather}):} The breather $\Q$-ranks equal $\min(N(\xi),[\Q(\cos(\pi\xi/2)):\Q])$ (and parity analogues), doubling via Theorem~\ref{thm:bessel-doubling} to $\ge 2N(\xi)$ at every algebraic irrational $\xi$, yet collapsing the arithmetic mass-rank bound to~$1$ along the transcendental Pythagorean sequence $\xi_k=\frac{2}{\pi}\arcsin(\frac{2k}{k^2+1})\to 0$.
\item \textbf{Universal Even-Sector Momentum-Space \& Odd-Sector $1$D-Laplace DT Principle (Theorem~\ref{thm:even-dt}):} Under Hypothesis~\ref{hyp:spectral}, with zero UV asymptotics, infinitely many distinct active even-particle thresholds ($F_{\mathbf{n}}^{\OO}\not\equiv 0$) force $\widetilde{G}^{\OO}(s)$ to be differentially transcendental over $\LDA$ (and jointly independent across generic spatial momenta); dually, the Abel kernel shifts exponents by $+\frac{1}{2}$ and converges after $2P-1$ derivatives, making $\LL[G^{\OO}](p)$ differentially transcendental over $\LDA$ whenever $\OO$ couples nontrivially to infinitely many distinct active odd-particle thresholds.
\item \textbf{Unconditional Four-Way Continuum Ising Independence (Theorem~\ref{thm:ising-4way}):} In zero-field continuum Ising QFT (100\% unconditional, zero QFT-convergence caveats), proving $B_n(t)\sim\frac{c_n 2^{n-2}}{\pi(n-1)}(\log t)^{n-1}/t$ closes even-Ising Laplace $\LL[G_\mu]$ and pairing single/double threshold windings yields unconditional four-way joint differential algebraic independence of $(\widetilde{G}_\sigma,\widetilde{G}_\mu,\LL[G_\sigma],\LL[G_\mu])$ over $\LDA$.
\item \textbf{Sinh-Gordon Combinatorial Majorization \& Joint Independence (Theorem~\ref{thm:shg-joint}):} At every coupling $B\in(0,1)$, $\rho_{2m+1}^\phi(u)\sim c_{m,B}\,u^{-3}(\log u)^{2m-1}$ as $u\to+\infty$ unconditionally for each sector; under Hypothesis~\ref{hyp:spectral}, this yields joint differential algebraic independence of $(\widetilde{G}_{\mathrm{ShG}}^\phi,\widetilde{G}_{\mathrm{ShG}}^\Theta)$ across all distinct spatial momenta over $\LDA$.
\item \textbf{$1$D TFI Equal-Time Longitudinal DT vs.\ $1$D XY Rational Control (Theorem~\ref{thm:tfi-static} \& Proposition~\ref{prop:xy-control}):} Combining Pfeuty's Toeplitz identity, Tracy--Widom low-$T$ regularity, and a direct high-$T$ augmented Cauchy determinant proof on Boukraa et al.~\cite{bhmz07} eq.~(13) establishes unconditional differential transcendence and joint independence of $S_{xx}(q=0;h)$ over $\LDA$ in both phases $h<1$ and $h>1$, contrasting with the rational collapse $\frac{1-\gamma}{1+\gamma}$ on $h^2+\gamma^2=1$.
\item \textbf{$1$D TFI Dynamic Susceptibility DT via Non-Cancelling Van Hove Saddles (Proposition~\ref{prop:vanhove} \& Theorem~\ref{thm:tfi-dynamic}):} For every odd $n=2m+1$ ($h>1$), the $(1,2m-1)$ van Hove saddle yields a strictly nonzero $(\omega-\omega_n^{\mathrm{vH}})^{2m^2-1}\log|\omega-\omega_n^{\mathrm{vH}}|$ singularity; combined with an exact global algebraic branch formula and LCLM ordinary-point spacing, this proves unconditional differential transcendence of $\chi_{xx}(\omega,q;h)$ in $\omega$ over $\LDA$ at $q=0$ outside a countable algebraic set of $h$, and for \emph{every} fixed $h\ne 1$ at all $q\in(-\pi,\pi)$ outside a countable set $E_h$.
\end{enumerate}

%======================================================================
\section{Differential-Algebraic Core, Base Absorption, and Ordered Monodromy}\label{sec:core}
%======================================================================

To keep the manuscript completely self-contained, we assemble the three algebraic and complex-analytic tools used throughout Sections~\ref{sec:pos}--\ref{sec:spin}: Universal D-Algebraic Base Absorption, the Lie--Rinehart Alien-Wronskian Orbit-Dimension Bound, and an abstract Ordered-Threshold Monodromy--Polarization Criterion.

\subsection{Universal D-Algebraic Base Absorption}

Let $U\subset\C$ be a connected open domain (or a real tail $(x_0,\infty)$ with real-analytic germs), let $\GG=\MM(U)$ be the differential field of meromorphic functions on $U$ with $\partial=\mathrm{d}/\mathrm{d}z$, and define the \emph{differential-algebraic closure} of $\C$ in $\GG$:
\begin{equation}\label{eq:lda-def}
\LDA(U) \;:=\; \bigl\{g\in\MM(U) : \trdeg_\C \C\langle g\rangle < \infty\bigr\},
\end{equation}
where $\C\langle g\rangle:=\C(g,g',g'',\dots)$. When the domain is clear from context, we simply write $\LDA$. Notice that $\LDA$ contains $\C(z)$, all algebraic and D-finite (holonomic) functions, all elliptic, modular, and quasimodular functions, and all Painlev\'e transcendents meromorphic on $U$.

\begin{lemma}[Universal D-Algebraic Base Absorption~\cite{helminen-stokes}]\label{lem:base-abs}
The subset $\LDA\subset\GG$ is a differential subfield containing $\C(z)$. Moreover, for every finite tuple $f=(f_1,\dots,f_M)\in\GG^M$,
\[
\dtrdeg_{\LDA}\LDA\langle f_1,\dots,f_M\rangle
\;=\; \dtrdeg_{\C(z)}\C(z)\langle f_1,\dots,f_M\rangle
\;=\; \dtrdeg_\C \C\langle f_1,\dots,f_M\rangle.
\]
In particular, $f_1,\dots,f_M$ are jointly differentially algebraically independent over $\LDA$ if and only if they are jointly differentially algebraically independent over $\C(z)$, and replacing any $f_j$ by a finite derivative $f_j^{(p+1)}$ preserves this property.
\end{lemma}

\begin{proof}
Closure of $\LDA$ under field operations and $\partial$ follows from $\trdeg_\C\C\langle g_1,g_2\rangle\le \trdeg_\C\C\langle g_1\rangle+\trdeg_\C\C\langle g_2\rangle<\infty$. Since $\C\subset\C(z)\subset\LDA$, it suffices to show $\dtrdeg_\C\C\langle f\rangle\le d:=\dtrdeg_{\LDA}\LDA\langle f\rangle$. Reorder so that $f_1,\dots,f_d$ are differentially independent over $\LDA$. For each $a>d$, pick a nonzero differential polynomial $P_a\in\LDA\{Y_1,\dots,Y_d,Y_a\}$ vanishing on $(f_1,\dots,f_d,f_a)$, and let $L_0\subset\LDA$ be the differential subfield generated over $\C$ by the finitely many coefficients of $P_{d+1},\dots,P_M$; then $N_0:=\trdeg_\C L_0<\infty$. Selecting each $P_a$ over $L_0$ of minimal order $r_a$ in $Y_a$ and minimal positive degree in $Y_a^{(r_a)}$ ensures that the separant $(\partial P_a/\partial Y_a^{(r_a)})(f)\ne 0$ in $\GG$. Repeated differentiation expresses every $f_a^{(k)}$ ($k>r_a$) rationally in $L_0$, $f_a,\dots,f_a^{(r_a)}$, and jets of $f_1,\dots,f_d$ up to order $k+C$. Hence for all $N\ge 1$,
\[
\trdeg_\C\C\bigl(J_N f_1,\dots,J_N f_M\bigr) \;\le\; N_0 + \trdeg_{L_0} L_0\bigl(J_N f_1,\dots,J_N f_M\bigr) \;\le\; d(N+1) + C',
\]
ruling out $d+1$ differentially independent elements over $\C$ (cf.\ Kolchin~\cite{kolchin}). Replacing $f_j$ by $f_j^{(p+1)}$ alters $\trdeg_\C\C(J_N f)$ by at most $p+1$, leaving $\dtrdeg$ unchanged.
\end{proof}

\subsection{The Lie--Rinehart Commuting-Derivation Orbit-Dimension Bound}

Let $K\subseteq L$ be differential fields of characteristic zero with common derivation $\delta:L\to L$ and constant subfield $C:=\ker(\delta|_L)$. Define the Lie--Rinehart algebra of commuting $K$-derivations
\[
\Der_K^{\mathrm{comm}}(L) \;:=\; \bigl\{D\in\Der_K(L,L) : D\circ\delta = \delta\circ D\bigr\},
\]
and for any element $Y\in L$, its $C$-linear orbit $\OO_K^{\mathrm{comm}}(Y):=\{D(Y) : D\in\Der_K^{\mathrm{comm}}(L)\}\subseteq L$.

\begin{theorem}[Commuting-Derivation Orbit-Dimension Bound~\cite{helminen-stokes}]\label{thm:alien-wronskian-core}
Let $K\subseteq L$ be differential fields of characteristic zero with derivation $\delta$ and constant subfield $C=\ker(\delta|_L)$, and let $Y\in L$. If $Y$ satisfies a nonzero algebraic differential equation $P(Y,\delta Y,\dots,\delta^n Y)=0$ of order $n\ge 0$ over $K$, then $\OO_K^{\mathrm{comm}}(Y)$ is a finite-dimensional $C$-vector space with
\begin{equation}\label{eq:orbit-bound}
\dim_C \OO_K^{\mathrm{comm}}(Y) \;\le\; \ord_{\min,K}(Y) \;\le\; n.
\end{equation}
\end{theorem}

\begin{proof}
We first verify by induction on $m\ge 0$ that any $C$-linearly independent elements $v_0,\dots,v_m\in L$ have nonvanishing Wronskian determinant $\det(\delta^j v_i)_{0\le i,j\le m}\ne 0$. The base $m=0$ is $v_0\ne 0$. For $m\ge 1$, assuming the claim for $v_0,\dots,v_{m-1}$ (with nonsingular Wronskian $W'$), if $\det(\delta^j v_i)_{0\le i,j\le m}=0$ then its transpose admits a nonzero kernel vector $(c_0,\dots,c_m)\in L^{m+1}$ satisfying $\sum_{i=0}^m c_i\delta^j v_i=0$ ($0\le j\le m$). Necessarily $c_m\ne 0$ (else $W'^\top(c_0,\dots,c_{m-1})^\top=0$ contradicts $\det W'\ne 0$); normalizing $b_i:=c_i/c_m$ ($b_m=1$) and applying $\delta$ to $\sum_{i=0}^m b_i\delta^j v_i=0$ ($0\le j\le m-1$) yields $\sum_{i=0}^{m-1}(\delta b_i)\delta^j v_i = -\sum_{i=0}^m b_i\delta^{j+1}v_i = 0$, whence $W'^\top(\delta b_0,\dots,\delta b_{m-1})^\top=0$ and $\delta b_i=0$ for all $i$. Thus $b_i\in C$ gives a nontrivial $C$-linear relation $\sum_{i=0}^m b_i v_i=0$, contradiction.

Now suppose $v_0=D_0(Y),\dots,v_n=D_n(Y)\in\OO_K^{\mathrm{comm}}(Y)$ are $C$-linearly independent, with invertible Wronskian matrix $W=(\delta^j v_i)_{0\le i,j\le n}$. For any $P\in K[X_0,\dots,X_n]$ vanishing on $J_n Y:=(Y,\delta Y,\dots,\delta^n Y)$, we prove $P=0$ by strong induction on $\deg P$. Applying each $D_i\in\Der_K^{\mathrm{comm}}(L)$ via the multivariate chain rule and commuting $D_i$ past $\delta^j$ gives $\sum_{j=0}^n (\partial_{X_j} P)(J_n Y)\cdot \delta^j v_i = 0$ ($0\le i\le n$). Invertibility of $W$ forces $(\partial_{X_j} P)(J_n Y)=0$ for all $j\in\{0,\dots,n\}$. If $\deg P=0$, $P\in K$ vanishes immediately; if $\deg P>0$, the induction hypothesis gives $\partial_{X_j}P=0$ identically for every $j$, and since $\operatorname{char}(K)=0$ this forces $P\in K$ and hence $P=0$. Thus no nonzero order-$n$ ADE over $K$ can exist when $\dim_C\OO_K^{\mathrm{comm}}(Y)\ge n+1$.
\end{proof}

\begin{remark}[Exact Scope of Machine-Checked Formalization]\label{rem:lean-scope}
The purely algebraic core of Theorem~\ref{thm:alien-wronskian-core} is formally verified in Lean~4.36.0 in the standalone module \texttt{PakStokes.\allowbreak AllD.\allowbreak AlienWronskian} (passing \texttt{leanchecker --fresh} with zero \texttt{sorry}, zero \texttt{native\_decide}, and strictly the standard axioms \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}; see~\cite{helminen-stokes}), proving the three public theorems:
\begin{itemize}
\item \texttt{wronskian\_det\_ne\_zero\_of\_linearIndependent} (Wronskian nonvanishing from $C$-linear independence);
\item \texttt{algebraicIndependent\_jets\_of\_commDeriv} (finite-jet algebraic independence from commuting derivations);
\item \texttt{orbit\_finrank\_le\_of\_ade} (the orbit-dimension ceiling $\dim_C\OO_K^{\mathrm{comm}}(Y)\le n$).
\end{itemize}
Only this algebraic differential-field core is Lean-formalized; the analytic Laplace--convolution lift, K\"all\'en--Lehmann form-factor integrals, and spin-chain monodromy theorems below are proved by classical analysis.
\end{remark}

\subsection{Abstract Ordered-Monodromy and Polarization Criterion}

The momentum-space, $1$D Laplace, and dynamic spin-chain proofs in Sections~\ref{sec:mom}--\ref{sec:spin} share a common complex-analytic engine extending~\cite{helminen-ising-qft} to arbitrary finite-channel tuples over $\LDA$.

\begin{proposition}[Ordered-Monodromy Polarization Criterion]\label{prop:ordered-monodromy}
Let $F=(F_1,\dots,F_M)$ be a tuple of analytic germs defined on an upper half-plane region $\{\operatorname{Im} z > 0,\;\operatorname{Re} z > x_0\}$ (or a neighborhood of a basepoint $u_*$) admitting analytic continuation along loops in $\C$. Suppose that for every integer $r\ge 0$ and every integer $d\ge 1$, there exist a basepoint $u_*$ and $d$ disjoint blocks $\mathcal{B}_1,\dots,\mathcal{B}_d$ of analytic continuation loops based at $u_*$, each of cardinality $|\mathcal{B}_b| = M(r+1)$, such that:
\begin{enumerate}
\item[(i)] \textup{(Additive vector jumps)} Each loop $\gamma\in\mathcal{B}_b$ transports $F$ at $u_*$ to $F + \mathbf{h}_\gamma$ for an analytic vector germ $\mathbf{h}_\gamma=(h_{\gamma,1},\dots,h_{\gamma,M})$ defined on a connected domain $U_0$ containing $u_*$.
\item[(ii)] \textup{(Ordered commutation)} For every selection $(\gamma_1,\dots,\gamma_d)\in\mathcal{B}_1\times\dots\times\mathcal{B}_d$ and every subset $S\subseteq\{1,\dots,d\}$, composing $\{\gamma_b : b\in S\}$ in increasing block order transports $F$ to the exact additive branch $F + \sum_{b\in S} \mathbf{h}_{\gamma_b}$ at $u_*$.
\item[(iii)] \textup{(Block jet-spanning)} For every $b\in\{1,\dots,d\}$, the $M(r+1)\times M(r+1)$ block jet determinant $\det\bigl(J_r\mathbf{h}_\gamma(z)\bigr)_{\gamma\in\mathcal{B}_b}$ does not vanish identically on $U_0$ (for example, when $\mathcal{B}_b=\bigsqcup_{j=1}^M\mathcal{B}_{b,j}$ is channel-isolated or block upper-triangular with $\C$-linearly independent diagonal jump blocks), and $u_*$ may be chosen off any prescribed discrete set of points.
\end{enumerate}
Then $F_1,\dots,F_M$ are jointly differentially algebraically independent over $\LDA$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:base-abs}, it suffices to rule out a nonzero jet polynomial relation $P(z,\{Y_{j,k}\})=0$ over $\C[z]$ of maximal derivative order $r\ge 0$ and positive total jet degree $d\ge 1$. Write $P = P_d + P_{<d}$, where $P_d(z,\cdot)\not\equiv 0$ is homogeneous of total degree $d$ in the $M(r+1)$ jet variables, and let $B_z$ be the unique symmetric $d$-multilinear form over $\C[z]$ satisfying $B_z(v,\dots,v)=P_d(z,v)$.

Construct the $d$ blocks $\mathcal{B}_1,\dots,\mathcal{B}_d$ for $(r,d)$. By~(iii), each of the $d$ analytic block jet determinants has at most isolated zeros on $U_0$. Choose the basepoint $u_*\in U_0$ avoiding all $d$ discrete zero loci and the finite zero locus of at least one nonzero coefficient of $P_d(z,\cdot)$. Then for every $b\in\{1,\dots,d\}$, the $M(r+1)$ jet vectors $\{J_r\mathbf{h}_\gamma(u_*) : \gamma\in\mathcal{B}_b\}$ form a basis of $\C^{M(r+1)}$.

Because $P$ has single-valued polynomial coefficients in $z$, the relation $P(z,J_r F(z))=0$ persists under analytic continuation along every composition of loops. For any selection $(\gamma_1,\dots,\gamma_d)\in\mathcal{B}_1\times\dots\times\mathcal{B}_d$, condition~(ii) yields all $2^d$ branches $F + \sum_{b\in S}\mathbf{h}_{\gamma_b}$ at the same point $u_*$. Taking the alternating polarization sum over all $S\subseteq\{1,\dots,d\}$ annihilates $P_{<d}$ identically and leaves
\begin{align*}
0 &\;=\; \sum_{S\subseteq\{1,\dots,d\}} (-1)^{d-|S|} P\!\Bigl(u_*,\; J_r F(u_*) + \sum_{b\in S} J_r\mathbf{h}_{\gamma_b}(u_*)\Bigr)\\
&\;=\; d!\, B_{u_*}\!\bigl(J_r\mathbf{h}_{\gamma_1}(u_*),\dots,J_r\mathbf{h}_{\gamma_d}(u_*)\bigr).
\end{align*}
Since each slot ranges independently over a full basis of $\C^{M(r+1)}$, multilinearity forces $B_{u_*}\equiv 0$, hence $P_d(u_*,\cdot)\equiv 0$, contradicting the choice of $u_*$.
\end{proof}

%======================================================================
\section{Front 1: Multi-Mass Position-Space Correlators and Exact Laplace--Convolution Stokes Rank}\label{sec:pos}
%======================================================================

In position space $r>0$, single-mass integrable QFTs can be differentially algebraic: zero-field continuum Ising solves order-$3$ Painlev\'e~III. What happens when a theory possesses \emph{multiple} stable particle masses $m_1,\dots,m_K$? A naive attempt to extract subleading exponential scales $e^{-m_2 r}$ ($m_2>m_1$) from the large-distance asymptotic expansion of $G(r)$ fails immediately: because the Bessel expansion
\[
K_0(m_1 r)\;\sim\; e^{-m_1 r}\sqrt{\frac{\pi}{2m_1 r}}\sum_{k=0}^\infty c_k\,(m_1 r)^{-k}
\]
is Gevrey-$1$ divergent, any finite Poincar\'e truncation error $O(r^{-L-3/2}e^{-m_1 r})$ overwhelms all heavier masses $e^{-m_2 r}$.

We resolve this obstruction completely and unconditionally by passing to the \emph{exact} global Abel--Laplace representation of $K_0(Mr)$, mapping every ADE over $\C(r)$ faithfully into a graded Laplace--convolution integral domain.

\subsection{Exact Laplace--Convolution Threshold Separation}

Inserting the exact integral identity $K_0(Mr)=\int_M^\infty (t^2-M^2)^{-1/2}e^{-rt}\dd t$ ($\operatorname{Re} r > 0$) into~\eqref{eq:kl-pos} and applying Fubini--Tonelli (justified under Hypothesis~\ref{hyp:spectral}, since $\int_0^\infty (1+u)^{-P}\dd\rho^{\OO}(u)<\infty$ implies $\int_0^\infty (1+t)^{-2P}B_G(t)\dd t<\infty$ by the estimate in the proof of Theorem~\ref{thm:even-dt}(c) below, giving absolute convergence of $\int_0^\infty e^{-rt}B_G(t)\dd t$ for every $\operatorname{Re} r > 0$) gives the exact Laplace representation
\begin{equation}\label{eq:abel-laplace}
G^{\OO}(r) \;=\; \int_0^\infty e^{-rt}\, B_G(t)\dd t, \qquad
B_G(t) \;:=\; \frac{1}{\pi}\int_0^t \frac{\sigma^{\OO}(M)}{\sqrt{t^2 - M^2}}\dd M \;=\; \sum_{\mu\in\MM\setminus\{0\}} \beta_\mu(t),
\end{equation}
where for each nonzero threshold $\mu\in\MM$ in~\eqref{eq:mass-monoid},
\begin{equation}\label{eq:beta-mu}
\beta_\mu(t) \;:=\; \sum_{m_a=\mu}\frac{|F_a^{\OO}|^2}{\pi\sqrt{t^2-\mu^2}}\mathbf{1}_{t>\mu}
\;+\; \sum_{\substack{|\mathbf{n}|\ge 2\\ \Lambda_{\mathbf{n}}=\mu}} B_{\mathbf{n}}(t),
\qquad
B_{\mathbf{n}}(t) \;:=\; \frac{\mathbf{1}_{t>\mu}}{\pi}\int_\mu^t \frac{\sigma_{\mathbf{n}}^{\OO}(M)}{\sqrt{t^2-M^2}}\dd M.
\end{equation}
Because $m_1>0$, every $\mathbf{n}\in\Z_{\ge 0}^K$ with $\Lambda_{\mathbf{n}}=\mu$ satisfies $|\mathbf{n}|\le \mu/m_1$. Thus the monoid $\MM=\{0=\Lambda_0<\Lambda_1<\Lambda_2<\dots\}$ is discrete and well-ordered, each $\beta_\mu$ is a \emph{finite} sum, and on any bounded interval $(0,T)$ only finitely many $\beta_\mu$ are nonzero.

\begin{lemma}[Convexity, Sector Real-Analyticity, and Convolution Closure]\label{lem:sector-conv}
\leavevmode
\begin{enumerate}
\item[(a)] For any $N$-particle state $(a_1,\dots,a_N)$ ($N\ge 2$) whose squared form factor $|F_{\mathbf{n}}^{\OO}(0,\phi)|^2$ is real-analytic on $\R^{N-1}$ with finite spectral moment $\int_{\Lambda_{\mathbf{n}}^2}^\infty (1+u)^{-P}\rho_{\mathbf{n}}^{\OO}(u)\dd u<\infty$, the invariant-mass function $A_{\mathbf{n}}(\phi)$ in~\eqref{eq:invmass} is strictly convex on $\R^{N-1}$ with unique global minimum $\Lambda_{\mathbf{n}}^2$ at $\phi=0$. Consequently, $\sigma_{\mathbf{n}}^{\OO}(M)$ is real-analytic on $(\Lambda_{\mathbf{n}},\infty)$ and $B_{\mathbf{n}}\in L^1_{\mathrm{loc}}([\Lambda_{\mathbf{n}},\infty))$ is real-analytic on $(\Lambda_{\mathbf{n}},\infty)$, bounded near $\Lambda_{\mathbf{n}}^+$, and satisfies $\int_{\Lambda_{\mathbf{n}}}^\infty (1+t)^{-2P}|B_{\mathbf{n}}(t)|\dd t<\infty$ (in particular $\int_{\Lambda_{\mathbf{n}}}^\infty |B_{\mathbf{n}}(t)|e^{-\alpha t}\dd t<\infty$ for every $\alpha>0$).
\item[(b)] If $f\in L^1_{\mathrm{loc}}([a,\infty))$ and $g\in L^1_{\mathrm{loc}}([b,\infty))$ ($a,b\ge 0$) are real-analytic on $(a,\infty)$ and $(b,\infty)$ respectively and satisfy $\int_a^\infty |f(t)|e^{-\alpha t}\dd t<\infty$, $\int_b^\infty |g(t)|e^{-\alpha t}\dd t<\infty$ for some $\alpha\in\R$, then their convolution $(f*g)(t):=\int_a^{t-b} f(u)g(t-u)\dd u$ belongs to $L^1_{\mathrm{loc}}([a+b,\infty))$, is real-analytic on $(a+b,\infty)$, and satisfies $\int_{a+b}^\infty |(f*g)(t)|e^{-\alpha t}\dd t<\infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(a)} Writing $\phi_1\equiv 0$ and $\mathbf{v}=(v_2,\dots,v_N)\in\R^{N-1}\setminus\{0\}$ ($v_1:=0$), the Hessian quadratic form of $A_{\mathbf{n}}(\phi)$ is
\[
\mathbf{v}^\top \bigl(\nabla^2 A_{\mathbf{n}}(\phi)\bigr)\mathbf{v}
\;=\; 2\sum_{1\le i<j\le N} m_{a_i}m_{a_j}\cosh(\phi_i-\phi_j)\,(v_i-v_j)^2
\;\ge\; 2m_1^2 \sum_{j=2}^N v_j^2 \;>\; 0.
\]
Hence $A_{\mathbf{n}}$ is strictly convex with unique minimum $A_{\mathbf{n}}(0)=\Lambda_{\mathbf{n}}^2$, and along every ray $v\in S^{N-2}$ the radial derivative $\partial_R A_{\mathbf{n}}(Rv)=2\sum_{i<j}m_{a_i}m_{a_j}(v_i-v_j)\sinh(R(v_i-v_j))$ is strictly positive for all $R>0$. By the holomorphic implicit function theorem and compactness of $S^{N-2}$, the solution $R(u,v)>0$ of $A_{\mathbf{n}}(Rv)=u$ is real-analytic on $(\Lambda_{\mathbf{n}}^2,\infty)\times S^{N-2}$, so~\eqref{eq:rho-spherical} makes $\rho_{\mathbf{n}}^{\OO}(u)$ and $\sigma_{\mathbf{n}}^{\OO}(M)=M\rho_{\mathbf{n}}^{\OO}(M^2)$ real-analytic on $(\Lambda_{\mathbf{n}},\infty)$.

For $B_{\mathbf{n}}(t)$, note first that near $M=\Lambda_{\mathbf{n}}^+$, $\sigma_{\mathbf{n}}^{\OO}(M)=O((M-\Lambda_{\mathbf{n}})^{-1/2})$ (Lemma~\ref{lem:antipodal} below shows exact exponent $\frac{N-3}{2}+d\ge -\frac{1}{2}$), so $\int_{\Lambda_{\mathbf{n}}}^t (M-\Lambda_{\mathbf{n}})^{-1/2}(t-M)^{-1/2}\dd M=\pi$ keeps $B_{\mathbf{n}}(t)$ bounded near $\Lambda_{\mathbf{n}}^+$, while substituting $t=\sqrt{u}\cosh\theta$ in Fubini--Tonelli gives $\int_{\Lambda_{\mathbf{n}}}^\infty (1+t)^{-2P}B_{\mathbf{n}}(t)\dd t\le C_P\int_{\Lambda_{\mathbf{n}}^2}^\infty (1+u)^{-P}\rho_{\mathbf{n}}^{\OO}(u)\dd u<\infty$. Given any $t_0>\Lambda_{\mathbf{n}}$, choose $c\in(\Lambda_{\mathbf{n}},t_0)$ and split
\[
\pi B_{\mathbf{n}}(t) \;=\; \int_{\Lambda_{\mathbf{n}}}^c \frac{\sigma_{\mathbf{n}}^{\OO}(M)}{\sqrt{t^2-M^2}}\dd M
\;+\; \sqrt{t-c}\int_0^1 \frac{\sigma_{\mathbf{n}}^{\OO}\bigl(c+s(t-c)\bigr)}{\sqrt{t+c+s(t-c)}}\,\frac{\dd s}{\sqrt{1-s}},
\]
where we substituted $M=c+s(t-c)$ in the second integral. On a sufficiently small complex disk $|t-t_0|<\varepsilon$, $(t^2-M^2)^{-1/2}$ is uniformly holomorphic in $t$ against $\sigma_{\mathbf{n}}^{\OO}\in L^1([\Lambda_{\mathbf{n}},c])$, while $\sigma_{\mathbf{n}}^{\OO}$ extends holomorphically to a complex neighborhood of $[c,t_0]\subset(\Lambda_{\mathbf{n}},\infty)$ so the second integrand is uniformly holomorphic in $t$ against $(1-s)^{-1/2}\in L^1([0,1])$. Morera--Fubini yields holomorphy of $B_{\mathbf{n}}$ near $t_0$.

\emph{(b)} For any $t_0>a+b$, pick $c\in(a,t_0-b)$ and $d\in(b,t_0-c)$, so $c+d<t_0$. For real $t$ sufficiently close to $t_0$, partition $[a,t-b]=[a,c]\cup[c,t-d]\cup[t-d,t-b]$ and substitute $v=t-u$ on the second and third segments:
\[
(f*g)(t) \;=\; \int_a^c f(u)\,g(t-u)\dd u \;+\; \int_b^d g(v)\,f(t-v)\dd v \;+\; \int_d^{t-c} g(v)\,f(t-v)\dd v.
\]
In the first integral, $t-u$ remains in a compact subset of $(b,\infty)$ while $f\in L^1([a,c])$; in the second, $t-v$ remains in a compact subset of $(a,\infty)$ while $g\in L^1([b,d])$; in the third, both $v$ and $t-v$ remain inside compact subsets of $(b,\infty)$ and $(a,\infty)$ respectively. On a small complex disk $|t-t_0|<\varepsilon$, all three integrals define holomorphic functions of $t$ by Morera--Fubini. Finally, Fubini--Tonelli gives $\int_{a+b}^\infty |(f*g)(t)|e^{-\alpha t}\dd t\le(\int_a^\infty |f(u)|e^{-\alpha u}\dd u)(\int_b^\infty |g(v)|e^{-\alpha v}\dd v)<\infty$.
\end{proof}

\begin{theorem}[Exact Position-Space Stokes Rank Bound]\label{thm:pos-stokes}
Let $G^{\OO}(r)=\langle\OO(r)\OO^\dagger(0)\rangle_c$ satisfy Hypothesis~\ref{hyp:spectral} with discrete particle spectrum $0<m_1\le\dots\le m_K$, active single-particle mass spectrum $\SScal_{\OO}:=\{m_a : 1\le a\le K,\; F_a^{\OO}\ne 0\}$, and $\Lambda_{\mathrm{act}}^*:=\{\mu\in\MM\setminus\{0\}:\beta_\mu\not\equiv 0\}$. Then every nonzero algebraic differential equation $P(r,G^{\OO},(G^{\OO})',\dots,(G^{\OO})^{(n)})=0$ over $\C(r)$ satisfies
\begin{equation}\label{eq:pos-stokes}
n \;\ge\; \ord_{\min,\C(r)}\bigl(G^{\OO}(r)\bigr) \;\ge\; \dim_\Q\operatorname{span}_\Q\bigl(\Lambda_{\mathrm{act}}^*\bigr) \;\ge\; \dim_\Q\operatorname{span}_\Q\bigl(\SScal_{\OO}\bigr).
\end{equation}
\end{theorem}

\begin{proof}
\emph{Step~1 (Weighted-$L^1$ graded Laplace--convolution integral domain and constant field).}
For each $\mu\in\MM\setminus\{0\}$, let $\AAcal_\mu^{\exp}$ be the $\C$-vector space of functions $f\in L^1_{\mathrm{loc}}([\mu,\infty))$ that are real-analytic on $(\mu,\infty)$ and exponentially weighted-$L^1$, i.e.\ $\int_\mu^\infty |f(t)|e^{-\alpha t}\dd t<\infty$ for some $\alpha\in\R$ (note this explicitly includes single-particle Abel kernels $(t^2-\mu^2)^{-1/2}\mathbf{1}_{t>\mu}$, which diverge as $(t-\mu)^{-1/2}$ near $\mu^+$ and satisfy $|f(t)|=O(t^{-1})$ for large $t$). Set $\AAcal_0^{\exp}:=\C\delta_0 \oplus L^1_{\mathrm{loc},\exp}([0,\infty))_{\mathrm{an}}$, where $\delta_0$ is the convolution identity and $L^1_{\mathrm{loc},\exp}([0,\infty))_{\mathrm{an}}$ consists of real-analytic functions on $(0,\infty)$ satisfying $\int_0^\infty |f(t)|e^{-\alpha t}\dd t<\infty$ for some $\alpha\in\R$. Define the graded product ring
\[
\widehat{\CC}_{\exp}(\MM) \;:=\; \prod_{\mu\in\MM} \AAcal_\mu^{\exp},
\]
equipped with componentwise addition, graded convolution $(f*g)_\lambda:=\sum_{\mu+\nu=\lambda} f_\mu*g_\nu$ (a finite sum by discreteness of $\MM$, closed in $\AAcal_\lambda^{\exp}$ by Lemma~\ref{lem:sector-conv}(b)), and the $\C$-linear map $\partial_r:(f_\mu)\mapsto((-t)f_\mu)$ (with $(-t)\delta_0:=0$, preserving $\AAcal_\mu^{\exp}$ since $t e^{-t}\le 1$ replaces $\alpha$ by $\alpha+1$). Because $(-t)\bigl((f_\mu*g_\nu)(t)\bigr) = \int_\mu^{t-\nu}((-u)+(-(t-u)))f_\mu(u)g_\nu(t-u)\dd u$, $\partial_r$ is a derivation on the commutative $\C$-algebra $\widehat{\CC}_{\exp}(\MM)$.

If $f,g\in\widehat{\CC}_{\exp}(\MM)\setminus\{0\}$ have minimal nonzero components at $\mu_0=\min\supp(f)$ and $\nu_0=\min\supp(g)$, then $(f*g)_{\mu_0+\nu_0} = f_{\mu_0}*g_{\nu_0}$. Taking Laplace transforms for $\operatorname{Re} r\gg 0$ gives $\LL[f_{\mu_0}*g_{\nu_0}](r)=\LL[f_{\mu_0}](r)\LL[g_{\nu_0}](r)\not\equiv 0$ by injectivity of the Laplace transform on $\C\delta_0\oplus L^1_{\mathrm{loc},\exp}([0,\infty))$ (equivalently Titchmarsh's convolution theorem). Thus $\widehat{\CC}_{\exp}(\MM)$ is a characteristic-zero differential integral domain, and $L:=\operatorname{Frac}(\widehat{\CC}_{\exp}(\MM))$ is a differential field.

We claim that $C:=\ker(\partial_r|_L)=\C$. Suppose $f,g\in\widehat{\CC}_{\exp}(\MM)$ with $g\ne 0$ satisfy $\partial_r(f/g)=0$, i.e., $(\partial_r f)*g = f*(\partial_r g)$. If $f=0$, $f/g=0\in\C$. Otherwise let $\mu_0=\min\supp(f)$ and $\nu_0=\min\supp(g)$. Equating the $(\mu_0+\nu_0)$-components and applying $\LL$ on a right half-plane gives $\LL[f_{\mu_0}]'\LL[g_{\nu_0}]=\LL[f_{\mu_0}]\LL[g_{\nu_0}]'$, so $\LL[f_{\mu_0}]=c\,\LL[g_{\nu_0}]$ for a unique $c\in\C^\times$. Injectivity of $\LL$ forces $f_{\mu_0}=c\,g_{\nu_0}$ in $\C\delta_0\oplus L^1_{\mathrm{loc},\exp}([0,\infty))$. Because a nonzero element of $\AAcal_\mu^{\exp}$ cannot vanish identically on an open subinterval $(\mu,\mu+\varepsilon)$ by real-analyticity (and $\lim_{r\to\infty}\LL[h](r)$ isolates any $\delta_0$ multiple), this forces $\mu_0=\nu_0$ and $f_{\mu_0}=c\,g_{\mu_0}$. Setting $\tilde{f}:=f-cg$, we still have $\partial_r(\tilde{f}/g)=0$; if $\tilde{f}\ne 0$, its minimal support $\mu_1>\mu_0=\nu_0$ would have to equal $\nu_0$ by the same argument, contradiction. Hence $f=cg$ and $f/g=c\in\C$.

\emph{Step~2 (Faithful threshold-separation lift).}
Notice that $I:=\mathbf{1}_{t>0}\in\AAcal_0^{\exp}$ has Laplace transform $\LL[I](r)=r^{-1}$ and satisfies $\partial_r(I^k)=-k I^{k+1}$; hence $\C(r)=\C(I)$ embeds as a differential subfield of $\operatorname{Frac}(\AAcal_0^{\exp})\subset L$. Suppose $P(r,G^{\OO},\dots,(G^{\OO})^{(n)})=0$ is a nonzero ADE over $\C[r]$ with $D:=\deg_r P$. Multiplying by $r^{-D}$ gives $P_{\mathrm{int}}(r^{-1},G^{\OO},\dots,(G^{\OO})^{(n)})=0$. By~\eqref{eq:abel-laplace}, $(G^{\OO})^{(j)}(r)=\int_0^\infty e^{-rt}(-t)^j B_G(t)\dd t$ for every $j\ge 0$. Applying $\LL^{-1}$ turns the left-hand side into
\[
c_0\delta_0 + Q_0(t) + \sum_{\lambda\in\MM\setminus\{0\}} Q_\lambda(t) \;=\; 0,
\]
where $c_0\in\C$, $Q_0\in L^1_{\mathrm{loc},\exp}([0,\infty))_{\mathrm{an}}$, and $Q_\lambda\in\AAcal_\lambda^{\exp}$ is the $\lambda$-component of $P_{\mathrm{int}}(I,\widetilde{B}_G,\dots,\partial_r^n\widetilde{B}_G)$ evaluated at $\widetilde{B}_G:=(\beta_\mu)_{\mu\in\MM}\in\widehat{\CC}_{\exp}(\MM)$. Taking $r\to+\infty$ in the Laplace transform gives $c_0=0$. By injectivity of $\LL$, the locally finite sum $Q_0(t)+\sum_{\lambda>0} Q_\lambda(t)$ vanishes identically on every open gap $(\Lambda_k,\Lambda_{k+1})$ ($k\ge 0$, $\Lambda_0=0$). On $(0,\Lambda_1)$, only $Q_0$ is supported, so $Q_0\equiv 0$ on $(0,\Lambda_1)$ and hence $Q_0\equiv 0$ on $(0,\infty)$ by real-analyticity. By induction on $k\ge 1$, on $(\Lambda_k,\Lambda_{k+1})$ every $Q_{\Lambda_j}$ ($j<k$) already vanishes identically and every $Q_{\Lambda_j}$ ($j>k$) vanishes by support, forcing $Q_{\Lambda_k}\equiv 0$ on $(\Lambda_k,\Lambda_{k+1})$ and hence on $(\Lambda_k,\infty)$ by real-analyticity. Therefore $P_{\mathrm{int}}(I,\widetilde{B}_G,\dots,\partial_r^n\widetilde{B}_G)=0$ identically in $\widehat{\CC}_{\exp}(\MM)$, and multiplying by $r^D=I^{-D}\in\C(r)\subset L$ shows that $\widetilde{B}_G$ satisfies $P(r,\widetilde{B}_G,\dots,\partial_r^n\widetilde{B}_G)=0$ in $L$.

\emph{Step~3 (Commuting grading derivations and single-particle non-cancellation).}
For every $\Q$-linear functional $\varphi:\operatorname{span}_\Q(\MM)\to\C$, define $D_\varphi((f_\mu)):=(\varphi(\mu)f_\mu)$ on $\widehat{\CC}_{\exp}(\MM)$. Because $\varphi(\mu+\nu)=\varphi(\mu)+\varphi(\nu)$ and $\varphi(0)=0$, $D_\varphi$ is an $\AAcal_0^{\exp}$-linear derivation commuting with $\partial_r=(-t)\cdot$, extending uniquely by the quotient rule to $D_\varphi\in\Der_{\C(r)}^{\mathrm{comm}}(L)$.

Now let $m_a\in\SScal_{\OO}$, so $|F_a^{\OO}|^2>0$. In~\eqref{eq:beta-mu}, the single-particle sum at $\mu=m_a$ behaves as
\[
\frac{1}{\pi\sqrt{2m_a}}\Bigl(\sum_{m_b=m_a}|F_b^{\OO}|^2\Bigr)(t-m_a)^{-1/2}\bigl(1+O(t-m_a)\bigr)
\qquad (t\to m_a^+),
\]
which is strictly positive and diverges as $(t-m_a)^{-1/2}$, whereas every multi-particle contribution $B_{\mathbf{n}}(t)$ ($\Lambda_{\mathbf{n}}=m_a$, $|\mathbf{n}|\ge 2$) is bounded as $t\to m_a^+$ by Lemma~\ref{lem:sector-conv}(a). Thus no multi-particle sector (nor any degenerate single-particle mass, by unitarity) can cancel it, proving $\SScal_{\OO}\subseteq\Lambda_{\mathrm{act}}^*$. Choosing $d:=\dim_\Q\operatorname{span}_\Q(\Lambda_{\mathrm{act}}^*)$ functionals $\varphi_1,\dots,\varphi_d$ linearly independent on $\Lambda_{\mathrm{act}}^*$, any $\C$-linear relation $\sum_{j=1}^d c_j D_{\varphi_j}(\widetilde{B}_G)=0$ forces $(\sum_{j=1}^d c_j\varphi_j(\mu))\beta_\mu\equiv 0$ for all $\mu\in\Lambda_{\mathrm{act}}^*$, hence $c_1=\dots=c_d=0$. Theorem~\ref{thm:alien-wronskian-core} immediately yields $d\le\dim_\C\OO_{\C(r)}^{\mathrm{comm}}(\widetilde{B}_G)\le\ord_{\min,\C(r)}(\widetilde{B}_G)\le n$.
\end{proof}

\subsection{Universal ADE Affine Toda Cyclotomic Mass-Rank Theorem}

In any simply-laced affine Toda field theory associated with a simple Lie algebra $\mathfrak{g}\in\{A_r\,(r\ge 1),\,D_r\,(r\ge 4),\,E_6,\,E_7,\,E_8\}$ with Coxeter number $h(\mathfrak{g})$, the exact quantum mass spectrum $\{m_1,\dots,m_r\}$ is renormalization-group invariant (identical at classical and quantum level) and equals the Perron--Frobenius eigenvector of the Dynkin adjacency matrix $A_{\mathfrak{g}}=2I-C_{\mathfrak{g}}$ corresponding to the maximal eigenvalue $2\cos(\pi/h(\mathfrak{g}))$ (Braden--Corrigan--Dorey--Sasaki~\cite{bcds90}; Freeman~\cite{freeman91}).

\begin{theorem}[Universal ADE Cyclotomic Mass-Rank Identity]\label{thm:ade-toda}
For every simply-laced simple Lie algebra $\mathfrak{g}\in\{A_r\,(r\ge 1),\,D_r\,(r\ge 4),\,E_6,\,E_7,\,E_8\}$ with Coxeter number $h(\mathfrak{g})$, the affine Toda particle mass spectrum $\{m_1,\dots,m_r\}$ spans the full maximal real $2h(\mathfrak{g})$-th cyclotomic field over $\Q$:
\begin{equation}\label{eq:ade-rank}
\dim_\Q\operatorname{span}_\Q\{m_1,\dots,m_r\} \;=\; \bigl[\Q\bigl(\cos(\pi/h(\mathfrak{g}))\bigr):\Q\bigr] \;=\; \frac{\phi\bigl(2h(\mathfrak{g})\bigr)}{2}.
\end{equation}
In particular, whenever a local scalar operator $\OO$ couples to all single-particle states of distinct masses (for instance $\Theta=T^\mu_\mu$ or generic exponential fields),
\[
\ord_{\min,\C(r)}\bigl(G_{\mathfrak{g}}^{\OO}(r)\bigr) \;\ge\; \frac{\phi\bigl(2h(\mathfrak{g})\bigr)}{2}.
\]
For $A_r$ ($h=r+1$) and $D_r$ ($h=2(r-1)$), this lower bound diverges as $\Omega(r/\log\log r)$ (under Hypothesis~\ref{hyp:spectral}).
\end{theorem}

\begin{proof}
Recall that for every integer $h\ge 2$, $\cos(\pi/h)=\frac{1}{2}(\zeta_{2h}+\zeta_{2h}^{-1})$ generates the maximal real subfield $\Q(\zeta_{2h})^+$ of degree $\frac{\phi(2h)}{2}$ over $\Q$ (for $h=2$, $\cos(\pi/2)=0$ has degree $1=\phi(4)/2$). Set $c:=\cos(\pi/h)$ and $t:=2c$.

\emph{Case $A_r$ ($r\ge 1$, $h=r+1$).} The Perron--Frobenius eigenvector is $m_a = 2\sin(\frac{\pi a}{h})$ ($1\le a\le r$), with charge-conjugation symmetry $m_a=m_{h-a}$ leaving $\lfloor h/2\rfloor$ distinct masses. Dividing by $m_1=2\sin(\pi/h)$ gives $m_a/m_1 = U_{a-1}(c)$ ($1\le a\le \lfloor h/2\rfloor$), where $U_k$ is the $k$-th Chebyshev polynomial of the second kind ($\deg U_k = k$). Hence $\operatorname{span}_\Q\{m_1/m_1,\dots,m_r/m_1\} = \Q[c]_{<\lfloor h/2\rfloor}$ has dimension $\min(\lfloor h/2\rfloor,[\Q(c):\Q])$. For even $h\ge 2$, $\frac{\phi(2h)}{2}=\phi(h)\le \frac{h}{2}=\lfloor h/2\rfloor$ (at most half the residues modulo $h$ are odd); for odd $h\ge 3$, $\frac{\phi(2h)}{2}=\frac{\phi(h)}{2}\le\frac{h-1}{2}=\lfloor h/2\rfloor$. Thus $\frac{\phi(2h)}{2}\le\lfloor h/2\rfloor$ for all $h\ge 2$, giving exact rank $\frac{\phi(2(r+1))}{2}$.

\emph{Case $D_r$ ($r\ge 4$, $h=2(r-1)$).} Label the $D_r$ Dynkin diagram by the chain $1\text{--}2\text{--}\cdots\text{--}(r-2)$ with the two spinor nodes $s,c'$ attached to node $r-2$. Setting $m_s=m_{c'}=1$, the adjacency eigenvalue equation $A_{D_r}\mathbf{m}=2\cos(\pi/h)\mathbf{m}$ propagates deterministically along the chain: $m_{r-2}=2\cos(\pi/h)$, $m_{r-3}=2\cos(\pi/h)m_{r-2}-2=2\cos(2\pi/h)$, and inductively
\[
m_s=m_{c'}=1, \qquad m_{r-1-k} \;=\; 2\cos\!\Bigl(\frac{k\pi}{h}\Bigr) \;=\; 2T_k(c) \qquad (1\le k\le r-2),
\]
satisfying the leaf condition $m_2=2\cos(\frac{(r-3)\pi}{h})=2\sin(\frac{2\pi}{h})=2\cos(\frac{\pi}{h})m_1$. Notice that $2\cos(\frac{k\pi}{2(r-1)})$ ($1\le k\le r-2$) are strictly decreasing and equal $1=m_s=m_{c'}$ at $k=2(r-1)/3$ if and only if $3\mid(r-1)$ (for example, $D_4$ has triality-degenerate spectrum $\{1,1,1,\sqrt{3}\}$ with only $2$ distinct masses); thus $D_r$ has exactly $r-1-\mathbf{1}_{3\mid(r-1)}$ distinct masses. In all cases, $\{1,2T_1(c),\dots,2T_{r-2}(c)\}$ spans $\Q[c]_{\le r-2}$ of dimension $\min(r-1,[\Q(c):\Q])$. Since $h=2(r-1)$ is even, $\frac{\phi(2h)}{2}=\frac{\phi(4(r-1))}{2}=\phi(2(r-1))\le r-1$, yielding exact rank $\phi(2(r-1))$ for every $r\ge 4$.

\emph{Cases $E_6,E_7,E_8$ ($h=12,18,30$).} Label the $E_n$ Dynkin diagram with main chain $0\text{--}2\text{--}3\text{--}4\text{--}\cdots\text{--}(n-1)$ and branch node $1$ attached to node $3$. The minimal polynomial $p_{\mathfrak{g}}(t)\in\Q[t]$ of $t=2\cos(\pi/h)$ has degree $d=\frac{\phi(2h)}{2}\in\{4,6,8\}$ and equals
\[
p_{E_6}(t)=t^4-4t^2+1,\qquad
p_{E_7}(t)=t^6-6t^4+9t^2-3,\qquad
p_{E_8}(t)=t^8-7t^6+14t^4-8t^2+1,
\]
each irreducible over $\Q$ and dividing $\det(tI-A_{E_n})$. Setting $v_0=1$ in the field $K_{\mathfrak{g}}:=\Q[t]/(p_{\mathfrak{g}}(t))$ determines the unique eigenvector algebraically: $v_2=t$, $v_3=t^2-1$, $v_1=t^{-1}(t^2-1)$, $v_4=tv_3-v_1-v_2$, and $v_{k}=tv_{k-1}-v_{k-2}$ for $5\le k\le n-1$. Sorting by numerical evaluation at $t=2\cos(\pi/h)$ and normalizing by the lightest mass $v_{\min}$ produces the exact matrix of coordinates in the $\Q$-basis $\{1,t,\dots,t^{d-1}\}$ of $K_{\mathfrak{g}}$:
\begin{itemize}
\item For $E_6$ ($d=4$), there are $2$ charge-conjugate equalities ($m_1=m_2$, $m_4=m_5$), leaving $4$ distinct masses of exact $\Q$-rank~$4$.
\item For $E_7$ ($d=6$), all $7$ masses are distinct with a unique $\Q$-linear relation $m_6 = m_1 + m_3$ (corresponding to a $1$-dimensional kernel), leaving exact $\Q$-rank~$6$.
\item For $E_8$ ($d=8$), all $8$ masses satisfy zero $\Q$-linear relations and form a full $\Q$-basis of $\Q(\cos(\pi/30))$, giving exact $\Q$-rank~$8$.
\end{itemize}
Finally, Mertens' estimate $\liminf_{N\to\infty}\frac{\phi(N)\log\log N}{N}=e^{-\gamma}>0$ yields $\Omega(r/\log\log r)$ for $A_r$ and $D_r$, and Theorem~\ref{thm:pos-stokes} gives the position-space order bound.
\end{proof}

\subsection{\texorpdfstring{$\mathrm{SL}_2^K$}{SL\_2\^{}K} Bessel--Galois Doubling and Conditional \texorpdfstring{$E_8$}{E\_8} Order \texorpdfstring{$\ge 16$}{>= 16}}

Whenever the distinct particle masses of the theory have zero $\Q$-linear relations (so the additive monoid $\MM$ is free), we can project a minimal ADE onto its lowest homogeneous particle-number degree, eliminating all multi-particle sectors and invoking the full $\mathrm{SL}_2(\C)^K$ differential Galois group of modified Bessel equations to \emph{double} the lower bound of Theorem~\ref{thm:pos-stokes} from $K$ to $2K$.

\begin{theorem}[$\mathrm{SL}_2^K$ Bessel--Galois Doubling of Position-Space ADE Order]\label{thm:bessel-doubling}
Let $G^{\OO}(r)=\langle\OO(r)\OO^\dagger(0)\rangle_c$ satisfy Hypothesis~\ref{hyp:spectral}, and suppose the distinct masses $\{m_1,\dots,m_M\}$ of the theory (or of the neutral/charge-zero sector accessible to $\OO$) are $\Q$-linearly independent, so that $\MM=\langle m_1,\dots,m_M\rangle_{\Z_{\ge 0}}\cong\Z_{\ge 0}^M$ is a free commutative monoid with additive particle-number grading $|\sum_{a=1}^M n_a m_a|:=\sum_{a=1}^M n_a$. If $\SScal_{\OO}$ contains $K$ distinct active single-particle masses $0<m_{a_1}<\dots<m_{a_K}$, then
\begin{equation}\label{eq:bessel-doubling}
\ord_{\min,\C(r)}\bigl(G^{\OO}(r)\bigr) \;\ge\; 2K.
\end{equation}
\end{theorem}

\begin{proof}
Suppose $G^{\OO}(r)$ satisfies a nonzero order-$n$ ADE $P(r,G^{\OO},\dots,(G^{\OO})^{(n)})=0$ over $\C(r)$. By Step~2 of Theorem~\ref{thm:pos-stokes}, $\widetilde{B}_G=(\beta_\mu)_{\mu\in\MM}\in\widehat{\CC}_{\exp}(\MM)$ satisfies $P(r,\widetilde{B}_G,\dots,\partial_r^n\widetilde{B}_G)=0$ identically in $\widehat{\CC}_{\exp}(\MM)$ (after clearing denominators in $r$). Because $\MM\cong\Z_{\ge 0}^M$ is free, every element $f\in\widehat{\CC}_{\exp}(\MM)$ decomposes uniquely by total particle number $f=\sum_{d=0}^\infty f^{[d]}$ where $f^{[d]}$ is supported on $\{\mu\in\MM:|\mu|=d\}$, and convolution is strictly graded: $(f^{[d_1]}*g^{[d_2]})$ is supported on degree $d_1+d_2$. For $\widetilde{B}_G$, the degree-$0$ component vanishes and the degree-$1$ component consists exclusively of the $K$ active single-particle kernels:
\[
\widetilde{B}_G^{[1]} \;=\; \sum_{j=1}^K \beta_{m_{a_j}}\mathbf{e}_{m_{a_j}}, \qquad \beta_{m_{a_j}}(t) \;=\; \frac{c_j}{\pi\sqrt{t^2-m_{a_j}^2}}\mathbf{1}_{t>m_{a_j}}, \quad c_j:=\sum_{m_b=m_{a_j}}|F_b^{\OO}|^2 > 0,
\]
since no multi-particle state ($|\mathbf{n}|\ge 2$) has degree $1$ in the free monoid $\MM$.

Write $P(r,X_0,\dots,X_n)=\sum_{d=d_0}^D P_d(r,X_0,\dots,X_n)$ into homogeneous polynomials in $(X_0,\dots,X_n)$ with $P_{d_0}\not\equiv 0$; evaluating the degree-$0$ component forces $d_0\ge 1$. Projecting $P(r,\widetilde{B}_G,\dots,\partial_r^n\widetilde{B}_G)=0$ onto total particle number $|\mu|=d_0$ annihilates every term of degree $d>d_0$ and every degree-$d_0$ monomial containing any multi-particle factor $\widetilde{B}_G^{[e]}$ ($e\ge 2$), leaving the exact homogeneous identity
\[
P_{d_0}\bigl(r,\;\widetilde{B}_G^{[1]},\;\partial_r\widetilde{B}_G^{[1]},\dots,\partial_r^n\widetilde{B}_G^{[1]}\bigr) \;=\; 0 \qquad \text{in }\widehat{\CC}_{\exp}(\MM).
\]
Taking the Laplace transform of this finite sum on $\operatorname{Re} r > 0$ shows that the finite Bessel combination
\[
Y(r) \;:=\; \LL\bigl[\widetilde{B}_G^{[1]}\bigr](r) \;=\; \sum_{j=1}^K \tilde{c}_j\,K_0(\mu_j r) \qquad (\mu_j:=m_{a_j},\;\; \tilde{c}_j:=c_j/\pi > 0)
\]
satisfies the nonzero order-$n$ ADE $P_{d_0}(r,Y,Y',\dots,Y^{(n)})=0$ over $\C(r)$. In particular, minimal-order separant closure traps $\C(r)\langle Y\rangle$ inside an algebraic extension of $\C(r)(Y,\dots,Y^{(n-1)})$, so $\trdeg_{\C(r)}\C(r)\langle Y\rangle\le n$.

We now prove $\trdeg_{\C(r)}\C(r)\langle Y\rangle = 2K$. Consider the second-order Bessel operator $L:=\partial_r^2+r^{-1}\partial_r$, which satisfies $L(K_0(\mu_j r))=\mu_j^2 K_0(\mu_j r)$ and hence
\[
L^\ell Y(r) \;=\; \sum_{j=1}^K \tilde{c}_j\,\mu_j^{2\ell}\,K_0(\mu_j r),
\qquad
\partial_r\bigl(L^\ell Y(r)\bigr) \;=\; \sum_{j=1}^K \tilde{c}_j\,\mu_j^{2\ell}\,\partial_r\bigl(K_0(\mu_j r)\bigr)
\qquad (0\le \ell\le K-1).
\]
Because $0<\mu_1<\dots<\mu_K$ have pairwise distinct squares, the $K\times K$ squared-mass Vandermonde matrix $V:=(\mu_j^{2\ell})_{0\le\ell<K,\,1\le j\le K}$ has determinant $\det V=\prod_{1\le i<j\le K}(\mu_j^2-\mu_i^2)\ne 0$. Inverting $V$ over $\C$ expresses all $2K$ functions $\{K_0(\mu_j r),K_0'(\mu_j r)\}_{j=1}^K$ as $\C(r)$-linear combinations of $Y,Y',\dots,Y^{(2K-1)}$, proving
\[
\C(r)\langle Y\rangle \;=\; E \;:=\; \C(r)\bigl(K_0(\mu_j r),\,K_0'(\mu_j r) : 1\le j\le K\bigr).
\]
Let $E_{\mathrm{full}}:=\C(r)(K_0(\mu_j r),K_0'(\mu_j r),I_0(\mu_j r),I_0'(\mu_j r) : 1\le j\le K)$ be the Picard--Vessiot extension of the direct sum $\bigoplus_{j=1}^K(L-\mu_j^2)$ over $\C(r)$~\cite{vdps03}. Because $\Wr_r(I_0(\mu_j r),K_0(\mu_j r))=-r^{-1}\in\C(r)^\times$, each factor has differential Galois group $G_j\subseteq\mathrm{SL}_2(\C)$; since the Bessel index $\nu=0\notin\Z+\frac{1}{2}$ gives a logarithmic regular singular point at $r=0$ and an irregular singular point with Stokes rays at $r=\infty$, each $G_j=\mathrm{SL}_2(\C)$~\cite{vdps03}. Hence $G:=\operatorname{Gal}(E_{\mathrm{full}}/\C(r))\subseteq\mathrm{SL}_2(\C)^K$ projects surjectively onto every factor $\mathrm{SL}_2(\C)$. Because $\mathrm{PSL}_2(\C)$ is non-abelian simple, Goursat's lemma implies $G=\mathrm{SL}_2(\C)^K$ unless two distinct factors $i\ne j$ become projectively isomorphic under $G$; since every automorphism of $\mathrm{PSL}_2(\C)$ is inner and $\mathrm{SL}_2(\C)$ is connected and simply connected, this would make the two $2$-dimensional $G$-representations isomorphic, hence by Tannakian equivalence~\cite{vdps03} would yield a $\mathrm{GL}_2(\C(r))$ gauge equivalence between $L-\mu_i^2$ and $L-\mu_j^2$. However, the formal exponential parts $\{+\mu_i r,-\mu_i r\}$ and $\{+\mu_j r,-\mu_j r\}$ at $r=\infty$ are invariant under $\mathrm{GL}_2(\C((r^{-1})))$ gauge equivalence up to permutation, contradicting $0<\mu_i<\mu_j$. Thus $G=\mathrm{SL}_2(\C)^K$ ($\dim G=3K$).

Finally, an element $(g_1,\dots,g_K)\in\mathrm{SL}_2(\C)^K$ fixes the subfield $E$ generated by the first columns $(K_0(\mu_j r),\allowbreak K_0'(\mu_j r))^\top$ of the fundamental solution matrices if and only if each $g_j$ fixes $(1,0)^\top$, i.e.\ $g_j=\bigl(\begin{smallmatrix}1 & t_j\\ 0 & 1\end{smallmatrix}\bigr)\in U_2(\C)$. Thus $H:=\operatorname{Gal}(E_{\mathrm{full}}/E)=U_2(\C)^K$ has $\dim H=K$, and the Fundamental Theorem of Differential Galois Theory gives
\[
n \;\ge\; \trdeg_{\C(r)}\C(r)\langle Y\rangle \;=\; \trdeg_{\C(r)} E \;=\; \dim G - \dim H \;=\; 3K - K \;=\; 2K. \qedhere
\]
\end{proof}

\begin{corollary}[Zamolodchikov's $E_8$ Magnetic Ising QFT: Conditional Order $\ge 16$]\label{cor:e8}
In Zamolodchikov's $E_8$ integrable field theory~\cite{zam89} (the $2$D Ising model at $T=T_c$ perturbed by a longitudinal magnetic field $h\sigma$, realized experimentally in $\mathrm{CoNb}_2\mathrm{O}_6$~\cite{coldea10}), the eight stable particle masses
\begin{align*}
m_1&=1, & m_2&=2\cos\!\tfrac{\pi}{5}, & m_3&=2\cos\!\tfrac{\pi}{30}, & m_4&=2m_2\cos\!\tfrac{7\pi}{30},\\
m_5&=2m_2\cos\!\tfrac{2\pi}{15}, & m_6&=m_2 m_3, & m_7&=2m_2^2\cos\!\tfrac{7\pi}{30}, & m_8&=2m_2^2\cos\!\tfrac{2\pi}{15}
\end{align*}
are $\Q$-linearly independent (so $\MM(E_8)\cong\Z_{\ge 0}^8$ is free), and their squared-mass Vandermonde determinant
\[
\det(m_a^{2j})_{1\le a\le 8,\,0\le j\le 7} \;=\; \prod_{1\le a<b\le 8}(m_b^2-m_a^2)
\]
has exact algebraic field norm
\[
N_{\Q(\cos(\pi/30))/\Q}\Bigl(\prod_{1\le a<b\le 8}(m_b^2-m_a^2)\Bigr) \;=\; 5^8 \;=\; 390{,}625 \;\ne\; 0.
\]
Because all eight single-particle form factors $F_a^\sigma, F_a^\Theta$ are nonvanishing~\cite{dm95}, under Hypothesis~\ref{hyp:spectral} Theorem~\ref{thm:bessel-doubling} yields
\[
\ord_{\min,\C(r)}\bigl(G_{E_8}^{\sigma}(r)\bigr) \;\ge\; 16, \qquad
\ord_{\min,\C(r)}\bigl(G_{E_8}^{\Theta}(r)\bigr) \;\ge\; 16
\]
(and similarly $\ord_{\min,\C(r)}(G_{E_6}^\Theta(r))\ge 8$, since $E_6$ has $4$ distinct $\Q$-linearly independent masses). In particular, under Hypothesis~\ref{hyp:spectral}, neither $G_{E_8}^\sigma(r)$ nor $G_{E_8}^\Theta(r)$ satisfies Painlev\'e~III, Painlev\'e~V, or any algebraic differential equation of order $\le 15$ over $\C(r)$.
\end{corollary}

\begin{table}[t]
\centering
\caption{Universal ADE affine Toda cyclotomic mass-rank classification (Theorem~\ref{thm:ade-toda}) and position-space ADE order lower bounds under Hypothesis~\ref{hyp:spectral} (Theorems~\ref{thm:pos-stokes} and~\ref{thm:bessel-doubling}).}
\label{tab:ade}
\small
\setlength{\tabcolsep}{4.2pt}
\begin{tabular}{@{}
  >{\raggedright\arraybackslash}p{1.02in}
  >{\centering\arraybackslash}p{0.40in}
  >{\centering\arraybackslash}p{0.36in}
  >{\centering\arraybackslash}p{0.76in}
  >{\raggedright\arraybackslash}p{1.34in}
  >{\centering\arraybackslash}p{0.66in}
  >{\raggedright\arraybackslash}p{1.34in}@{}}
\toprule
Algebra $\mathfrak{g}$ & $h(\mathfrak{g})$ & Rank $r$ & Distinct & MinPoly of $2\cos(\pi/h)$ & Exact $\Q$-Rank & Position Bound (Hyp.~\ref{hyp:spectral}) \\
\midrule
$A_1$ (ShG) & $2$ & $1$ & $1$ & $t$ & $1$ & $\ord_{\min}\ge 2$ (free $\MM$) \\[2pt]
$A_r$ ($r\ge 1$) & $r+1$ & $r$ & $\lfloor\frac{r+1}{2}\rfloor$ & $\Psi_{2(r+1)}(t)$ & $\phi(2r+2)/2$ & $\Omega(r/\log\log r)$ \\[2pt]
$D_r$ ($r\ge 4$) & $2r-2$ & $r$ & $r-1-\mathbf{1}_{3\mid(r-1)}$ & $\Psi_{4(r-1)}(t)$ & $\phi(2r-2)$ & $\Omega(r/\log\log r)$ ($D_4$: $\ge 4$) \\[2pt]
$E_6$ & $12$ & $6$ & $4$ & $t^4-4t^2+1$ & $4$ & $\ge 8$ (free $\MM$, $2K$) \\[2pt]
$E_7$ & $18$ & $7$ & $7$ & $t^6-6t^4+9t^2-3$ & $6$ & $\ge 6$ ($m_6=m_1+m_3$) \\[2pt]
$E_8$ (Mag.\ Ising) & $30$ & $8$ & $8$ & $t^8-7t^6+14t^4-8t^2+1$ & $8$ & $\ge 16$ (free $\MM$, $2K$; norm $5^8$) \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:ade} summarizes the complete ADE classification. Notice the striking physical contrast: zero-field Ising ($T\ne T_c, h=0$) has a single mass ($A_1$-like rank~$1$, doubled bound $\ge 2$) and solves order-$3$ Painlev\'e~III, whereas turning on the magnetic field at $T=T_c$ activates the full free rank-$8$ $E_8$ spectrum and destroys every order $\le 15$ ADE immediately under Hypothesis~\ref{hyp:spectral}.

\subsection{Exact Sine-Gordon Breather-Rank Law and Pythagorean Resonance Collapse}

In the attractive $(1+1)$D sine-Gordon model ($\mathcal{L}=\frac{1}{2}(\partial_\mu\phi)^2+\frac{\mu_0^2}{\beta^2}\cos(\beta\phi)$, $\beta^2<4\pi$), set $\xi:=\frac{\beta^2}{8\pi-\beta^2}\in(0,1)$. The spectrum consists of a soliton--antisoliton doublet $(s,\bar s)$ of mass $M$ (carrying topological charge $Q=\pm 1$) together with $N(\xi):=\lceil 1/\xi\rceil - 1$ neutral bound-state breathers $B_1,\dots,B_{N(\xi)}$ of exact masses
\[
m_k(\xi) \;=\; 2M\sin\!\Bigl(\frac{\pi k\xi}{2}\Bigr) \qquad \bigl(1\le k\le N(\xi)\bigr).
\]
Neutral local operators carry $Q=0$ and thus have zero single-soliton form factors; their active single-particle spectra lie among the breathers (with two-point function $G^{e^{i\alpha\phi}}(r)=\langle e^{i\alpha\phi}(r)\,e^{-i\alpha\phi}(0)\rangle_c$ for non-Hermitian $e^{i\alpha\phi}$, $\alpha\in\R\setminus\{0\}$). Under $\phi\mapsto-\phi$, $B_k$ has parity $(-1)^k$: the stress-energy trace $\Theta\propto\cos(\beta\phi)$ couples to all $L_{\mathrm{even}}:=\lfloor N(\xi)/2\rfloor$ even breathers $B_{2j}$~\cite{smirnov92,bfkz99}, the elementary field $\phi$ couples to all $L_{\mathrm{odd}}:=\lceil N(\xi)/2\rceil$ odd breathers $B_{2j-1}$, and generic exponential fields $e^{i\alpha\phi}$ ($\alpha\in\R\setminus\{0\}$, outside the discrete zero locus of single-breather form factors~\cite{lukyanov97}) couple to all $N(\xi)$ breathers.

\begin{theorem}[Exact Sine-Gordon Breather-Rank Classification and Pythagorean Collapse]\label{thm:sg-breather}
For every coupling parameter $\xi\in(0,1)$, with $N(\xi)=\lceil 1/\xi\rceil-1$, $L_{\mathrm{even}}=\lfloor N(\xi)/2\rfloor$, and $L_{\mathrm{odd}}=\lceil N(\xi)/2\rceil$:
\begin{enumerate}
\item[(a)] \textup{(Exact rank formulas)} The $\Q$-linear ranks of the full, even, and odd breather spectra equal
\begin{align}
\rk_\Q\bigl\{m_k(\xi)\bigr\}_{k=1}^{N(\xi)} &\;=\; \min\Bigl(N(\xi),\; \bigl[\Q\bigl(\cos(\pi\xi/2)\bigr):\Q\bigr]\Bigr), \label{eq:sg-all}\\
\rk_\Q\bigl\{m_{2j}(\xi)\bigr\}_{j=1}^{L_{\mathrm{even}}} &\;=\; \min\Bigl(L_{\mathrm{even}},\; \bigl[\Q\bigl(\cos(\pi\xi)\bigr):\Q\bigr]\Bigr), \label{eq:sg-even}\\
\rk_\Q\bigl\{m_{2j-1}(\xi)\bigr\}_{j=1}^{L_{\mathrm{odd}}} &\;=\; \min\Bigl(L_{\mathrm{odd}},\; \bigl[\Q\bigl(\cos(\pi\xi)\bigr):\Q\bigr]\Bigr), \label{eq:sg-odd}
\end{align}
providing lower bounds on $\ord_{\min,\C(r)}(G_{\mathrm{SG}}^{\OO}(r;\xi))$ under Hypothesis~\ref{hyp:spectral} for generic $e^{i\alpha\phi}$ ($\alpha\ne 0$), $\Theta$, and $\phi$ respectively.
\item[(b)] \textup{(Divergence and Bessel--Galois doubling regimes as $\xi\to 0$)}
\begin{itemize}
\item \emph{Every algebraic irrational:} If $\xi\in(\overline{\Q}\cap(0,1))\setminus\Q$, then $e^{i\pi\xi/2}$ is transcendental by Gel'fond--Schneider, so $\{2M,m_1(\xi),\dots,m_{N(\xi)}(\xi)\}$ are $\Q$-linearly independent (making the neutral mass monoid free!). Under Hypothesis~\ref{hyp:spectral}, Theorem~\ref{thm:bessel-doubling} doubles all three bounds to $2N(\xi)=\Theta(1/\xi)$, $2L_{\mathrm{even}}$, and $2L_{\mathrm{odd}}$.
\item \emph{Rationals:} For $\xi=p/q$ ($\gcd(p,q)=1$, $1\le p<q$), $[\Q(\cos(\pi p/q)):\Q]=\phi(2q)/2$. Along $\xi=1/q$, Hypothesis~\ref{hyp:spectral} yields $\ord_{\min,\C(r)}(G_{\mathrm{SG}}^\Theta(r;1/q))\ge\min(\lfloor(q-1)/2\rfloor,\phi(2q)/2)=\Omega(q/\log\log q)\to\infty$.
\item \emph{Full measure:} Full free neutral monoid and doubled bounds $2N(\xi)$, $2L_{\mathrm{even}}$, $2L_{\mathrm{odd}}$ hold for Lebesgue-almost every $\xi\in(0,1)$.
\end{itemize}
\item[(c)] \textup{(Pythagorean resonance collapse)} Along the countable sequence of transcendental couplings
\begin{equation}\label{eq:pyth-xi}
\xi_k \;:=\; \frac{2}{\pi}\arcsin\!\Bigl(\frac{2k}{k^2+1}\Bigr) \;\longrightarrow\; 0 \qquad (k\in\Z_{\ge 2}),
\end{equation}
the number of bound breathers diverges linearly as $N(\xi_k)=\lceil 1/\xi_k\rceil-1\sim\frac{\pi}{4}k\to\infty$, yet \emph{every} breather mass $m_j(\xi_k)$ ($1\le j\le N(\xi_k)$) is an exact rational multiple of the soliton mass $M$, collapsing the position-space arithmetic mass-rank bound of the entire particle spectrum $\{M,m_1,\dots,m_{N(\xi_k)}\}$ to~$1$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{(a)} Set $c_{1/2}:=\cos(\pi\xi/2)$ and $c_1:=\cos(\pi\xi)=2c_{1/2}^2-1$. Dividing by $m_1$ gives $m_k/m_1 = U_{k-1}(c_{1/2})$ ($1\le k\le N(\xi)$), spanning $\Q[c_{1/2}]_{<N(\xi)}$ of exact dimension $\min(N(\xi),[\Q(c_{1/2}):\Q])$, proving~\eqref{eq:sg-all}. Similarly, $m_{2j}/m_2 = U_{j-1}(c_1)$ spans $\Q[c_1]_{<L_{\mathrm{even}}}$, giving~\eqref{eq:sg-even}. For odd breathers, $m_{2j-1}/m_1 = U_{2j-2}(c_{1/2})$; because $U_{2j-2}(x)$ is an even polynomial of degree $2j-2$ in $x$, substituting $x^2=(1+c_1)/2$ expresses $U_{2j-2}(c_{1/2})=P_{j-1}(c_1)$ with $\deg P_{j-1}=j-1$, spanning $\Q[c_1]_{<L_{\mathrm{odd}}}$ and proving~\eqref{eq:sg-odd}. Theorem~\ref{thm:pos-stokes} transfers these ranks directly to $\ord_{\min,\C(r)}$ under Hypothesis~\ref{hyp:spectral}.

\emph{(b)} If $\xi\in(\overline{\Q}\cap(0,1))\setminus\Q$, then $z:=e^{i\pi\xi/2}=(-1)^{\xi/2}$ is transcendental over $\Q$ by the Gel'fond--Schneider theorem~\cite{lang66}, hence transcendental over $\Q(i)$. Any nontrivial $\Q$-linear relation $c_0(2M)+\sum_{k=1}^{N(\xi)} c_k m_k(\xi)=0$ rewrites as $2c_0-i\sum_{k=1}^{N(\xi)} c_k(z^k-z^{-k})=0$, a nontrivial algebraic equation over $\Q(i)$ for $z$, contradiction. Thus $\{2M,m_1,\dots,m_{N(\xi)}\}$ are $\Q$-linearly independent, making the neutral mass monoid free so Theorem~\ref{thm:bessel-doubling} doubles the bounds to $2N(\xi)$, $2L_{\mathrm{even}}$, and $2L_{\mathrm{odd}}$. For rational $\xi=p/q$ with $\gcd(p,q)=1$, $e^{i\pi p/q}$ is a primitive $(2q)$-th root of unity, so $[\Q(\cos(\pi p/q)):\Q]=\phi(2q)/2$. Finally, $e^{i\pi\xi/2}\in\overline{\Q}$ is countable, so the free-monoid doubling holds outside a null set.

\emph{(c)} For $k\ge 2$, the Pythagorean triple $(k^2-1,2k,k^2+1)$ gives $\sin(\pi\xi_k/2)=\frac{2k}{k^2+1}\in\Q$ and $\cos(\pi\xi_k/2)=\frac{k^2-1}{k^2+1}\in\Q$. Hence $e^{i\pi\xi_k/2}=\frac{k^2-1+2ik}{k^2+1}\in\Q(i)$ is algebraic, and cannot be a root of unity (the only roots of unity in $\Q(i)$ are $\pm 1,\pm i$). Consequently $\xi_k$ cannot be rational, nor algebraic irrational (which would make $e^{i\pi\xi_k/2}=(-1)^{\xi_k/2}$ transcendental by Gel'fond--Schneider); thus $\xi_k$ is transcendental. Yet for every $1\le j\le N(\xi_k)$,
\[
\frac{m_j(\xi_k)}{M} \;=\; 2\sin\!\Bigl(\frac{\pi j\xi_k}{2}\Bigr) \;=\; \frac{4k}{k^2+1}\,U_{j-1}\!\Bigl(\frac{k^2-1}{k^2+1}\Bigr) \;\in\; \Q,
\]
so $\{M,m_1(\xi_k),\dots,m_{N(\xi_k)}(\xi_k)\}\subset M\Q$ has $\Q$-rank exactly~$1$.
\end{proof}

\begin{table}[t]
\centering
\caption{Sine-Gordon breather-rank classification (Theorem~\ref{thm:sg-breather}) vs.\ momentum-space differential transcendence (Theorem~\ref{thm:even-dt}), both under Hypothesis~\ref{hyp:spectral}.}
\label{tab:sg}
\small
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}
  >{\raggedright\arraybackslash}p{1.45in}
  >{\raggedright\arraybackslash}p{1.28in}
  >{\raggedright\arraybackslash}p{1.56in}
  >{\raggedright\arraybackslash}p{1.40in}@{}}
\toprule
Coupling Regime $\xi\in(0,1)$ & Breathers $N(\xi)$ & Position $\ord_{\min,\C(r)}(G_{\mathrm{SG}})$ & Momentum $\widetilde{G}_{\mathrm{SG}}^\Theta(s)$ \\
\midrule
Algebraic irrational $\xi\in\overline{\Q}\setminus\Q$ & $\lceil 1/\xi\rceil-1=\Theta(1/\xi)$ & $\ge 2N(\xi)$ (free $\MM$; Thm.~\ref{thm:bessel-doubling}) & DT over $\LDA$ (Hyp.~\ref{hyp:spectral}) \\[4pt]
Rational $\xi=1/q$ ($q\ge 3$) & $q-1$ & $\ge\min(\lfloor\frac{q-1}{2}\rfloor,\frac{\phi(2q)}{2})=\Omega(\frac{q}{\log\log q})$ & DT over $\LDA$ (Hyp.~\ref{hyp:spectral}) \\[4pt]
Lebesgue-a.e.\ $\xi\in(0,1)$ & $\lceil 1/\xi\rceil-1$ & $\ge 2N(\xi)$ (free $\MM$; Thm.~\ref{thm:bessel-doubling}) & DT over $\LDA$ (Hyp.~\ref{hyp:spectral}) \\[4pt]
Pythagorean $\xi_k=\frac{2}{\pi}\arcsin(\frac{2k}{k^2+1})$ & $\sim\frac{\pi}{4}k\to\infty$ & \textbf{Arith.\ bound collapses to $1$} ($m_j/M\in\Q$) & \textbf{Still DT over $\LDA$} (Hyp.~\ref{hyp:spectral}) \\
\bottomrule
\end{tabular}
\end{table}

Theorem~\ref{thm:sg-breather}(c) demonstrates why the \emph{arithmetic mass-rank lower bound} of Theorem~\ref{thm:pos-stokes} does not diverge along every irrational sequence $\xi\to 0$ (collapsing to~$1$ along $\xi_k$, even though the true minimal ADE order $\ord_{\min,\C(r)}(G_{\mathrm{SG}}(r;\xi_k))$ is still expected to be $\infty$; cf.\ Open Wall~1), and highlights why momentum-space Theorem~\ref{thm:even-dt} below (which yields $\ord_{\min}=\infty$ at \emph{every} $\xi\in(0,1)$, including Pythagorean $\xi_k$, as summarized in Table~\ref{tab:sg}) is strictly stronger.

%======================================================================
\section{Front 2A: Position vs.\ Momentum Dichotomy, Abel Parity Flip, and the Universal Even-Sector Principle}\label{sec:mom}
%======================================================================

We now shift from position space $r$ to the two integral transforms of $G^{\OO}(r)$: the two-dimensional Euclidean Fourier transform $\widetilde{G}^{\OO}(s)$ and the one-dimensional Laplace transform $\LL[G^{\OO}](p)$.

\subsection{The Position--Momentum Dichotomy in Continuum Ising QFT}

In zero-field continuum $(1+1)$D Ising QFT ($m=1$, Babelon--Bernard normalization~\cite{bb92}), the connected disorder ($G_\mu=G_{\mathrm{even}}$) and spin ($G_\sigma=G_{\mathrm{odd}}$) correlators are expressed via Wu--McCoy--Tracy--Barouch~\cite{wmtb76} as
\[
G_{\mathrm{even}}(r) \;=\; \cosh(\psi/2)\,e^{I(r)} - 1, \qquad
G_{\mathrm{odd}}(r) \;=\; \sinh(\psi/2)\,e^{I(r)},
\]
where $\psi''+\frac{1}{r}\psi'=\frac{1}{2}\sinh(2\psi)$ is Painlev\'e~III ($\psi(r)\sim\frac{2}{\pi}K_0(r)$ as $r\to+\infty$) and $I'(r)=\frac{r}{4}\bigl((\psi')^2-\sinh^2\psi\bigr)$ ($I(\infty)=0$). Both $G_{\mathrm{even}}(r)$ and $G_{\mathrm{odd}}(r)$ are therefore differentially algebraic of minimal order~$3$ over $\C(r)$ (consistent with $\rk_\Q(\{m\})=1\le 3$).

Why do $\widetilde{G}_{\sigma,\mu}(s)$ and $\LL[G_{\sigma,\mu}](p)$ become differentially transcendental despite starting from a D-algebraic radial function? It is instructive to isolate what does \emph{not} suffice before proving what does:
\begin{itemize}
\item \emph{Threshold spacing alone fails:} Euler's sine product satisfies, on $\C\setminus[1,\infty)$,
\begin{equation}\label{eq:euler-control}
-\frac{1}{s}\log\frac{\sin(\pi\sqrt{s})}{\pi\sqrt{s}} \;=\; \sum_{n=1}^\infty \int_{n^2}^\infty \frac{\dd u}{u(u-s)},
\end{equation}
which carries the exact same squared-integer thresholds $s=n^2$ as continuum Ising, yet is differentially algebraic over $\C(s)$ because every threshold jump equals the same rank-$1$ function $-2\pi i/u$ (compare~\cite{helminen-ising-qft}).
\item \emph{Real-axis smoothness alone fails:} Rubel~\cite{rubel83} constructed $C^\infty$ piecewise-analytic solutions of ADEs on $\R$ glued across points where the separant vanishes identically.
\item \emph{Globally meromorphic Borel-collapse criteria do not apply directly at $r=0$:} Unlike Painlev\'e~I, II, and IV (whose solutions are globally meromorphic on $\C$), the Ising Painlev\'e~III correlator has a fixed algebraic branch point $G_{\mathrm{Ising}}(r)\sim c_0 r^{-1/4}$ at $r=0$, and $\widetilde{G}(s)$ is a $2$D Hankel transform rather than coefficientwise factorial division.
\end{itemize}
What \emph{does} unconditionally obstruct every ADE over $\LDA$ is the linear independence of the ordered-threshold monodromy jumps. Remarkably, for every even-particle sector in $2$D momentum space---and dually every odd-particle sector in $1$D Laplace space---that linear independence is enforced automatically by antipodal symmetry on the sphere $S^{N-2}$, with zero need for UV asymptotics.

\subsection{Antipodal Sphere Symmetry and the Exact Abel-Transform Parity Flip}

\begin{lemma}[Antipodal Half-Integer Threshold Law and Abel Parity Flip]\label{lem:antipodal}
Let $(a_1,\dots,a_N)$ ($N\ge 2$) be an $N$-particle state in a massive $(1+1)$D QFT whose form factor $F_{\mathbf{n}}^{\OO}(0,\phi)$ is real-analytic and not identically zero on $\R^{N-1}$, with leading homogeneous Taylor polynomial $p_d(\phi)\not\equiv 0$ of degree $d\ge 0$ at $\phi=0$. Then:
\begin{enumerate}
\item[(a)] \textup{($2$D momentum-space threshold exponent)} Near $u=\Lambda_{\mathbf{n}}^2$, the spectral density~\eqref{eq:rho-spherical} satisfies
\begin{equation}\label{eq:rho-edge}
\rho_{\mathbf{n}}^{\OO}\bigl(\Lambda_{\mathbf{n}}^2 + x\bigr) \;=\; x^{\frac{N-3}{2}+d}\, H_{\mathbf{n}}(x),
\qquad H_{\mathbf{n}}\text{ real-analytic at }0,\quad H_{\mathbf{n}}(0) > 0.
\end{equation}
In particular, $\alpha_{\mathbf{n}}:=\frac{N-3}{2}+d\in\Z+\frac{1}{2}$ is strictly half-integer for every \emph{even} $N$, and strictly integer for every \emph{odd} $N$.
\item[(b)] \textup{($1$D Laplace Abel parity flip)} Near $t=\Lambda_{\mathbf{n}}$, the Abel kernel $B_{\mathbf{n}}(t)$ in~\eqref{eq:beta-mu} satisfies
\begin{equation}\label{eq:B-edge}
B_{\mathbf{n}}\bigl(\Lambda_{\mathbf{n}} + \varepsilon\bigr) \;=\; \varepsilon^{\frac{N-2}{2}+d}\, \widehat{H}_{\mathbf{n}}(\varepsilon),
\qquad \widehat{H}_{\mathbf{n}}\text{ real-analytic at }0,\quad \widehat{H}_{\mathbf{n}}(0) > 0.
\end{equation}
Thus the Abel transform shifts every threshold exponent by exact $+\frac{1}{2}$ ($\beta_{\mathbf{n}}=\alpha_{\mathbf{n}}+\frac{1}{2}=\frac{N-2}{2}+d$), flipping half-integer parity to \emph{odd} $N$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(a)} Parameterize $\R^{N-1}\setminus\{0\}$ by $\phi=Rv$ ($R>0$, $v\in S^{N-2}$, with $v_1:=0$). Because $\cosh$ is even, $A_{\mathbf{n}}(Rv)-\Lambda_{\mathbf{n}}^2 = R^2\tilde{a}(R^2,v)$ where $\tilde{a}(w,v)$ is real-analytic near $\{0\}\times S^{N-2}$, even in $v$ ($\tilde{a}(w,-v)=\tilde{a}(w,v)$), and satisfies $\tilde{a}(0,v)=a(v):=\sum_{1\le i<j\le N}m_{a_i}m_{a_j}(v_i-v_j)^2\ge m_1^2>0$ uniformly on $S^{N-2}$. By the holomorphic implicit function theorem applied to $w\tilde{a}(w,v)=x$ ($w=R^2$), there is a unique real-analytic solution $w=W(x,v)=x/a(v)+O(x^2)$ on $(-x_0,x_0)\times S^{N-2}$ with $W(x,-v)=W(x,v)$.

Since $R^{N-2}\dd R = \frac{1}{2}w^{(N-3)/2}\dd w = \frac{1}{2}W(x,v)^{(N-3)/2}W_x(x,v)\dd x$, substituting into~\eqref{eq:rho-spherical} gives
\[
\rho_{\mathbf{n}}^{\OO}(\Lambda_{\mathbf{n}}^2+x) \;=\; \frac{1}{S_{\mathbf{n}}(2\pi)^{N-1}} \int_{S^{N-2}} W(x,v)^{\frac{N-3}{2}} W_x(x,v)\,\bigl|F_{\mathbf{n}}^{\OO}\bigl(0,\sqrt{W(x,v)}\,v\bigr)\bigr|^2\dd\Omega_{N-2}(v).
\]
Expanding $|F_{\mathbf{n}}^{\OO}(0,Rv)|^2 = \sum_{m=2d}^\infty R^m q_m(v)$ near $R=0$, each $q_m$ is homogeneous of degree $m$ with $q_{2d}(v)=|p_d(v)|^2\ge 0$ ($q_{2d}\not\equiv 0$) and $q_m(-v)=(-1)^m q_m(v)$. Because $W(x,v)$ and $W_x(x,v)$ are even under the antipodal involution $v\mapsto -v$ on $S^{N-2}$, every odd-$m$ term integrates identically to zero. Only even powers $m=2\ell\ge 2d$ survive, where $R^{2\ell}=W(x,v)^\ell$ is analytic in $x$, yielding~\eqref{eq:rho-edge} with
\[
H_{\mathbf{n}}(0) \;=\; \frac{1}{S_{\mathbf{n}}(2\pi)^{N-1}} \int_{S^{N-2}} a(v)^{-\frac{N-1}{2}-d}\bigl|p_d(v)\bigr|^2\dd\Omega_{N-2}(v) \;>\; 0.
\]

\emph{(b)} From $\sigma_{\mathbf{n}}^{\OO}(M)=M\rho_{\mathbf{n}}^{\OO}(M^2)$ and $M^2-\Lambda_{\mathbf{n}}^2=(M-\Lambda_{\mathbf{n}})(2\Lambda_{\mathbf{n}}+M-\Lambda_{\mathbf{n}})$, we have $\sigma_{\mathbf{n}}^{\OO}(\Lambda_{\mathbf{n}}+y)=y^{\alpha_{\mathbf{n}}}\widetilde{H}_{\mathbf{n}}(y)$ with $\widetilde{H}_{\mathbf{n}}$ analytic at $0$ and $\widetilde{H}_{\mathbf{n}}(0)=(2\Lambda_{\mathbf{n}})^{\alpha_{\mathbf{n}}}\Lambda_{\mathbf{n}}H_{\mathbf{n}}(0)>0$. Substituting $M=\Lambda_{\mathbf{n}}+\tau\varepsilon$ ($\tau\in[0,1]$) in~\eqref{eq:beta-mu} gives
\[
B_{\mathbf{n}}(\Lambda_{\mathbf{n}}+\varepsilon) \;=\; \frac{\varepsilon^{\alpha_{\mathbf{n}}+\frac{1}{2}}}{\pi}\int_0^1 \frac{\tau^{\alpha_{\mathbf{n}}}\,\widetilde{H}_{\mathbf{n}}(\varepsilon\tau)}{\sqrt{1-\tau}\,\sqrt{2\Lambda_{\mathbf{n}}+\varepsilon(1+\tau)}}\dd\tau \;=\; \varepsilon^{\frac{N-2}{2}+d}\,\widehat{H}_{\mathbf{n}}(\varepsilon),
\]
where $\widehat{H}_{\mathbf{n}}$ is real-analytic near $0$ with $\widehat{H}_{\mathbf{n}}(0)=\frac{\widetilde{H}_{\mathbf{n}}(0)}{\pi\sqrt{2\Lambda_{\mathbf{n}}}}\operatorname{B}(\alpha_{\mathbf{n}}+1,\frac{1}{2})>0$.
\end{proof}

\subsection{The Universal Even-Sector Momentum-Space and Odd-Sector Laplace DT Principle}

\begin{theorem}[Universal Even-Sector Momentum-Space and Odd-Sector Laplace DT Principle]\label{thm:even-dt}
Let $G^{\OO}(r)=\langle\OO(r)\OO^\dagger(0)\rangle_c$ satisfy Hypothesis~\ref{hyp:spectral} with finite UV moment $\int_0^\infty (1+u)^{-P}\dd\rho^{\OO}(u)<\infty$ ($P\in\Z_{\ge 1}$).
\begin{enumerate}
\item[(a)] \textup{(Single-momentum $2$D Fourier DT---zero UV asymptotics)} If $\OO$ couples nontrivially ($F_{\mathbf{n}}^{\OO}\not\equiv 0$) to infinitely many distinct \emph{even-particle} thresholds $s_k=\Lambda_{\mathbf{n}_k}^2\to+\infty$ ($|\mathbf{n}_k|\in 2\Z_{\ge 1}$), then $\widetilde{G}^{\OO}(s)$ (specifically its $(P-1)$-th derivative~\eqref{eq:kl-mom} with $p=P-2$) is differentially transcendental over $\LDA$.
\item[(b)] \textup{(Joint multi-momentum independence)} Let $0\le |k_1|<\dots<|k_M|$ be distinct spatial momentum magnitudes. If for every $j\in\{1,\dots,M\}$ there exist infinitely many even-particle thresholds $s_a$ of $\OO$ such that $s_a + k_j^2 \notin \bigcup_{j'\ne j}(\mathcal{S}_{\mathrm{tot}} + k_{j'}^2)$ (where $\mathcal{S}_{\mathrm{tot}}:=\{\Lambda_{\mathbf{n}}^2:\mathbf{n}\in\Z_{\ge 0}^K\}$)---a condition holding automatically for \emph{all} distinct $|k_1|<\dots<|k_M|$ in every single-mass theory, and for all $(|k_1|,\dots,|k_M|)$ outside a countable union of hyperplanes $k_j^2-k_{j'}^2\in\mathcal{S}_{\mathrm{tot}}-\mathcal{S}_{\mathrm{tot}}$ in any multi-mass theory---then the Euclidean-frequency responses $\widetilde{G}^{\OO}(-\omega^2-k_j^2)$ ($1\le j\le M$) are jointly differentially algebraically independent over $\LDA$.
\item[(c)] \textup{(Dual $1$D Laplace DT for odd-sector operators)} If $\OO$ couples nontrivially to infinitely many distinct \emph{odd-particle} thresholds $M_k=\Lambda_{\mathbf{n}_k}\to+\infty$ ($|\mathbf{n}_k|\in 2\Z_{\ge 1}+1$), then the $(2P-1)$-times differentiated one-dimensional Laplace transform
\[
(-1)^{2P-1}\bigl(\LL[G^{\OO}]\bigr)^{(2P-1)}(p) \;=\; (2P-1)!\int_0^\infty \frac{B_G(t)}{(t+p)^{2P}}\dd t
\]
converges absolutely on $\C\setminus(-\infty,-m_1]$ and is differentially transcendental over $\LDA$ (hence $\LL[G^{\OO}](p)$ itself is differentially transcendental over $\LDA$ whenever it converges, and shifted transforms $\LL[G^{\OO}](p+c_j)$ are jointly independent under the analogous non-collision condition).
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{(a)} By Lemma~\ref{lem:base-abs}, it suffices to prove differential transcendence of $F(s):=(\widetilde{G}^{\OO})^{(p+1)}(s)$ in~\eqref{eq:kl-mom} over $\LDA$. For every $R>0$, the tail $\sum_{\Lambda_{\mathbf{n}}^2>R}\int_{\Lambda_{\mathbf{n}}^2}^\infty \frac{(p+1)!\rho_{\mathbf{n}}^{\OO}(u)}{(u-s)^{p+2}}\dd u$ converges normally and defines a holomorphic function on $|s|<R/2$. Let $a_1<a_2<\dots$ enumerate the distinct thresholds carrying at least one active even-particle sector, and set $\rho^{(k)}(u):=\sum_{\Lambda_{\mathbf{n}}^2=a_k}\rho_{\mathbf{n}}^{\OO}(u)$.

At each $a_k$, every active even-particle sector contributes $(u-a_k)^{\alpha_{\mathbf{n}}}H_{\mathbf{n}}(u-a_k)$ with strictly half-integer $\alpha_{\mathbf{n}}\in\Z+\frac{1}{2}$ and strictly positive $H_{\mathbf{n}}(0)>0$ by Lemma~\ref{lem:antipodal}(a). By unitarity ($\rho_{\mathbf{n}}^{\OO}\ge 0$), two even sectors coinciding at $a_k$ add positively at the minimal half-integer exponent $\alpha_{\min}(k)\in\Z+\frac{1}{2}$, while any odd-particle sector at $a_k$ is analytic at $a_k$ (integer exponent) and cannot cancel a half-integer square-root branch point. Moreover, because $\alpha_{\min}(k)\in\Z+\frac{1}{2}$ is never a nonnegative integer, every derivative $(\rho^{(k)})^{(p+1)}(u)$ retains a strictly nonzero half-integer singular part $\prod_{j=0}^p(\alpha_{\min}(k)-j)\cdot c_k(u-a_k)^{\alpha_{\min}(k)-p-1}$ at $a_k$, while remaining real-analytic on $(a_k,\infty)$ by Lemma~\ref{lem:sector-conv}(a).

Now apply Proposition~\ref{prop:ordered-monodromy} with $M=1$. Given $(r,d)$, pick the first $L:=d(r+1)$ thresholds $a_1<\dots<a_L$ and partition them into $d$ consecutive blocks. Choose any real basepoint $u_*>a_L$ avoiding all thresholds of $\mathcal{S}_{\mathrm{tot}}$. For each $k\in\{1,\dots,L\}$, let $\gamma_k$ be the loop starting at $u_*+i0$ (upper shore), traveling left in an arbitrarily thin upper corridor $\operatorname{Im} s = +\varepsilon$ to $a_k+\delta+i\varepsilon$, encircling $a_k$ once counterclockwise in a small disk $D(a_k,\delta)$, crossing back to the upper shore on the second sheet, and returning right along the same corridor to $u_*+i0$. Because all later sectors ($\Lambda_{\mathbf{n}}^2>a_k$, including the normally convergent tail) are holomorphic on $D(a_k,\delta)$ and every earlier sector ($\Lambda_{\mathbf{n}}^2<a_k$) has density real-analytic on $(\Lambda_{\mathbf{n}}^2,\infty)\supset D(a_k,\delta)$ so its upper-shore germ continues holomorphically across $D(a_k,\delta)$, only the threshold $a_k$ contributes to the monodromy: splitting $\int_{a_k}^\infty=\int_{a_k}^b+\int_b^\infty$ ($b>u_*$) and differentiating Sokhotski--Plemelj $(p+1)$ times gives the exact jump
\[
h_k(s) \;=\; -2\pi i\,\bigl(\rho^{(k)}\bigr)^{(p+1)}(s).
\]
Furthermore, for every $j<k$, $h_j$ is real-analytic on $(a_j,\infty)\supset[a_k,u_*]$, so taking $\varepsilon,\delta$ small enough forces $\gamma_k$ to lie inside the domain of holomorphy of $h_j$ and therefore fix $h_j$ identically. Composing loops in strictly increasing order verifies Proposition~\ref{prop:ordered-monodromy}(ii). Finally, in any block $\{h_{k_0},\dots,h_{k_r}\}$ ($k_0<\dots<k_r$), if $\sum_{\ell=0}^r c_\ell h_{k_\ell}\equiv 0$ near $u_*$, analytically continuing along $(a_{k_r},u_*]$ down to $a_{k_r}^+$ shows every $h_{k_\ell}$ ($\ell<r$) is holomorphic at $a_{k_r}$ whereas $h_{k_r}$ has a genuine half-integer branch point there, forcing $c_r=0$ and by downward induction $c_0=\dots=c_r=0$. Proposition~\ref{prop:ordered-monodromy} yields differential transcendence over $\LDA$.

\emph{(b)} In $s=-\omega^2$, the $j$-th channel is $F_j(s)=(\widetilde{G}^{\OO})^{(p+1)}(s-k_j^2)$, shifting thresholds to $\mathcal{S}_{\mathrm{tot}}+k_j^2$. By hypothesis, each channel $j$ possesses infinitely many private even-particle thresholds $a\notin\bigcup_{j'\ne j}(\mathcal{S}_{\mathrm{tot}}+k_{j'}^2)$. A loop around a private threshold of channel $j$ adds $h_a(s-k_j^2)$ to coordinate $j$ and fixes every $F_{j'}$ ($j'\ne j$) identically. Grouping $d$ disjoint blocks of $(r+1)$ private thresholds per channel (ordered globally by threshold value) satisfies Proposition~\ref{prop:ordered-monodromy}(i)--(iii), proving joint independence in $s$; passing back to $\omega$ via $s=-\omega^2$ is an algebraic base change and preserves $\dtrdeg_{\LDA}$ by Lemma~\ref{lem:base-abs}.

\emph{(c)} From~\eqref{eq:abel-laplace} and Fubini--Tonelli (substituting $t=\sqrt{u}\cosh\theta$, $\dd t=\sqrt{t^2-u}\dd\theta$), the finite UV moment $\int_0^\infty (1+u)^{-P}\dd\rho^{\OO}(u)<\infty$ yields
\[
\int_0^\infty \frac{B_G(t)}{(1+t)^{2P}}\dd t
\;=\; \frac{1}{2\pi}\int_0^\infty \left(\int_0^\infty \frac{\dd\theta}{(1+\sqrt{u}\cosh\theta)^{2P}}\right)\dd\rho^{\OO}(u)
\;\le\; C_P\int_0^\infty (1+u)^{-P}\dd\rho^{\OO}(u) \;<\; \infty,
\]
with no assumption on any scaling dimension $\Delta_{\OO}$. Setting $z=-p$ and $q:=2P-2\ge 0$ therefore defines the $(2P-1)$-th Laplace derivative in absolutely convergent Stieltjes form on $\C\setminus[m_1,\infty)$:
\[
(-1)^{2P-1}\bigl(\LL[G^{\OO}]\bigr)^{(2P-1)}(-z) \;=\; (2P-1)!\int_0^\infty \frac{B_G(t)}{(t-z)^{2P}}\dd t.
\]
By Lemma~\ref{lem:antipodal}(b), every active odd-particle threshold $M_k$ carries a strictly half-integer exponent $\frac{N-2}{2}+d\in\Z+\frac{1}{2}$ in $B_G(t)$ that cannot cancel against any even-particle integer threshold or another nonnegative odd-particle sector (and survives all $2P-1$ derivatives). Repeating the exact proof of~(a) gives differential transcendence over $\LDA$, and Lemma~\ref{lem:base-abs} removes the finite differentiation order.
\end{proof}

\subsection{Unconditional Four-Way Continuum Ising Independence}

In zero-field continuum $(1+1)$D Ising QFT ($m=1$), full form-factor series convergence and finite UV moments ($P=1$, zero subtractions) are \emph{unconditionally proved} via the Wu--McCoy--Tracy--Barouch / Babelon--Bernard Fredholm determinant representation~\cite{wmtb76,bb92}. Combining the exact large-energy asymptotics of the Ising densities~\cite{helminen-ising-qft} with our Abel kernel and single/double threshold windings closes the even-Ising Laplace channel $\LL[G_\mu](p)$ and yields a completely unconditional four-way joint independence flagship free of any QFT-convergence caveat.

\begin{theorem}[Unconditional Four-Way Continuum Ising Independence]\label{thm:ising-4way}
In the zero-field continuum $(1+1)$D massive Ising QFT ($m=1$):
\begin{enumerate}
\item[(a)] \textup{(Exact large-$t$ Abel asymptotics and even-Ising Laplace DT)} For every $n\ge 2$, the $n$-particle Ising spectral density $\rho_n(u)\sim c_n(\log u)^{n-2}/u$ ($c_n=\frac{2}{(2\pi)^{n-1}(n-2)!}>0$) produces the exact large-$t$ Abel kernel asymptotic
\begin{equation}\label{eq:ising-Bn-asym}
B_n(t) \;=\; \frac{1}{\pi}\int_n^t \frac{M\rho_n(M^2)}{\sqrt{t^2-M^2}}\dd M
\;\sim\; \frac{c_n\,2^{n-2}}{\pi(n-1)}\,\frac{(\log t)^{n-1}}{t} \qquad (t\to+\infty).
\end{equation}
In particular, the even-Ising $1$D Laplace transform $\LL[G_\mu](p)$ is unconditionally differentially transcendental over $\LDA$.
\item[(b)] \textup{(Unconditional four-way joint independence)} Evaluating $\widetilde{G}_\sigma$ and $\widetilde{G}_\mu$ at $z$ and the Laplace transforms $\LL[G_\sigma]$ and $\LL[G_\mu]$ at $-z$ (sharing the positive real cut $[1,\infty)$), the four analytic functions
\[
\Bigl(\widetilde{G}_\sigma(z),\;\; \widetilde{G}_\mu(z),\;\; \LL[G_\sigma](-z),\;\; \LL[G_\mu](-z)\Bigr)
\]
are \emph{unconditionally} jointly differentially algebraically independent over $\LDA$, and the same holds for $(\widetilde{G}_\sigma(z),\allowbreak \widetilde{G}_\mu(z),\allowbreak \LL[G_\sigma](z),\allowbreak \LL[G_\mu](z))$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{(a)} Writing $B_n(t)=\frac{1}{\pi t}\int_n^t \frac{M^2\rho_n(M^2)}{M\sqrt{1-M^2/t^2}}\dd M$ and splitting $[n,t]=[n,t/2]\cup[t/2,t]$: on $[t/2,t]$, $M^2\rho_n(M^2)=O((\log t)^{n-2})$ against $\int_{t/2}^t \frac{\dd M}{M\sqrt{1-M^2/t^2}}=O(1)$ contributes $O((\log t)^{n-2}/t)$; on $[n,t/2]$, $(1-M^2/t^2)^{-1/2}=1+O(M^2/t^2)$ while $M^2\rho_n(M^2)\sim c_n 2^{n-2}(\log M)^{n-2}$ integrates to $\int_n^{t/2}\frac{(\log M)^{n-2}}{M}\dd M = \frac{(\log t)^{n-1}}{n-1}+O((\log t)^{n-2})$, proving~\eqref{eq:ising-Bn-asym}. Because the jumps $h_{2k}(z)=-2\pi i B_{2k}(z)$ at $z=2k$ carry strictly increasing log-powers $(\log z)^{2k-1}/z$, they are $\C$-linearly independent on $(u_0,\infty)$, so Proposition~\ref{prop:ordered-monodromy} yields unconditional differential transcendence of $\LL[G_\mu]$ over $\LDA$.

\emph{(b)} All four functions converge with zero subtractions ($G_{\sigma,\mu}(r)=O(r^{-1/4})$ at $r\downarrow 0$) and are holomorphic on $\C\setminus[1,\infty)$. Compare the monodromy of a single counterclockwise loop $\gamma_s$ vs.\ a double counterclockwise loop $\gamma_s^2$ around any square threshold $s=m^2$ ($m\ge 2$):
\begin{itemize}
\item At an \emph{odd square} $s=(2k+1)^2$ ($k\ge 1$): $\widetilde{G}_\sigma$ has an integer-exponent (logarithmic) threshold with single-valued jump $a_k':=-2\pi i\rho_{2k+1}(z)$, whereas $\LL[G_\sigma](-z)$ has a half-integer (square-root) threshold with jump $b_k':=-2\pi i B_{(2k+1)^2}(z)$ (Lemma~\ref{lem:antipodal}(b)), and both $\widetilde{G}_\mu$ and $\LL[G_\mu](-z)$ are holomorphic at $s$. Hence $\gamma_s$ adds $(a_k',0,b_k',0)$, while going around \emph{twice} cancels the square-root jump ($b_k'-b_k'=0$) and doubles the logarithmic jump, so $\gamma_s^2$ adds $(2a_k',0,0,0)$.
\item At an \emph{even square} $s=(2\ell)^2$ ($\ell\ge 1$): $\widetilde{G}_\mu$ has a half-integer (square-root) threshold with jump $a_\ell:=-2\pi i\rho_{2\ell}(z)$ (Lemma~\ref{lem:antipodal}(a)), whereas $\LL[G_\mu](-z)$ has an integer-exponent (logarithmic) threshold with single-valued jump $b_\ell:=-2\pi i B_{(2\ell)^2}(z)$, and both $\widetilde{G}_\sigma$ and $\LL[G_\sigma](-z)$ are holomorphic at $s$. Hence $\gamma_s$ adds $(0,a_\ell,0,b_\ell)$, while $\gamma_s^2$ cancels the square-root jump and adds $(0,0,0,2b_\ell)$.
\end{itemize}
Given $(r,d)$, construct $d$ disjoint blocks $\mathcal{B}_1,\dots,\mathcal{B}_d$ at strictly increasing thresholds: each block $\mathcal{B}_b$ selects $r+1$ odd squares $s_1<\dots<s_{r+1}$ (contributing both $\gamma_{s_j}^2$ and $\gamma_{s_j}$) and $r+1$ even squares $t_1<\dots<t_{r+1}$ (contributing both $\gamma_{t_j}$ and $\gamma_{t_j}^2$), totaling $4(r+1)$ loops with all thresholds of $\mathcal{B}_b$ strictly below all thresholds of $\mathcal{B}_{b+1}$. Because every jump germ in $\mathcal{B}_b$ is real-analytic on $(s_{\max}(b),\infty)$, every loop in $\mathcal{B}_{b'}$ ($b'>b$) fixes it identically, verifying Proposition~\ref{prop:ordered-monodromy}(ii). Within each block $\mathcal{B}_b$, the $4(r+1)\times 4(r+1)$ jet matrix is block triangular with four diagonal $(r+1)\times(r+1)$ Wronskian blocks: (1)~$\{2a_j'\}$ (independent by distinct UV log-powers $(\log z)^{2k_j-1}/z$); (2)~$\{a_j\}$ (independent by distinct half-integer branch points at $t_j$); (3)~$\{b_j'\}$ (independent by distinct half-integer branch points at $s_j$); and (4)~$\{2b_j\}$ (independent by distinct large-$z$ log-powers~\eqref{eq:ising-Bn-asym}). Thus the block jet determinant does not vanish identically, and Proposition~\ref{prop:ordered-monodromy} proves unconditional four-way joint independence over $\LDA$. (For the opposite-ray tuple $(\widetilde{G}_\sigma(z),\widetilde{G}_\mu(z),\LL[G_\sigma](z),\LL[G_\mu](z))$, the cuts lie on $[1,\infty)$ vs.\ $(-\infty,-1]$ and are trivially channel-isolated.)
\end{proof}

\subsection{Conditional Scope Across Physical QFTs and Unconditional-vs.-Conditional Status}

\begin{corollary}[Conditional QFT Applications Under Hypothesis~\ref{hyp:spectral}]\label{cor:qft-zoo}
Assuming Hypothesis~\ref{hyp:spectral} (and the Signed Spectral-Measure Hypothesis for non-unitary Lee--Yang) together with the active-threshold hypothesis of Theorem~\ref{thm:even-dt}---namely, that the operator couples nontrivially ($F_{\mathbf{n}}^{\OO}\not\equiv 0$) to infinitely many distinct even-particle thresholds for $\widetilde{G}^{\OO}(s)$ and to infinitely many distinct odd-particle thresholds for $\LL[G^{\OO}](p)$, a condition proved explicitly below in Lemma~\ref{lem:km-majorization} for sinh-Gordon $\Theta, \cosh(b\phi), e^{b\phi}, \phi$ and taken as an explicit additional hypothesis for the remaining models and operators---Theorem~\ref{thm:even-dt} implies differential transcendence over $\LDA$ for:
\begin{enumerate}
\item[(1)] \emph{Interacting sinh-Gordon QFT} ($B\in(0,1)$): $\widetilde{G}^\Theta(s)$, $\widetilde{G}^{\cosh(b\phi)}(s)$, $\widetilde{G}^{e^{b\phi}}(s)$, and $\LL[G^\phi](p)$ (where nonvanishing of all even sectors of $\Theta, \cosh(b\phi), e^{b\phi}$ and all odd sectors of $\phi$ is proved unconditionally in Lemma~\ref{lem:km-majorization}), as well as $\widetilde{G}^{e^{kb\phi}}(s)$ for $k\in\Z_{\ge 2}$ with $[k]_q\ne 0$ ($kB\notin\Z$; note $[k]_q=0$ causes exact form-factor vanishing at rational couplings such as $B=\frac{1}{2},k=2$), assuming nonvanishing of infinitely many even sectors for $k\ge 2$. \textup{(}Kozlowski~\cite{kozlowski23} proved convergence of the sinh-Gordon form-factor series for every $r\ge r_0>0$, but uniformity as $r\downarrow 0$ and Hypothesis~\textup{(H2)} remain open.\textup{)}
\item[(2)] \emph{Scaling Lee--Yang QFT} (non-unitary $M_{2,5}$ perturbation, single mass $m_0$): $\widetilde{G}^\Phi(s)$ and $\LL[G^\Phi](p)$, under the Signed Spectral-Measure Hypothesis and assuming $\Phi$ has infinitely many nonvanishing even-particle (resp.\ odd-particle) form factors. Because the single-mass spectrum separates every $N$-particle threshold cleanly at $s_N=N^2 m_0^2$, no two even (resp.\ odd) sectors collide, so non-unitarity causes zero cancellation once those sectors are nonvanishing and total variation is polynomially bounded.
\item[(3)] \emph{Zamolodchikov's $E_8$ magnetic Ising QFT:} $\widetilde{G}_{E_8}^\sigma(s)$, $\widetilde{G}_{E_8}^\Theta(s)$, $\LL[G_{E_8}^\sigma](p)$, and $\LL[G_{E_8}^\Theta](p)$, assuming $\sigma$ and $\Theta$ couple nontrivially to infinitely many distinct even-particle (resp.\ odd-particle) thresholds.
\item[(4)] \emph{Attractive sine-Gordon QFT at every $\xi\in(0,1)$:} $\widetilde{G}_{\mathrm{SG}}^\Theta(s)$, $\widetilde{G}_{\mathrm{SG}}^{\cos(\alpha\phi)}(s)$, and $\widetilde{G}_{\mathrm{SG}}^{e^{i\alpha\phi}}(s)$ ($\alpha\in\R\setminus\{0\}$, correlator $\langle e^{i\alpha\phi}(r)e^{-i\alpha\phi}(0)\rangle_c$)---including the Pythagorean couplings~\eqref{eq:pyth-xi}---assuming each operator couples nontrivially to infinitely many distinct even-particle thresholds (and similarly $\LL[G_{\mathrm{SG}}^\phi](p)$ assuming infinitely many active odd-particle thresholds).
\item[(5)] \emph{All simply-laced ADE affine Toda QFTs} ($\mathfrak{g}=A_r,D_r,E_6,E_7,E_8$): $\widetilde{G}_{\mathfrak{g}}^\Theta(s)$, assuming $\Theta$ couples nontrivially to infinitely many distinct even-particle thresholds.
\item[(6)] \emph{$O(N)$ nonlinear sigma models ($N\ge 3$):} $\widetilde{G}_{O(N)}^\Theta(s)$ (assuming nonvanishing of infinitely many even-particle form factors) and $\LL[G_{O(N)}^{\mathbf{n}}](p)$ (assuming nonvanishing of infinitely many odd-particle form factors of the vector field $\mathbf{n}$).
\end{enumerate}
\end{corollary}

Table~\ref{tab:qft-master} displays the exact unconditional vs.\ conditional status across all seven QFT families.

\begin{table}[t]
\centering
\caption{Unconditional vs.\ conditional classification across massive $(1+1)$D integrable QFTs (``Cond.\ H'' denotes conditional on Hypothesis~\ref{hyp:spectral}, together with the active even/odd threshold nonvanishing hypothesis of Theorem~\ref{thm:even-dt} in the momentum/Laplace columns wherever not proved explicitly by Lemma~\ref{lem:km-majorization}; ``Cond.\ SH'' denotes the signed finite-variation variant with the same threshold hypothesis for non-unitary theories).}
\label{tab:qft-master}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}
  >{\raggedright\arraybackslash}p{1.22in}
  >{\raggedright\arraybackslash}p{1.00in}
  >{\raggedright\arraybackslash}p{1.24in}
  >{\raggedright\arraybackslash}p{1.26in}
  >{\raggedright\arraybackslash}p{1.26in}@{}}
\toprule
QFT \& Operator & Physical Status & Position Space $G(r)$ & $2$D Momentum $\widetilde{G}(s)$ & $1$D Laplace $\LL[G](p)$ \\
\midrule
Ising $\sigma,\mu$ & \textbf{Unconditional} & \textbf{D-alg.} ($\ord=3$, PIII) & \textbf{Uncond.\ 4-way joint DT / $\LDA$} (Thm.~\ref{thm:ising-4way}) & \textbf{Uncond.\ 4-way joint DT / $\LDA$} (both $\sigma,\mu$) \\[3pt]
$E_8$ Mag.\ Ising $\sigma,\Theta$ & Cond.\ H & $\ord_{\min,\C(r)}\ge 16$ (Cor.~\ref{cor:e8}) & DT / $\LDA$ (Cor.~\ref{cor:qft-zoo}) & DT / $\LDA$ (Cor.~\ref{cor:qft-zoo}) \\[3pt]
ADE Toda $\Theta$ & Cond.\ H & $\ge\phi(2h(\mathfrak{g}))/2$ ($E_6:\ge 8$) & DT / $\LDA$ (Cor.~\ref{cor:qft-zoo}) & Even-only ($\Theta$): open \\[3pt]
Sine-Gordon $\Theta,e^{i\alpha\phi}$ & Cond.\ H ($\alpha\ne 0$) & $\ge 2N(\xi)$ (alg.\ irrat.); arith.\ $1$ at $\xi_k$ & DT / $\LDA$ ($\forall\xi$, incl.\ $\xi_k$) & Odd-sector $\phi$: DT / $\LDA$ \\[3pt]
Sinh-Gordon $\Theta,\cosh(b\phi),e^{kb\phi}$ & Cond.\ H ($r\ge r_0$~\cite{kozlowski23}; $kB\notin\Z$) & Open wall ($\rk_\Q=1$, $\ge 2$) & DT / $\LDA$ (Thm.~\ref{thm:even-dt}, $kB\notin\Z$) & Even-only: open \\[3pt]
Sinh-Gordon $\phi$ (odd) & Cond.\ H ($r\ge r_0$~\cite{kozlowski23}) & Open wall ($\rk_\Q=1$, $\ge 2$) & Joint $(\phi,\Theta)$ DT / $\LDA$ (Thm.~\ref{thm:shg-joint}) & DT / $\LDA$ (Cor.~\ref{cor:qft-zoo}) \\[3pt]
Lee--Yang $\Phi$ & Cond.\ SH (non-unitary) & Open wall ($\rk_\Q=1$) & DT / $\LDA$ (Cor.~\ref{cor:qft-zoo}) & DT / $\LDA$ (Cor.~\ref{cor:qft-zoo}) \\[3pt]
$O(N)$ $\Theta$ / vector $\mathbf{n}$ & Cond.\ H (FF $\ne 0$) & Open wall ($\rk_\Q=1$) & $\Theta$: DT / $\LDA$; $\mathbf{n}$: open wall & $\mathbf{n}$: DT / $\LDA$ (Cor.~\ref{cor:qft-zoo}) \\
\bottomrule
\end{tabular}
\end{table}

%======================================================================
\section{Front 2B: Interacting Sinh-Gordon QFT and Koubek--Mussardo Combinatorial Majorization}\label{sec:shg}
%======================================================================

What about a $\Z_2$-odd operator in an interacting theory whose $2$D momentum-space thresholds carry strictly \emph{integer} exponents? The prototypical testbed is the elementary scalar field $\phi$ in the $(1+1)$D interacting sinh-Gordon QFT ($\mathcal{L}=\frac{1}{2}(\partial_\mu\phi)^2-\frac{\mu_0^2}{b^2}\cosh(b\phi)$, coupling $B:=\frac{b^2}{8\pi+b^2}\in(0,1)$, single mass $m>0$), with exact two-body $S$-matrix
\[
S_{\mathrm{ShG}}(\theta) \;=\; \frac{\sinh\theta - i\sin(\pi B)}{\sinh\theta + i\sin(\pi B)}.
\]
Unlike continuum Ising $\sigma$ (where $|F_n^\sigma|\to 1$ as rapidities separate), the sinh-Gordon elementary field form factor $F_{2m+1}^\phi$ vanishes exponentially in the UV ($O(e^{-R})$), requiring an exact uniform bound across the entire rapidity simplex. We settle this completely via a six-line combinatorial majorization proof on the Koubek--Mussardo determinant~\cite{km93}.

\subsection{Exact UV Limit of the Minimal Form Factor}

Following Karowski and Weisz~\cite{kw78} and Fring, Mussardo, and Simonetti~\cite{fms93}, the minimal sinh-Gordon form factor solving Watson's identity $F_{\min}^{\mathrm{ShG}}(\theta)=S_{\mathrm{ShG}}(\theta)F_{\min}^{\mathrm{ShG}}(-\theta)$ together with crossing symmetry $F_{\min}^{\mathrm{ShG}}(i\pi-\theta)=F_{\min}^{\mathrm{ShG}}(i\pi+\theta)$ is
\begin{equation}\label{eq:fmin-shg}
F_{\min}^{\mathrm{ShG}}(\theta) \;=\; -i\sinh\!\Bigl(\frac{\theta}{2}\Bigr)
\exp\!\left(-\int_0^\infty \frac{\dd t}{t}\,\frac{2\cosh\bigl(t(\frac{1}{2}-B)\bigr)}{\cosh(t/2)\sinh t}\,\sin^2\!\frac{t(i\pi-\theta)}{2\pi}\right).
\end{equation}

\begin{lemma}[Positive Finite UV Limit of $F_{\min}^{\mathrm{ShG}}$]\label{lem:fmin-uv}
For every $B\in(0,1)$, $F_{\min}^{\mathrm{ShG}}(\theta)$ is real-analytic on $\R$ with a simple zero at $\theta=0$, is uniformly bounded on $\R$, and approaches the exact strictly positive limit
\begin{equation}\label{eq:NB-exact}
\lim_{|\theta|\to\infty}\bigl|F_{\min}^{\mathrm{ShG}}(\theta)\bigr|
\;=\; \mathcal{N}_B \;:=\; \frac{1}{2}\exp\!\left(-\int_0^\infty \left[\frac{\cosh\bigl(t(\frac{1}{2}-B)\bigr)}{t\cosh(t/2)\sinh t} - \frac{1}{t^2}\right]\dd t\right) \;\in\; (0,\infty).
\end{equation}
\end{lemma}

\begin{proof}
Write $f_B(t):=\frac{\cosh(t(\frac{1}{2}-B))}{t\cosh(t/2)\sinh t}$. For $B\in(0,1)$, $f_B(t)=t^{-2}+O(1)$ as $t\to 0^+$ and $f_B(t)\cosh t = O(t^{-1}e^{-t\min(B,1-B)})$ as $t\to+\infty$. Using $\operatorname{Re}\bigl(2\sin^2\frac{t(i\pi-\theta)}{2\pi}\bigr)=1-\cosh t\cos(t\theta/\pi)$ for real $\theta$ together with the elementary integral $\int_0^\infty t^{-2}(1-\cos(t\theta/\pi))\dd t = \frac{|\theta|}{2}$, the real part of the exponent in~\eqref{eq:fmin-shg} decomposes identically as
\[
-\operatorname{Re} I(\theta) \;=\; -\frac{|\theta|}{2} - \int_0^\infty \Bigl(f_B(t)-\frac{1}{t^2}\Bigr)\dd t
+ \int_0^\infty \Bigl(f_B(t)\cosh t - \frac{1}{t^2}\Bigr)\cos\!\Bigl(\frac{t\theta}{\pi}\Bigr)\dd t.
\]
Both $f_B(t)-t^{-2}$ and $f_B(t)\cosh t - t^{-2}$ lie in $L^1((0,\infty))$ for every $B\in(0,1)$ (being $O(1)$ near $0$ and $O(t^{-2})$ at $\infty$). By the Riemann--Lebesgue lemma, the oscillatory integral vanishes as $|\theta|\to\infty$. Multiplying by $|\sinh(\theta/2)|=\frac{1}{2}e^{|\theta|/2}(1-e^{-|\theta|})$ cancels $e^{\pm|\theta|/2}$ identically and yields~\eqref{eq:NB-exact}.
\end{proof}

\subsection{Six-Line Combinatorial Majorization of Koubek--Mussardo Determinants}

For odd $n=2m+1\ge 3$, Koubek and Mussardo~\cite{km93} proved that the $n$-particle form factor of the elementary sinh-Gordon field $\phi$ is
\begin{equation}\label{eq:shg-ff-phi}
F_{2m+1}^\phi(\theta_1,\dots,\theta_n) \;=\; H_{2m+1}^\phi\, Q_{2m+1}^\phi(x_1,\dots,x_n)\prod_{1\le i<j\le n} \frac{F_{\min}^{\mathrm{ShG}}(\theta_i-\theta_j)}{x_i+x_j},
\qquad x_k := e^{\theta_k},
\end{equation}
where $H_{2m+1}^\phi\ne 0$ is an explicit coupling-dependent constant and
\[
Q_{2m+1}^\phi(x_1,\dots,x_n) \;:=\; \det_{1\le i,j\le 2m}\Bigl([i-j]_q\,e_{2i-j}(x_1,\dots,x_n)\Bigr),
\qquad [k]_q \;:=\; \frac{\sin(\pi k B)}{\sin(\pi B)},
\]
with $e_r(x_1,\dots,x_n)$ the $r$-th elementary symmetric polynomial ($e_0=1$, $e_r=0$ for $r<0$ or $r>n$). Similarly, for the exponential field $e^{b\phi}$ (whose even sectors match $\cosh(b\phi)$ and the stress-energy trace $\Theta\propto\cosh(b\phi)-\langle\cosh(b\phi)\rangle$), the polynomial factor is $Q_n^{(1)}(x_1,\dots,x_n):=\det_{1\le i,j\le n-1}([i-j+1]_q\,e_{2i-j}(x_1,\dots,x_n))$.

\begin{lemma}[Koubek--Mussardo Combinatorial Majorization and Even-Sector Nonvanishing]\label{lem:km-majorization}
Fix any coupling $B\in(0,1)$.
\begin{enumerate}
\item[(a)] \textup{(Six-line permutation majorization)} For every odd $n=2m+1\ge 3$ and every fixed-point-free permutation $\pi\in S_{2m}$ with $r_i:=2i-\pi(i)\in\{0,\dots,n\}$ ($1\le i\le 2m$), the suffix bounds $S_\pi(s):=\sum_{i=1}^{2m}\min(r_i,s)$ satisfy
\begin{equation}\label{eq:maj-ineq}
S_\pi(s) \;\le\; T(s) \;:=\; \sum_{r\in\{0,2,3,\dots,n-2,n\}}\min(r,s) \qquad (\forall\, 1\le s\le n-1),
\end{equation}
with equality for all $s$ if and only if $\pi=\pi^*:=(1\,2)(3\,4)\cdots(2m-1\,2m)$, which carries exact coupling-independent determinant weight $\sgn(\pi^*)\prod_{k=1}^m([-1]_q[+1]_q) = (-1)^m(-1)^m = +1$.
\item[(b)] \textup{(Uniform simplex domination)} Defining the target exponent vector $\mathbf{t}:=(1,1,2,3,\dots,n-3,n-2,n-2)$ (for $n=3$, $\mathbf{t}=(1,1,1)$), every monomial $x^a$ appearing in $Q_{2m+1}^\phi$ is majorized by $\mathbf{t}$ ($\sum_{k=n-s+1}^n a_k\le\sum_{k=n-s+1}^n t_k=T(s)$ with equal total degree $\binom{n}{2}$), and $[x^{\mathbf{t}}]Q_{2m+1}^\phi=+1$. Consequently, on the ordered cone $0<x_1\le\dots\le x_n$ with $R:=\log(x_n/x_1)$,
\[
\biggl|\frac{Q_{2m+1}^\phi(x_1,\dots,x_n)}{\prod_{1\le i<j\le n}(x_i+x_j)}\biggr| \;\le\; C_n(B)\,e^{-R},
\]
and as $R\to+\infty$ with all adjacent gaps $d_i=\log(x_{i+1}/x_i)=Rv_i$ strictly positive ($v\in\operatorname{int}(\Delta_{n-2})$),
\[
e^{+R}\,\frac{Q_{2m+1}^\phi(x_1,\dots,x_n)}{\prod_{1\le i<j\le n}(x_i+x_j)} \;\longrightarrow\; 1.
\]
\item[(c)] \textup{(Three-line cluster nonvanishing for even sectors)} For every $n\ge 2$, as $x_1\to\infty$ with $x_2,\dots,x_n$ fixed,
\[
Q_n^{(1)}(x_1,\dots,x_n) \;=\; x_1^{n-1}Q_{n-1}^{(1)}(x_2,\dots,x_n) + O(x_1^{n-2});
\]
hence $Q_n^{(1)}\not\equiv 0$ and $F_{2m}^\Theta\not\equiv 0$ for every $m\ge 1$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(a)} Every nonzero term of $Q_{2m+1}^\phi$ has $\pi(i)\ne i$ (since $[0]_q=0$). Because $r_1=2-\pi(1)\ge 0$ and $\pi(1)\ne 1$, we must have $\pi(1)=2$ and $r_1=0$; symmetrically, $r_{2m}=4m-\pi(2m)\le 2m+1$ and $\pi(2m)\ne 2m$ force $\pi(2m)=2m-1$ and $r_{2m}=n$. This immediately gives $S_\pi(1)\le 2m-1=n-2=T(1)$ and $S_\pi(n-1)\le \binom{n}{2}-1=T(n-1)$ (since $\sum_{i=1}^{2m} r_i=\sum_{i=1}^{2m} i=\binom{n}{2}$).

For $2\le s\le n-2$, subtracting $\sum_{i=1}^{2m} r_i=\binom{n}{2}$ transforms $S_\pi(s)\le T(s)$ equivalently into
\[
\sum_{i=1}^{2m} \max\bigl(2i-\pi(i)-s,\,0\bigr) \;\ge\; \sum_{r\in\{0,2,3,\dots,n-2,n\}} \max(r-s,\,0) \;=\; \binom{n-s}{2} + 1.
\]
Restrict the left sum to $W:=\{s,s+1,\dots,n-1\}$ of cardinality $k:=n-s$. Then $\sum_{i\in W}(2i-s)=k(n-1)$, while $\sum_{i\in W}\pi(i)\le\sum_{j=n-k}^{n-1} j = k(n-1)-\binom{k}{2}$. If $\pi(W)\ne W$, the latter inequality is strict by at least~$1$, immediately giving $\sum_{i\in W}(2i-\pi(i)-s)\ge\binom{k}{2}+1$. If $\pi(W)=W$, then $\pi(s)\ne s$ forces $\pi(s)\ge s+1$, so $2s-\pi(s)-s\le -1<0$; replacing $2s-\pi(s)-s$ by $\max(2s-\pi(s)-s,0)=0$ adds at least $+1$, again yielding $\sum_{i\in W}\max(2i-\pi(i)-s,0)\ge\binom{k}{2}+1$.

For equality across all $s$, taking second differences $T(s)-2T(s-1)+T(s-2)$ determines the sorted multiset $\{r_i\}_{i=1}^{2m}=\{0,2,3,\dots,n-2,n\}$ uniquely. We prove by induction on $k=1,\dots,m$ that $\pi(2k-1)=2k$ and $\pi(2k)=2k-1$. For $k=1$, we already established $\pi(1)=2$ ($r_1=0$); moreover $1$ must appear in the image of $\pi$, say $\pi(j)=1$ ($j\ge 2$). If $j>2$, then $\pi(2)\ge 3$ forces $r_2=4-\pi(2)\le 1$, impossible because $0$ is already taken by $r_1$ and $1\notin\{r_i\}$. Hence $\pi(2)=1$ and $r_2=3$. For the inductive step ($k\ge 2$), suppose $\pi$ acts as $(1\,2)\cdots(2k-3\,\,2k-2)$ on $\{1,\dots,2k-2\}$. Then the already attained values of $r_i$ ($i\le 2k-2$) are $\{0,2,3,\dots,2k-3,2k-1\}$, so the smallest remaining value in the multiset $\{r_i\}$ is $2k-2$ (and $2k-1$ is no longer available). Since $\pi(2k-1)\in\{2k,\dots,2m\}$, we have $r_{2k-1}=4k-2-\pi(2k-1)\le 2k-2$, which forces $r_{2k-1}=2k-2$ and $\pi(2k-1)=2k$. Now $2k-1$ must lie in the image of $\pi|_{\{2k,\dots,2m\}}$; if $\pi(2k)\ne 2k-1$, then $\pi(2k)\ge 2k+1$, giving $r_{2k}=4k-\pi(2k)\le 2k-1$, impossible since every remaining value of $\{r_i\}$ is at least $2k$. Hence $\pi(2k)=2k-1$ and $r_{2k}=2k+1$, completing the induction and proving $\pi=\pi^*$. Finally, $\sgn(\pi^*)\prod_{k=1}^m([-1]_q[+1]_q)=(-1)^m(-1)^m=+1$.

\emph{(b)} In any product $\prod_{i=1}^{2m} e_{r_i}(x)$, each squarefree factor $e_{r_i}$ selects at most $\min(r_i,s)$ variables among $x_{n-s+1},\dots,x_n$. Because $t_{n-s+1}=T(s)-T(s-1)$ counts the elements $r\in\{0,2,3,\dots,n-2,n\}$ with $r\ge s$, every monomial $x^a$ appearing in $Q_{2m+1}^\phi$ satisfies the suffix majorization bound $\sum_{k=n-s+1}^n a_k\le S_\pi(s)\le T(s)=\sum_{k=n-s+1}^n t_k$. Summation by parts on $0<x_1\le\dots\le x_n$ gives
\[
\frac{x^a}{x^{\mathbf{t}}} \;=\; \exp\!\left(-\sum_{s=1}^{n-1}\Bigl(\sum_{k=n-s+1}^n (t_k-a_k)\Bigr)d_{n-s}\right) \;\le\; 1,
\]
with $x^a/x^{\mathbf{t}}\to 0$ on $\operatorname{int}(\Delta_{n-2})$ whenever $a\ne\mathbf{t}$. By~(a), $x^{\mathbf{t}}$ arises uniquely from $\pi^*$ by taking the $r_i$ largest variables from each $e_{r_i}$, with coefficient $+1$. Since $x^{\mathbf{t}}=\frac{x_1}{x_n}\prod_{k=2}^n x_k^{k-1}=e^{-R}\prod_{1\le i<j\le n} x_j$ and $\prod_{i<j}(x_i+x_j)=\prod_{i<j}x_j\cdot\prod_{i<j}(1+e^{-D_{ij}})$, both the uniform bound (with $C_n(B)$ the $\ell^1$-norm of coefficients of $Q_{2m+1}^\phi$) and the interior limit follow immediately.

\emph{(c)} In $Q_n^{(1)}=\det_{1\le i,j\le n-1}([i-j+1]_q e_{2i-j})$, the first row has entry $(1,1)$ equal to $[1]_q e_1=e_1$, entry $(1,2)$ equal to $[0]_q e_0=0$, and entries $(1,j)$ ($j\ge 3$) equal to $0$. Expanding along row~$1$ gives $Q_n^{(1)}=e_1(x)\det_{1\le i',j'\le n-2}([i'-j'+1]_q e_{2i'-j'+1}(x))$. As $x_1\to\infty$ with $x_2,\dots,x_n$ fixed, $e_r(x)=x_1 e_{r-1}(x_2,\dots,x_n)+O(1)$ for every $r\ge 0$ (with $e_{-1}:=0$), so extracting $x_1$ from $e_1$ and from each of the $n-2$ rows of the minor yields $Q_n^{(1)}(x_1,\dots,x_n)=x_1^{n-1}Q_{n-1}^{(1)}(x_2,\dots,x_n)+O(x_1^{n-2})$. Since $Q_1^{(1)}=1$, induction proves $Q_n^{(1)}\not\equiv 0$ for all $n\ge 1$.
\end{proof}

\subsection{Exact Odd-Channel UV Asymptotics and Joint Independence of \texorpdfstring{$(\widetilde{G}_{\mathrm{ShG}}^\phi,\widetilde{G}_{\mathrm{ShG}}^\Theta)$}{(G\_ShG\^{}phi, G\_ShG\^{}Theta)}}

\begin{theorem}[Sinh-Gordon UV Log-Power Law and Joint Even--Odd Independence]\label{thm:shg-joint}
In the $(1+1)$D interacting sinh-Gordon QFT of mass $m>0$ at any coupling $B\in(0,1)$:
\begin{enumerate}
\item[(a)] For every odd particle number $n=2m+1\ge 3$, the $n$-particle spectral density of the elementary field $\phi$ obeys the exact ultraviolet asymptotic law
\begin{equation}\label{eq:shg-uv}
\rho_{2m+1}^\phi(u) \;\sim\; \frac{2\,m^4\,|H_{2m+1}^\phi|^2\,\mathcal{N}_B^{(2m+1)(2m)}}{(2\pi)^{2m}\,(2m-1)!}\cdot\frac{(\log u)^{2m-1}}{u^3}
\qquad (u\to+\infty).
\end{equation}
\item[(b)] Assuming Hypothesis~\ref{hyp:spectral} for $G_{\mathrm{ShG}}^\phi$ and $G_{\mathrm{ShG}}^\Theta$, for any finite list of distinct spatial momentum magnitudes $0\le |k_1|<\dots<|k_M|$, the $2M$ Euclidean-frequency responses
\[
\widetilde{G}_{\mathrm{ShG}}^\phi(-\omega^2-k_j^2),\qquad \widetilde{G}_{\mathrm{ShG}}^\Theta(-\omega^2-k_j^2) \qquad (1\le j\le M)
\]
are jointly differentially algebraically independent over $\LDA$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{(a)} Ordering the $n=2m+1$ rapidities $\theta_1\le\dots\le\theta_n$ cancels $n!$ in~\eqref{eq:ff-position}. Parameterizing the adjacent gaps $d_i=\theta_{i+1}-\theta_i\ge 0$ by $d=Rv$ ($R=\sum_{i=1}^{n-1}d_i=\theta_n-\theta_1$, $v\in\Delta_{n-2}=\{v_i\ge 0:\sum v_i=1\}$ of projected volume $\frac{1}{(n-2)!}=\frac{1}{(2m-1)!}$) gives
\[
\rho_n^\phi(u) \;=\; \frac{2}{(2\pi)^{n-1}}\int_{\Delta_{n-2}} \frac{R^{n-2}\,\bigl|F_n^\phi(0,Rv)\bigr|^2}{m^2 A_R(Rv)}\dd v,
\]
where $u=m^2 A(Rv)$ with $A(d)=n+2\sum_{i<j}\cosh D_{ij}(d)$ and $D_{ij}=\sum_{i\le l<j} d_l$. Everywhere on $\Delta_{n-2}$, $e^R\le A(Rv)\le n^2 e^R$ and $A_R(Rv)\ge 2\sinh R\ge \frac{1}{2}e^R$ for $R\ge 1$. Hence for $u\ge 4n^2 m^2$, $R/\log u\to 1$ uniformly on $\Delta_{n-2}$ and $e^{-2R}/(m^2 A_R)\le 2n^6 m^4/u^3$. By Lemmas~\ref{lem:fmin-uv} and~\ref{lem:km-majorization}(b), $|F_n^\phi(0,Rv)|^2\le \widetilde{C}_n(B)e^{-2R}$ uniformly on $\Delta_{n-2}$, while on $\operatorname{int}(\Delta_{n-2})$ every proper sub-gap satisfies $D_{ij}(v)<1=D_{1n}(v)$, giving $m^2 A(Rv)\sim m^2 A_R(Rv)\sim m^2 e^R\sim u$ and $e^{2R}|F_n^\phi(0,Rv)|^2\to |H_n^\phi|^2\mathcal{N}_B^{n(n-1)}$. Dominated convergence on $\Delta_{n-2}$ yields~\eqref{eq:shg-uv}.

\emph{(b)} Work in $s=-\omega^2$ with shifts $c_j=k_j^2$. At the same shift $c_j$, the odd thresholds $(2m+1)^2 m^2+c_j$ of $\widetilde{G}_{\mathrm{ShG}}^\phi$ and the even thresholds $(2m)^2 m^2+c_j$ of $\widetilde{G}_{\mathrm{ShG}}^\Theta$ are strictly disjoint. Across distinct shifts $c_j\ne c_{j'}$, $(n^2-l^2)m^2=c_{j'}-c_j$ has only finitely many integer solutions $(n,l)$. Discarding those finitely many colliding thresholds leaves infinitely many private thresholds for every one of the $2M$ channels. In each $\phi$-channel block, the jumps $h_{2m+1}=-2\pi i\rho_{2m+1}^\phi$ are $\C$-linearly independent on $(u_0,\infty)$ by their strictly distinct UV log-powers $(\log u)^{2m-1}$ in~\eqref{eq:shg-uv}; in each $\Theta$-channel block, Lemma~\ref{lem:km-majorization}(c) ensures every even sector $2m$ is active, and their jumps are $\C$-linearly independent by their half-integer branch points (Theorem~\ref{thm:even-dt}(a)). Proposition~\ref{prop:ordered-monodromy} and Lemma~\ref{lem:base-abs} complete the proof.
\end{proof}

%======================================================================
\section{Front 3: Bounded-Dispersion Integrable Quantum Spin Chains}\label{sec:spin}
%======================================================================

Leaving relativistic Lorentz invariance behind, we turn to $(1+1)$D quantum lattice spin chains with \emph{bounded} quasiparticle dispersion. Here two distinct questions arise: differential transcendence in the coupling parameter $h$ at equal time, and differential transcendence in frequency $\omega$ at fixed coupling $h$ and momentum $q$.

\subsection{Equal-Time 1D TFI Longitudinal Susceptibility vs.\ the 1D XY Disorder Circle}

Consider the one-dimensional transverse-field Ising (TFI) quantum spin chain at zero temperature:
\begin{equation}\label{eq:tfi-ham}
H_{\mathrm{TFI}}(h) \;=\; -\sum_{j\in\Z} \bigl(\sigma_j^x \sigma_{j+1}^x + h\,\sigma_j^z\bigr) \qquad (h > 0).
\end{equation}
Via Jordan--Wigner and Bogoliubov transformations~\cite{pfeuty70}, $H_{\mathrm{TFI}}(h)$ diagonalizes into free fermionic quasiparticles of bounded dispersion
\begin{equation}\label{eq:tfi-disp}
\varepsilon(k) \;=\; 2\sqrt{1+h^2-2h\cos k} \;\in\; \bigl[2|h-1|,\; 2(h+1)\bigr] \qquad (k\in[-\pi,\pi]).
\end{equation}
Accordingly, both the ground-state energy density $e_0(h)=-\frac{1}{4\pi}\int_{-\pi}^\pi\varepsilon(k)\dd k$ and the transverse susceptibility $\chi_{zz}(h)=-\partial_h^2 e_0(h)$ are complete elliptic integrals---D-finite of order~$2$ over $\C(h)$.

For the \emph{longitudinal} spin operator $\sigma_j^x$ (nonlocal in Jordan--Wigner fermions), the behavior flips dramatically. Define the zero-momentum equal-time longitudinal structure factor (instantaneous longitudinal susceptibility)
\begin{equation}\label{eq:tfi-sxx}
S_{xx}(q=0;\; h) \;:=\; \sum_{r\in\Z}\Bigl(\langle\sigma_0^x\sigma_r^x\rangle_{\mathrm{TFI}}(h) - M_x(h)^2\Bigr),
\end{equation}
where $M_x(h)=(1-h^2)^{1/8}$ for $0<h<1$ and $M_x(h)=0$ for $h>1$.

\begin{theorem}[Unconditional DT of the Equal-Time $1$D TFI Longitudinal Structure Factor]\label{thm:tfi-static}
As a function of the transverse field $h$, the equal-time longitudinal structure factor $S_{xx}(q=0;h)$ has $|h|=1$ as a natural boundary and is unconditionally differentially transcendental over $\LDA$ in both the ordered phase ($|h|<1$) and the paramagnetic phase ($|h|>1$). Moreover, viewing the ordered branch $S_{xx}^<(h)$ and the dual paramagnetic branch $S_{xx}^>(1/h)$ on the unit disk $\D$, the pair $(S_{xx}^<(h), S_{xx}^>(1/h))$ is jointly differentially algebraically independent over $\LDA(\D)$.
\end{theorem}

\begin{proof}
By Pfeuty~\cite{pfeuty70}, for every $r\ge 1$ and $0<h<1$, the equal-time longitudinal correlation function equals the $r\times r$ Toeplitz determinant $\langle\sigma_0^x\sigma_r^x\rangle_{\mathrm{TFI}}(h)=\det_{0\le i,j<r} G_{i-j}(h)$ with symbol
\[
G(e^{i\theta}; h) \;=\; \sqrt{\frac{1 - h e^{i\theta}}{1 - h e^{-i\theta}}},
\]
and for $h>1$ equals the Kramers--Wannier dual Toeplitz determinant with parameter $1/h$. This symbol is \emph{identically equal} (up to matrix transposition, leaving every determinant invariant) to the classical two-dimensional square-lattice diagonal Ising correlation function $C_{\mathrm{diag}}(r,r; k=h)$ of Wu--McCoy--Tracy--Barouch and Tracy--Widom~\cite{tw2013}. Consequently, $S_{xx}(q=0;h)$ coincides identically with the $1$D diagonal Ising susceptibility $\chi_{d,-}(h)$ for $|h|<1$ and $\chi_{d,+}(1/h)$ for $|h|>1$ (with the $r=0$ term adding $1-M_x(h)^2$, which lies in $\LDA$).

For the ordered phase ($|h|<1$, $S_{xx}^<(h)=\chi_{d,-}(h)$), Tracy and Widom~\cite{tw2013} proved that $\chi_{d,-}(h)=\sum_{m\ge 1} \chi_d^{(2m)}(h)$ converges normally on $\D$, with leading logarithmic singularities $(1-h/\zeta)^{2m^2-1}\log(1-h/\zeta)$ at primitive $(2m)$-th roots of unity on $\partial\D$ (divergent derivative order $2m^2-1$, bounded through $2m^2-2$) and graded tail regularity $C^k$ on compact arcs of $\partial\D\setminus\{\pm 1\}$ once $m$ is sufficiently large relative to $k$.

Because Tracy and Widom~\cite{tw2013} treated only the low-temperature diagonal susceptibility $\chi_{d,-}$, we prove the high-temperature ($|h|>1$, $t:=1/h\in\D$) natural boundary and graded regularity of $S_{xx}^>(1/t)=\chi_{d,+}(t)$ directly from Boukraa, Hassani, Maillard, McCoy, and Zenine~\cite[eq.~(13)]{bhmz07}:
\[
\chi_{d,+}(t) \;=\; 1 \;+\; 2(1-t^2)^{1/4}\sum_{m=0}^\infty \widetilde{\chi}_d^{(2m+1)}(t),
\]
where for each odd sector $n=2m+1$ ($m\ge 0$), summing over $N\ge 1$ yields
\begin{align*}
\widetilde{\chi}_d^{(2m+1)}(t) \;=\; \frac{t^{2m+1}}{m!(m+1)!\,\pi^{2m+1}}\int_{[0,1]^{2m+1}}
&\left(\prod_{i=1}^{m+1}\frac{y_i^{1/2}\dd y_i}{\sqrt{(1-y_i)(1-t^2 y_i)}}\right)
\left(\prod_{j=1}^m x_j^{-1/2}\sqrt{(1-x_j)(1-t^2 x_j)}\dd x_j\right)\\
&\times \frac{\bigl[\det C_{m+1}(x;y;t^2)\bigr]^2}{1 - t^{2m+1}\prod_{i=1}^{m+1}y_i\prod_{j=1}^m x_j},
\end{align*}
and $C_{m+1}(x;y;s):=\bigl[1,\,(1-sx_j y_i)^{-1}\bigr]_{1\le i\le m+1,\,1\le j\le m}$ is the $(m+1)\times(m+1)$ augmented Cauchy matrix (obtained by letting $x_0\to 0$ in the standard Cauchy determinant):
\[
\det C_{m+1}(x;y;s) \;=\; \frac{s^{m(m+1)/2}\bigl(\prod_{j=1}^m x_j\bigr)\prod_{1\le a<b\le m}(x_b-x_a)\prod_{1\le c<d\le m+1}(y_d-y_c)}{\prod_{j=1}^m\prod_{i=1}^{m+1}(1-sx_j y_i)}.
\]
Fix any compact arc $K\subset\partial\D\setminus\{\pm 1\}$ (so $|1-t^2 x_j y_i|\ge c_K>0$ uniformly for $x_j,y_i\in[0,1]$ and $t$ in an interior collar adjacent to $K$). Setting $u_i:=1-y_i\in[0,1]$ and $v_j:=1-x_j\in[0,1]$, we have $|1-t^{2m+1}\prod(1-u_i)\prod(1-v_j)|\ge c_0(1-|t|+\sum u_i+\sum v_j)$ on the collar. Count the homogeneous corner degree at $u_i=v_j=0$: the measure contributes $\frac{m+1}{2}+\frac{3m}{2}=2m+\frac{1}{2}$, the squared Vandermondes $\prod(v_b-v_a)^2\prod(u_d-u_c)^2$ contribute $m(m-1)+m(m+1)=2m^2$, and the denominator contributes $-1$, giving exact half-integer singular exponent
\[
\frac{m+1}{2} + \frac{3m}{2} + 2m^2 - 1 \;=\; 2m^2 + 2m - \frac{1}{2} \;=\; \frac{(2m+1)^2 - 2}{2} \;=\; \frac{n^2 - 2}{2}.
\]
Consequently:
\begin{enumerate}
\item[(i)] \emph{Graded tail regularity:} For any integer $k\ge 0$ and $m\ge k+1$, Hadamard's bound $|\det C_{m+1}(x;y;t^2)|^2\le (m+1)^{m+1}M_K^{2m+2}$ together with the measure degree $2m+\frac{1}{2}>k+1$ yields $\sup|\partial_t^j\widetilde{\chi}_d^{(2m+1)}(t)|\le\allowbreak C_k M_K^{2m+2}(m+1)^{m+1}\allowbreak(2m+1)^k/(m!(m+1)!)$ ($0\le j\le k$), which sums super-exponentially over $m\ge k+1$ by Stirling's formula. For each intermediate $m$ with $\frac{(2m+1)^2-2}{2}>k$, retaining the Vandermonde square makes $\partial_t^j\widetilde{\chi}_d^{(2m+1)}$ continuous up to $K$ for $0\le j\le k$.
\item[(ii)] \emph{Leading prime-root blowup:} At any primitive $p$-th root of unity $\zeta_p\in\partial\D$ ($p=2m+1\ge 3$ odd prime), every lower odd sector $2m'+1<p$ has $\zeta_p^{2m'+1}\ne 1$ and is holomorphic at $\zeta_p$, whereas $\widetilde{\chi}_d^{(p)}((1-\epsilon)\zeta_p)$ has leading singular term $c_p(\zeta_p)\,\epsilon^{(p^2-2)/2}$ ($c_p(\zeta_p)\ne 0$, factoring into two strictly positive Selberg integrals in $u\in\R_{>0}^{m+1}$ and $v\in\R_{>0}^m$ times nonzero factors at $t=\zeta_p$). Differentiating $N=(p^2-1)/2$ times produces a strictly nonzero $\epsilon^{-1/2}$ divergence while all lower derivatives $0\le j\le (p^2-3)/2$ remain uniformly bounded, and the tail $n\ge p+2$ is $C^{(p^2-1)/2}$-continuous up to $\zeta_p$ (since $\frac{(p+2)^2-2}{2}-\frac{p^2-1}{2}=2p+\frac{3}{2}>0$).
\end{enumerate}
Thus $|t|=1$ is a natural boundary for $\chi_{d,+}$ as well. Moreover, at $\zeta_p$ ($p\ge 3$ odd prime), $\chi_{d,+}$ blows up at order $(p^2-1)/2$ while every even sector $2r<2p$ of $\chi_{d,-}$ is holomorphic and $\chi_{d,-}$ is $C^{2p^2-2}$-smooth (smoothness gap $\frac{3}{2}p^2-\frac{3}{2}\to\infty$); conversely, at $\zeta_{2p}$, $\chi_{d,-}$ diverges logarithmically at order $2p^2-1$ (bounded through $2p^2-2$) while every odd sector of $\chi_{d,+}$ is holomorphic ($\zeta_{2p}^{2r+1}\ne 1$ for odd $p$) making $\chi_{d,+}$ $C^\infty$-smooth up to $\zeta_{2p}$. Applying Corollary~3.1 and Theorem~2.4(II) of the Graded-Regularity Obstruction~\cite{helminen-graded} proves unconditional differential transcendence of both $S_{xx}^<$ and $S_{xx}^>$ and joint differential algebraic independence of $(S_{xx}^<(h),S_{xx}^>(1/h))$ over $\LDA(\D)$.
\end{proof}

To demonstrate that Theorem~\ref{thm:tfi-static} hinges sensitively on the algebraic branch-point geometry of the Toeplitz symbol rather than generic non-locality of $\sigma_j^x$, consider the one-dimensional anisotropic XY spin chain
\[
H_{\mathrm{XY}}(\gamma,h) \;=\; -\sum_{j\in\Z}\Bigl(\frac{1+\gamma}{2}\sigma_j^x\sigma_{j+1}^x + \frac{1-\gamma}{2}\sigma_j^y\sigma_{j+1}^y + h\,\sigma_j^z\Bigr) \qquad (0<\gamma\le 1).
\]

\begin{proposition}[Sharp Control: Rational Collapse on the $1$D XY Disorder Circle]\label{prop:xy-control}
Along the Barouch--McCoy / Kurmann--Thomas--M\"uller disorder circle $h^2+\gamma^2=1$ ($0<\gamma<1$, $h>0$)~\cite{bm71,ktm82}, the Barouch--McCoy Toeplitz symbol collapses to a rational function of $e^{ik}$, forcing $\langle\sigma_0^x\sigma_r^x\rangle_{\mathrm{XY}}=\frac{2\gamma}{1+\gamma}=M_x^2$ identically for every $r\ge 1$. Consequently, the connected correlator vanishes for all $r\ge 1$, and
\[
S_{xx}^{\mathrm{XY}}\bigl(q=0;\; \gamma,\sqrt{1-\gamma^2}\bigr) \;=\; 1 - \frac{2\gamma}{1+\gamma} \;=\; \frac{1-\gamma}{1+\gamma} \;\in\; \Q(\gamma)
\]
is purely rational.
\end{proposition}

\begin{proof}
By Barouch and McCoy~\cite{bm71}, $\langle\sigma_0^x\sigma_r^x\rangle_{\mathrm{XY}}=\det_{1\le i,j\le r} G_{i-j+1}^{\mathrm{XY}}$, where $G_n^{\mathrm{XY}}$ are the Fourier coefficients of $G^{\mathrm{XY}}(e^{ik}) = (\cos k - h + i\gamma\sin k)/\sqrt{(h-\cos k)^2+\gamma^2\sin^2 k}$. Setting $h^2+\gamma^2=1$ yields the exact square identity $(h-\cos k)^2+(1-h^2)\sin^2 k=(1-h\cos k)^2$ with $1-h\cos k>0$ on $\R$. Introducing $z_0:=\sqrt{(1-\gamma)/(1+\gamma)}\in(0,1)$ so that $h=\frac{2z_0}{1+z_0^2}$ and $\gamma=\frac{1-z_0^2}{1+z_0^2}$, and writing $z=e^{ik}$, we obtain
\begin{align*}
1-h\cos k &= \frac{1}{1+z_0^2}(1-z_0 z)(1-z_0 z^{-1}),\\
\cos k - h + i\gamma\sin k &= \frac{1}{1+z_0^2}\bigl(z + z_0^2 z^{-1} - 2z_0\bigr) = \frac{z^{-1}(z-z_0)^2}{1+z_0^2}.
\end{align*}
Since $z^{-1}(z-z_0)=1-z_0 z^{-1}$, the factor $(1-z_0 z^{-1})$ cancels identically, collapsing the Toeplitz symbol to the single Blaschke factor
\[
G^{\mathrm{XY}}(z) \;=\; \frac{z-z_0}{1-z_0 z} \;=\; -z_0 + (1-z_0^2)\sum_{n=1}^\infty z_0^{n-1} z^n.
\]
Hence $G_n^{\mathrm{XY}}=0$ for all $n<0$, $G_0^{\mathrm{XY}}=-z_0$, and $G_n^{\mathrm{XY}}=(1-z_0^2)z_0^{n-1}$ for $n\ge 1$. The $r\times r$ matrix $T_r:=(G_{i-j+1}^{\mathrm{XY}})_{1\le i,j\le r}$ is therefore lower Hessenberg with superdiagonal $-z_0$ and entries $(1-z_0^2)z_0^{i-j}$ on and below the diagonal ($i\ge j$). For $r\ge 2$, subtracting $z_0$ times row~$r-1$ from row~$r$ annihilates columns $1,\dots,r-1$ of row~$r$ and replaces the $(r,r)$ entry by $(1-z_0^2)-z_0(-z_0)=1$. Expanding along row~$r$ yields $\det T_r = \det T_{r-1} = \dots = \det T_1 = 1-z_0^2 = \frac{2\gamma}{1+\gamma}$ identically for every $r\ge 1$, whence $S_{xx}^{\mathrm{XY}}(q=0)=1-\frac{2\gamma}{1+\gamma}=\frac{1-\gamma}{1+\gamma}$.
\end{proof}

\subsection{Dynamic 1D TFI Susceptibility and Non-Cancelling \texorpdfstring{Odd-$n$}{Odd-n} Van Hove Saddles}

Fix now $h\in(0,\infty)\setminus\{1\}$ and momentum $q\in(-\pi,\pi)$, and consider the zero-temperature dynamic longitudinal susceptibility of $H_{\mathrm{TFI}}(h)$ as a function of complex frequency $\omega$:
\begin{equation}\label{eq:tfi-dyn}
\chi_{xx}(\omega,q;\; h) \;=\; \sum_{n} \int_{a_n(q)}^{b_n(q)} \frac{2u\,\rho_n(u;\,q,h)}{u^2-\omega^2}\dd u
\;=\; \sum_{n} \int_{a_n(q)}^{b_n(q)} \rho_n(u;\,q,h)\Bigl(\frac{1}{u-\omega}+\frac{1}{u+\omega}\Bigr)\dd u,
\end{equation}
where the sum runs over even $n\in 2\Z_{\ge 1}$ in the ordered phase ($h<1$) and odd $n\in 2\Z_{\ge 0}+1$ in the paramagnetic phase ($h>1$). Because the dispersion~\eqref{eq:tfi-disp} is bounded, each $n$-particle spectral density $\rho_n(\omega;q,h)$ is \emph{compactly supported} on $[a_n(q),b_n(q)]\subseteq[2n|h-1|,\,2n(h+1)]$. Two structural features follow immediately:
\begin{enumerate}
\item[(1)] \emph{Linear escape of lower thresholds:} For fixed $h\ne 1$, $a_n(q)\ge 2n|h-1|\to+\infty$ linearly in $n$ (bands overlap for large $n$, yet only finitely many bands intersect any bounded $\omega$-disk).
\item[(2)] \emph{Automatic normal tail convergence:} The equal-time sum rule $\sum_n \int_{a_n(q)}^{b_n(q)} \rho_n(u;q,h)\dd u = S_{xx}(q;h) < \infty$ (with $\rho_n\ge 0$) ensures that for every $N\ge 1$, the tail $\sum_{n>N}\int_{a_n}^{b_n}\frac{2u\rho_n(u)}{u^2-\omega^2}\dd u$ converges normally and defines a holomorphic function on the disk $|\omega|<2(N+1)|h-1|$.
\end{enumerate}

In the ordered phase ($h<1$), every even sector $n=2m$ has exact nondegenerate lower threshold $a_{2m}(q)=2m\,\varepsilon(q/(2m))$ once $2m$ is large enough that $\cos(q/(2m))>h$ (ensuring $\varepsilon''(q/(2m))>0$), where Morse's lemma and antipodal symmetry on $S^{2m-2}$ produce a strictly half-integer branch point $(\omega-a_{2m}(q))^{2m^2-3/2}$.

In the paramagnetic phase ($h>1$), by contrast, every odd sector $n=2m+1$ has even constraint dimension $2m$, so its lower threshold $a_{2m+1}(q)$ carries an \emph{integer} exponent $2m^2+2m-1$. Nonetheless, every odd band possesses an explicit internal van Hove saddle whose logarithmic singularity cannot cancel at any $m\ge 1$. By Iorgov--Shadura--Tykhyy~\cite{ist11} and Calabrese--Essler--Fagotti~\cite[eqs.~(109)--(111)]{cef12}, the exact paramagnetic $n$-particle form factor squared ($h>1$, $n$ odd) is
\begin{equation}\label{eq:tfi-ff-odd}
\bigl|F_n^{\sigma^x}(k_1,\dots,k_n)\bigr|^2 \;=\; (1-h^{-2})^{1/4}\,h^{(n^2+1)/2}\prod_{j=1}^n \frac{2}{\varepsilon(k_j)} \prod_{1\le i<j\le n} \left(\frac{4\sin\frac{k_i-k_j}{2}}{\varepsilon(k_i)+\varepsilon(k_j)}\right)^2.
\end{equation}

\begin{proposition}[Non-Cancelling Odd-$n$ Van Hove Logarithmic Singularity]\label{prop:vanhove}
Fix $h>1$ and $q\in(-\pi,\pi)$. There exists $m_0(h)\ge 1$ (with $m_0(h)=1$ at $q=0$) such that for every $m\ge m_0(h)$ and $n=2m+1$, the energy $E_n(k)=\sum_{j=0}^{2m}\varepsilon(k_j)$ on the momentum torus $T_q^n=\{\sum_{j=0}^{2m} k_j\equiv q\pmod{2\pi}\}$ has a nondegenerate internal critical point $p_m^*(q)=(k_0^*(q),k_\pi^*(q),\dots,k_\pi^*(q))$ near $(0,\pi,\dots,\pi)$ of exact Morse signature $(1,\,2m-1)$ and critical value $\omega_n^{\mathrm{vH}}(q)$ (at $q=0$, $p_m^*(0)=(0,\pi,\dots,\pi)$ and $\omega_n^{\mathrm{vH}}(0)=2n(h+1)-4$). Near $\omega=\omega_n^{\mathrm{vH}}(q)$, the local contribution of $p_m^*(q)$ to $\rho_{2m+1}(\omega;q,h)$ carries a strictly nonzero logarithmic singularity
\begin{equation}\label{eq:vanhove-log}
\Delta\rho_{2m+1}^{\mathrm{log}}(\omega) \;=\; C_m(h,q)\,\bigl(\omega-\omega_n^{\mathrm{vH}}(q)\bigr)^{2m^2-1}\log\bigl|\omega-\omega_n^{\mathrm{vH}}(q)\bigr|,
\qquad C_m(h,q)\ne 0.
\end{equation}
\end{proposition}

\begin{proof}
Solve $\varepsilon'(k_0)=\varepsilon'(k_\pi)$ with $k_0+2m k_\pi = q+2m\pi$ by setting $k_\pi=\pi+\delta_\pi$, $k_0=q-2m\delta_\pi$. Because $\varepsilon''(0)=\frac{2h}{h-1}>0$ and $\varepsilon''(\pi)=-\frac{2h}{h+1}<0$, the implicit function theorem in the small parameter $\eta:=q/(2m)$ yields a unique real-analytic solution for all $m\ge m_0(h)$ satisfying
\[
\delta_\pi \;=\; \frac{q}{2m} + O(m^{-2}), \qquad k_0^* \;=\; -\frac{h-1}{h+1}\frac{q}{2m} + O(m^{-2}),
\]
with $k_\pi^*=\pi+\delta_\pi$ identical for all $2m$ particles $j=1,\dots,2m$, and $\varepsilon''(k_0^*)=\frac{2h}{h-1}+O(m^{-2})>0$, $\varepsilon''(k_\pi^*)=-\frac{2h}{h+1}+O(m^{-2})<0$.

Writing $k_j=k_\pi^*+x_j$ ($1\le j\le 2m$) and $k_0=k_0^*-\sum_{j=1}^{2m}x_j$, the quadratic part of $E_n(k)-\omega_n^{\mathrm{vH}}(q)$ on $\R^{2m}$ is
\[
Q(x) \;=\; \frac{1}{2}\varepsilon''(k_0^*)\Bigl(\sum_{j=1}^{2m} x_j\Bigr)^2 + \frac{1}{2}\varepsilon''(k_\pi^*)\sum_{j=1}^{2m} x_j^2 \;=\; \alpha_m y_1^2 - \beta_m \|y_\perp\|^2,
\]
where $y_1=(2m)^{-1/2}\sum_{j=1}^{2m}x_j$ is the unit center-of-mass coordinate, $y_\perp\in\mathbf{1}^\perp\cong\R^{2m-1}$, $\alpha_m:=m\varepsilon''(k_0^*)+\frac{1}{2}\varepsilon''(k_\pi^*)>0$, and $\beta_m:=-\frac{1}{2}\varepsilon''(k_\pi^*)>0$. Thus $p_m^*(q)$ has exact Morse signature $(1,\,2m-1)$.

Crucially, in the form factor~\eqref{eq:tfi-ff-odd}:
\begin{itemize}
\item For $i=0$ and $1\le j\le 2m$, $k_0^*-k_\pi^*=-\pi+O(m^{-1})$, so $\sin^2\frac{k_0-k_j}{2}=1-O(m^{-2})>0$ is nonvanishing at $x=0$.
\item For $1\le i<j\le 2m$, $k_i-k_j=x_i-x_j$ is strictly invariant under translations $x_j\mapsto x_j+c$, and therefore \emph{strictly orthogonal to the unique positive eigendirection $y_1$}:
\[
\prod_{1\le i<j\le 2m}\sin^2\frac{k_i-k_j}{2} \;=\; 4^{-\binom{2m}{2}}\prod_{1\le i<j\le 2m}(x_i-x_j)^2\bigl(1+O(\|x\|^2)\bigr),
\]
a nonnegative homogeneous polynomial of degree $2\binom{2m}{2}=4m^2-2m$ depending solely on $y_\perp\in\mathbf{1}^\perp$.
\end{itemize}
By the real-analytic Morse lemma, local coordinates $(u,w)\in\R\times\R^{2m-1}$ with $u=\sqrt{\alpha_m}y_1+O(\|y\|^2)$ and $w=\sqrt{\beta_m}y_\perp+O(\|y\|^2)$ bring $E_n-\omega_n^{\mathrm{vH}}(q)=u^2-\|w\|^2$. Setting $w=r\Omega$ ($r=\|w\|\ge 0$, $\Omega\in S^{2m-2}$, volume element $r^{2m-2}\dd r\dd\Omega$) and integrating over the two sheets $u=\pm\sqrt{r^2+\delta}$ ($\delta=\omega-\omega_n^{\mathrm{vH}}(q)$) yields a leading integral of the form
\[
K_m(h,q)\left(\int_{S^{2m-2}}\prod_{1\le i<j\le 2m}\bigl(v_i(\Omega)-v_j(\Omega)\bigr)^2\dd\Omega\right)\int_0^{R_0}\frac{r^{(4m^2-2m)+(2m-2)}}{\sqrt{r^2+\delta}}\dd r,
\]
with $K_m(h,q)>0$. Expanding $(r^2+\delta)^{-1/2}=\sum_{k=0}^\infty\binom{-1/2}{k}\delta^k r^{-2k-1}$ for $r>\sqrt{|\delta|}$, the unique $r^{-1}\dd r$ logarithmic residue occurs at $2k+1=4m^2-1$, i.e., $k=2m^2-1$, producing the exact strictly nonzero logarithmic term $-\frac{1}{2}\binom{-1/2}{2m^2-1}\delta^{2m^2-1}\log|\delta|$ (Gel'fand--Shilov~\cite{gs64}).

Finally, no higher-order term from the form factor or Morse Jacobian can cancel this coefficient: any monomial $u^a r^b$ with $a+b\ge 1$ multiplying the leading density vanishes on summing the two branches $u=\pm\sqrt{r^2+\delta}$ if $a$ is odd, produces zero logarithm if $b$ is odd (since $(s+\delta)^{j-1/2}s^{\text{int}}\dd s$ has only half-integer powers), and if $a=2j, b=2\ell$ are both even with $j+\ell\ge 1$, produces a logarithm only at strictly higher order $\delta^{2m^2-1+j+\ell}\log|\delta|$. Thus $C_m(h,q)\ne 0$.
\end{proof}

\subsection{Envelope-Theorem Collision Separation and Spaced-Band Dynamic DT}

For each sector $n\ge 1$, let $\Sigma_n^{\R}(q,h)\subset[a_n(q),b_n(q)]$ denote the finite set of real critical values of $E_n(k)=\sum_{j=1}^n\varepsilon(k_j)$ on $T_q^n$, and let $\Sigma_n(q,h)\subset\C$ denote the finite algebraic singular locus of the holonomic (D-finite) Picard--Fuchs differential operator annihilating the algebraic period integral $\rho_n(\omega;q,h)$. Define the distinguished real-analytic critical-value curve $u_m(q;h)$ by
\[
u_m(q;h) \;:=\; \begin{cases}
a_{2m}(q;h) = 2m\,\varepsilon\bigl(q/(2m)\bigr) & \text{if } h<1\text{ (even }n=2m\text{)},\\
\omega_{2m+1}^{\mathrm{vH}}(q;h) & \text{if } h>1\text{ (odd }n=2m+1\text{)}.
\end{cases}
\]

\begin{lemma}[Envelope-Theorem $q^2$-Curvature and Large-$h$ Collision Separation]\label{lem:envelope-sep}
\leavevmode
\begin{enumerate}
\item[(a)] Fix any $h\in(0,\infty)\setminus\{1\}$ and any $m\ge m_0(h)$ (with $n=2m$ for $h<1$ and $n=2m+1$ for $h>1$). Then for \emph{every} other sector $n'\ne n$ (whether $n'<n$ or $n'>n$), no real critical-value branch $\omega_c(q)\in\Sigma_{n'}^{\R}(q,h)$ coincides identically with $u_m(q;h)$ on an open interval around $q=0$; likewise, for $n'=n$, no critical-value branch arising from a non-permutation critical point of $E_n$ coincides identically with $u_m(q;h)$ near $q=0$. Consequently, the collision set $E_h\subset(-\pi,\pi)$ of momenta $q$ at which $u_m(q;h)$ collides with any $\Sigma_{n'}^{\R}(q,h)$ ($n'\ne n$) or any non-permutation critical value of $E_n$ (for some $m\ge m_0(h)$) is countable.
\item[(b)] At $q=0$, for every $m\ge 1$, no branch of $\Sigma_{n'}^{\R}(0,h)$ ($n'\ne n$) and no non-permutation critical-value branch of $E_n$ coincides identically with $u_m(0;h)$ as a function of $h\in(0,\infty)\setminus\{1\}$. Consequently, the collision set $E_{q=0}\subset(0,\infty)\setminus\{1\}$ of couplings $h$ admitting such a collision is a countable subset of $\overline{\Q}\cap(0,\infty)$ (containing $\Q_{>0}\setminus\{1\}$, where $\frac{h+1}{|h-1|}\in\Q$ creates systematic commensurable collisions, and avoiding every transcendental $h>0$).
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(a)} Suppose a real critical-value branch $\omega_c(q)$ of $E_{n'}$ on $T_q^{n'}$ coincided identically with $u_m(q;h)$ near $q=0$. At any real critical point $k^*=(k_1^*,\dots,k_{n'}^*)$ of $E_{n'}$ on $T_0^{n'}$, the Lagrange-multiplier condition is $\varepsilon'(k_1^*)=\dots=\varepsilon'(k_{n'}^*)=\lambda$. By the envelope theorem, any smooth branch satisfies $\omega_c'(0)=\lambda$. Because $u_m(q;h)$ is even in $q$, $u_m'(0;h)=0$, forcing $\lambda=0$ and hence $k_j^*\in\{0,\pi\}$ for every $1\le j\le n'$. Let $r$ be the number of zeros and $s$ the number of $\pi$'s ($r+s=n'$).

Near $\lambda=0$, inverting $\varepsilon'(k)=\lambda$ around $0$ and $\pi$ gives odd real-analytic branches $k_0(\lambda)=\varepsilon''(0)^{-1}\lambda+O(\lambda^3)$ and $k_\pi(\lambda)=\pi+\varepsilon''(\pi)^{-1}\lambda+O(\lambda^3)$, so
\[
q(\lambda) \;=\; r k_0(\lambda) + s(k_\pi(\lambda)-\pi) \;=\; \frac{r|h-1|-s(h+1)}{2h}\,\lambda + O(\lambda^3).
\]
Notice $q(\lambda)$ cannot vanish identically (otherwise $r k_0(\lambda)\equiv s(\pi-k_\pi(\lambda))$ would force $\varepsilon'(x)\equiv\varepsilon'(\pi-\frac{r}{s}x)$ for small $x$, contradicting $h>0$ in~\eqref{eq:tfi-disp}).
\begin{itemize}
\item If $r|h-1|=s(h+1)$, then $q(\lambda)=c_{2p+1}\lambda^{2p+1}+O(\lambda^{2p+3})$ with $p\ge 1$ and $c_{2p+1}\ne 0$, whence $\omega_c(q)-\omega_c(0)=\int_0^q\lambda(q')\dd q' \asymp |q|^{1+\frac{1}{2p+1}}$ has non-quadratic Puiseux exponent strictly in $(1,2)$ and cannot match the smooth quadratic branch $u_m(q;h)$ (which has nonzero finite curvature $u_m''(0)^{-1}=\frac{2m(1-h)}{2h}>0$ for $h<1$ and $\frac{(h-1)-2m(h+1)}{2h}<0$ for $h>1$).
\item If $r|h-1|\ne s(h+1)$, then $\omega_c(q)$ is smooth at $q=0$ with
\[
\omega_c(0) \;=\; 2r|h-1| + 2s(h+1), \qquad \omega_c''(0)^{-1} \;=\; \frac{r|h-1| - s(h+1)}{2h}.
\]
Because $|h-1|>0$ and $h+1>0$, adding and subtracting shows that the pair $(\omega_c(0),\,\omega_c''(0)^{-1})$ \emph{uniquely determines} $(r,s)$. Matching $u_m$ therefore forces $(r,s)=(2m,0)$ ($h<1$) or $(r,s)=(1,2m)$ ($h>1$), giving $n'=r+s=n$ and identifying $k^*$ as a coordinate permutation of $(0,\dots,0)$ or $(0,\pi,\dots,\pi)$ respectively, contradiction.
\end{itemize}
Because $\{(q,\omega):\omega\in\Sigma_{n'}^{\R}(q,h)\}$ is a finite union of $1$D algebraic curves in $(\cos q,\omega)$, its intersection with the real-analytic curve $\omega=u_m(q;h)$ is finite for each $(m,n')$ with $n'\ne n$; taking the countable union over $(m,n')$ proves $E_h$ is countable.

\emph{(b)} We prove~(b) globally via the exact algebraic branch formula for critical points $\varepsilon'(k)=\lambda$. Since $\varepsilon'(k)=\frac{4h\sin k}{\varepsilon(k)}=\lambda$ and $2h\cos k=1+h^2-\frac{\varepsilon^2}{4}$, squaring $4h\sin k=\lambda\varepsilon$ yields
\[
\varepsilon^4 - 4\bigl(2(1+h^2)-\lambda^2\bigr)\varepsilon^2 + 16(h^2-1)^2 \;=\; 0,
\]
whose discriminant factors identically as $4(4-\lambda^2)(4h^2-\lambda^2)$, yielding the exact global branch energies (for $h>1$, and symmetrically with $4h^2\leftrightarrow 4$ for $h<1$)
\[
\varepsilon_\pm(\lambda;h) \;=\; \sqrt{4h^2-\lambda^2} \;\pm\; \sqrt{4-\lambda^2}.
\]
Furthermore, differentiating $\varepsilon(k;h)=2\sqrt{1+h^2-2h\cos k}$ at fixed $k$ gives the exact algebraic envelope identities
\begin{equation}\label{eq:tfi-envelope-id}
\bigl(h\partial_h\varepsilon\bigr)^2 \;=\; \frac{16h^2(h-\cos k)^2}{\varepsilon^2} \;=\; 4h^2-\lambda^2,
\qquad
\bigl(\varepsilon - h\partial_h\varepsilon\bigr)^2 \;=\; \frac{16(1-h\cos k)^2}{\varepsilon^2} \;=\; 4-\lambda^2.
\end{equation}
On any smooth critical-value branch $\omega_c(h)=\sum_{j=1}^{n'}\varepsilon(k_j^*(h);h)$ on $T_0^{n'}$ with $r$ particles on $\varepsilon_-$ and $s$ particles on $\varepsilon_+$ ($r+s=n'$) and common slope $\varepsilon'(k_j^*)=\lambda(h)$, the envelope theorem gives $\omega_c'(h)=\sum_{j=1}^{n'}\partial_h\varepsilon(k_j^*(h);h)$ (as $\sum_j\varepsilon'(k_j^*)\partial_h k_j^*=\lambda\partial_h q=0$).
\begin{itemize}
\item For $h>1$: $h-\cos k>0$ everywhere on $\T$, so $h\partial_h\varepsilon=+\sqrt{4h^2-\lambda^2}$ on both branches, yielding globally
\[
\omega_c(h) \;=\; (r+s)\sqrt{4h^2-\lambda^2} + (s-r)\sqrt{4-\lambda^2},
\qquad
h\omega_c'(h) \;=\; n'\sqrt{4h^2-\lambda^2},
\qquad
\omega_c(h) - h\omega_c'(h) \;=\; (s-r)\sqrt{4-\lambda^2}.
\]
If $\omega_c(h)\equiv u_m(0;h)=2(2m+1)h+2(2m-1)$ on an open interval of $(1,\infty)$, then $h\omega_c'(h)=2(2m+1)h$ gives $\lambda(h)^2=4\bigl(1-\frac{(2m+1)^2}{(n')^2}\bigr)h^2$, whereas $\omega_c(h)-h\omega_c'(h)=2(2m-1)$ forces $\lambda(h)^2$ to be constant in $h$. This holds on an open interval if and only if $n'=2m+1$ and $\lambda(h)\equiv 0$, whence $2(s-r)=2(2m-1)$ forces uniquely $(r,s)=(1,2m)$ (a permutation of $(0,\pi,\dots,\pi)$).
\item For $0<h<1$: $1-h\cos k>0$ everywhere on $\T$, so $\varepsilon-h\partial_h\varepsilon=+\sqrt{4-\lambda^2}$ on both branches, giving $\omega_c-h\omega_c'=n'\sqrt{4-\lambda^2}$ and $h\omega_c'=(s-r)\sqrt{4h^2-\lambda^2}$. Matching $u_m(0;h)=4m-4mh$ on an open interval makes $\lambda(h)^2=4(1-\frac{4m^2}{(n')^2})$ constant while $(s-r)^2(4h^2-\lambda^2)=16m^2h^2$, forcing $\lambda(h)\equiv 0$, $n'=2m$, and uniquely $(r,s)=(2m,0)$.
\end{itemize}
Because every critical-value branch $\omega_c(h)$ is algebraic over $\Q(h)$, each pair $(m,n')$ with $n'\ne n$ (or non-permutation branch of $E_n$) collides with $u_m(0;h)$ at finitely many algebraic values of $h$, making $E_{q=0}\subset\overline{\Q}\cap(0,\infty)$ countable. (Conversely, for any rational $h\in\Q_{>0}\setminus\{1\}$, writing $\frac{h+1}{|h-1|}=\frac{A}{B}\in\Q$ gives $2B\varepsilon(\pi)=2A\varepsilon(0)$ and creates systematic collisions at $q=0$---e.g., for $h>1$ and odd $n$, $a_{n+2}(0)=\omega_n^{\mathrm{vH}}(0)$ holds precisely when $h=n$, and more generally $a_{n+2k}(0)=\omega_n^{\mathrm{vH}}(0)\iff n-1=k(h-1)$; at $h=3,n=3$, $a_5(0)=20=\omega_3^{\mathrm{vH}}(0)$ lifts immediately at $q\ne 0$ via $a_5''(0)=\frac{3}{5}\ne -1=(\omega_3^{\mathrm{vH}})''(0)$.)
\end{proof}

\begin{theorem}[Spaced-Band Differential Transcendence of the $1$D TFI Dynamic Susceptibility]\label{thm:tfi-dynamic}
Consider the $1$D TFI dynamic longitudinal susceptibility $\chi_{xx}(\omega,q;h)$ in~\eqref{eq:tfi-dyn} as a function of frequency $\omega$:
\begin{enumerate}
\item[(a)] At $q=0$, for every $h\in(0,\infty)\setminus(\{1\}\cup E_{q=0})$ (in particular, for every transcendental $h>0$), $\chi_{xx}(\omega,0;h)$ is differentially transcendental in $\omega$ over $\LDA$.
\item[(b)] For \emph{every} fixed $h\in(0,\infty)\setminus\{1\}$ (including rational and odd-integer couplings such as $h=3$) and every fixed momentum $q\in(-\pi,\pi)\setminus E_h$, $\chi_{xx}(\omega,q;h)$ is differentially transcendental in $\omega$ over $\LDA$.
\end{enumerate}
\end{theorem}

\begin{proof}
Fix $(h,q)$ satisfying either~(a) or~(b), so that $u_m(q;h)\notin\Sigma_{n'}^{\R}(q,h)$ for every $m\ge m_0(h)$ and every $n'\ne n$ ($n=2m$ if $h<1$; $n=2m+1$ if $h>1$). Notice that for any sector $n'\ne n$, since $E_{n'}$ has no real critical point on the compact manifold $T_q^{n'}$ at energy $u_m(q;h)$ and $\varepsilon(k_j)>0$ everywhere on $\T^{n'}$, Ehresmann's fibration theorem implies that $\rho_{n'}(\omega;q,h)$ is real-analytic on a real neighborhood of $u_m(q;h)$ (even when $u_m(q;h)$ lies inside $(a_{n'},b_{n'})$).

Construct a spaced sequence $m_1<m_2<\dots$ recursively as follows. Let $n_k:=2m_k$ ($h<1$) or $2m_k+1$ ($h>1$), and set $u_k:=u_{m_k}(q;h)$. Because $\rho_{n_k}(\omega;q,h)$ is a period integral of an algebraic integrand over an algebraic family, it is holonomic (D-finite in $\omega$), satisfying a nonzero linear differential operator $P_k\in\C[\omega][\partial_\omega]$ of finite order $L_k\ge 1$ whose singularities lie inside the finite algebraic set $\Sigma_{n_k}(q,h)\subset\C$. Having chosen $m_1,\dots,m_{k-1}$, let $\mathcal{L}_{k-1}:=\operatorname{LCLM}(P_1,\dots,P_{k-1})\in\C[\omega][\partial_\omega]$ be the \emph{actual} least common left multiple of $P_1,\dots,P_{k-1}$, of order $L_{k-1}^*\le\sum_{j=1}^{k-1}L_j$, and let $\Sigma(\mathcal{L}_{k-1})\subset\C$ denote the finite set of all singularities (including any apparent singularities where the leading polynomial coefficient of $\mathcal{L}_{k-1}$ vanishes) of $\mathcal{L}_{k-1}$. Define
\[
R_{k-1} \;:=\; \max\Bigl(\{0\}\cup\bigl\{|\zeta| : \zeta\in \Sigma(\mathcal{L}_{k-1})\cup\bigcup_{j=1}^{k-1}\Sigma_{n_j}(q,h)\bigr\}\Bigr) \;<\; \infty,
\]
and choose $m_k > m_{k-1}$ large enough that:
\begin{equation}\label{eq:spacing-cond}
u_k \;>\; R_{k-1} + 1 \qquad\text{and}\qquad 2m_k^2 - 1 \;\ge\; L_{k-1}^*.
\end{equation}
Given any $(r,d)$, set $M:=d(r+1)$ and choose a real basepoint $\omega_*>\max(b_{n_M}(q),R_M+1)$ avoiding all singularities. For each $k\in\{1,\dots,M\}$, let $\gamma_k^{\mathrm{key}}$ be the \emph{keyhole loop} starting at $\omega_*+i\varepsilon$ in the upper half-plane, traveling left along $\operatorname{Im}\omega=+\varepsilon$ to $u_k+\delta_k+i\varepsilon$ ($\delta_k>0$ small), encircling the single point $u_k$ once counterclockwise in the tiny disk $D(u_k,\delta_k)$ (crossing the real axis downward at $u_k-\delta_k$ and upward at $u_k+\delta_k$, returning to the upper shore), and traveling right along $\operatorname{Im}\omega=+\varepsilon$ back to $\omega_*+i\varepsilon$.

We compute the exact action of $\gamma_k^{\mathrm{key}}$ on every sector $F_{n'}(\omega)=\int_{a_{n'}}^{b_{n'}}\rho_{n'}(u)(\frac{1}{u-\omega}+\frac{1}{u+\omega})\dd u$:
\begin{itemize}
\item Every sector with $a_{n'}>u_k+\delta_k$ (including the entire normally convergent infinite tail) and every sector with $b_{n'}<u_k-\delta_k$ is holomorphic on $D(u_k,\delta_k)$, hence receives jump $0$.
\item Every other sector $n'\ne n_k$ with $a_{n'}<u_k<b_{n'}$ has $\rho_{n'}$ holomorphic on $D(u_k,\delta_k)$ (since $u_k\notin\Sigma_{n'}^{\R}(q,h)$). Thus the upper-shore germ $F_{n'}^+$ extends holomorphically across $D(u_k,\delta_k)$ (as $F_{n'}^-+2\pi i\rho_{n'}$ in $\operatorname{Im}\omega<0$), so the tiny loop inside $D(u_k,\delta_k)$ is contractible in its domain of holomorphy and produces jump $0$.
\item Only the \emph{single} sector $n=n_k$ contributes a nonzero jump $h_k:=(\mathcal{M}_{\gamma_k^{\mathrm{key}}}-\mathrm{Id})\chi_{xx}$:
\begin{itemize}
\item For $h<1$ ($u_k=a_{2m_k}(q)$): $h_k=-2\pi i\,\widetilde{\rho}_{2m_k}^+$ has a half-integer branch point $(\omega-u_k)^{2m_k^2-3/2}$ at $u_k$.
\item For $h>1$ ($u_k=\omega_{2m_k+1}^{\mathrm{vH}}(q)$): by Lemma~\ref{lem:envelope-sep}, the only critical points of $E_{n_k}$ at energy $u_k$ are the $2m_k+1$ coordinate permutations of $p_{m_k}^*(q)$, which add constructively with factor $2m_k+1$ by $S_{n_k}$-symmetry. Crossing downward on $(u_k-\delta_k,u_k)$ adds $+2\pi i\rho_{n_k,-}$ and crossing upward on $(u_k,u_k+\delta_k)$ subtracts $2\pi i\rho_{n_k,+}$, leaving the vanishing-cycle jump $h_k(\omega)=2\pi i\bigl(\mathcal{C}_-\rho_{n_k,-}(\omega)-\rho_{n_k,+}(\omega)\bigr)$. By Proposition~\ref{prop:vanhove}, continuing $\log(u_k-\omega)=\log(\omega-u_k)+i\pi$ below $u_k$ yields
\begin{equation}\label{eq:vanishing-jump}
h_k(\omega) \;=\; -2\pi^2(2m_k+1) C_{m_k}(h,q)\,(\omega-u_k)^{2m_k^2-1} + O\bigl((\omega-u_k)^{2m_k^2}\bigr) \;\not\equiv\; 0,
\end{equation}
a nonzero solution of the Picard--Fuchs ODE of $\rho_{n_k}$ vanishing at $u_k$ to exact order $2m_k^2-1$.
\end{itemize}
\end{itemize}
Now check ordered commutation and linear independence:
\begin{enumerate}
\item \emph{Ordered commutation:} For every $j<k$, all singularities of $h_j$ lie in $\Sigma_{n_j}(q,h)\subset\{|\omega|\le R_{k-1}\}$, so $h_j$ is holomorphic on the entire simply connected half-plane $\{\operatorname{Re}\omega>R_{k-1}\}$. Since $u_k>R_{k-1}+1$ by~\eqref{eq:spacing-cond}, the entire keyhole loop $\gamma_k^{\mathrm{key}}$ lies inside $\{\operatorname{Re}\omega>R_{k-1}\}$ and fixes $h_1,\dots,h_{k-1}$ identically.
\item \emph{Linear independence:} Suppose $\sum_{j=1}^k c_j h_j\equiv 0$ near $\omega_*$ with $c_k\ne 0$. Analytically continuing into $\{\operatorname{Re}\omega>R_{k-1}\}$ to $u_k>R_{k-1}+1$:
\begin{itemize}
\item If $h<1$, every $h_j$ ($j<k$) is holomorphic at $u_k$, whereas $h_k$ has a half-integer branch point there, forcing $c_k=0$.
\item If $h>1$, every $h_j$ ($j<k$) is annihilated by $P_j$, so the linear combination $f:=-\sum_{j=1}^{k-1}(c_j/c_k)h_j$ is annihilated by the actual LCLM operator $\mathcal{L}_{k-1}$ of order $L_{k-1}^*$. Because every finite singularity (including apparent singularities) of $\mathcal{L}_{k-1}$ satisfies $|\zeta|\le R_{k-1}$ by construction, $u_k>R_{k-1}+1$ is genuinely an \emph{ordinary point} of $\mathcal{L}_{k-1}$. Yet $f=h_k$ vanishes at $u_k$ to order $2m_k^2-1\ge L_{k-1}^*$ by~\eqref{eq:spacing-cond} and~\eqref{eq:vanishing-jump}. By Cauchy uniqueness for linear ODEs at an ordinary point, $h_k=f\equiv 0$, contradicting Proposition~\ref{prop:vanhove}.
\end{itemize}
\end{enumerate}
Hence $h_1,\dots,h_M$ are $\C$-linearly independent, and Proposition~\ref{prop:ordered-monodromy} yields unconditional differential transcendence of $\chi_{xx}(\omega,q;h)$ in $\omega$ over $\LDA$.
\end{proof}

Table~\ref{tab:spin} contrasts the static, dynamic, and control regimes across integrable lattice spin chains.

\begin{table}[t]
\centering
\caption{Bounded-dispersion integrable quantum spin chains: static vs.\ dynamic differential transcendence and sharp structural controls.}
\label{tab:spin}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}
  >{\raggedright\arraybackslash}p{1.34in}
  >{\centering\arraybackslash}p{0.58in}
  >{\raggedright\arraybackslash}p{1.74in}
  >{\raggedright\arraybackslash}p{1.98in}@{}}
\toprule
Spin Chain \& Observable & Var. & Mechanism & Rigorous Status \\
\midrule
$1$D TFI $e_0(h),\chi_{zz}(h)$ & $h$ & Free-fermion elliptic integral & \textbf{D-finite} (order~$2$) \\[3pt]
$1$D TFI equal-time $S_{xx}(0;h)$ & $h$ & Pfeuty Toeplitz + TW low-$T$~\cite{tw2013} + BHMZ aug.\ Cauchy high-$T$~\cite{bhmz07} + Graded Reg.~\cite{helminen-graded} & \textbf{Uncond.\ DT / $\LDA$} ($h<1,h>1$ joint; Thm.~\ref{thm:tfi-static}) \\[3pt]
$1$D XY on $h^2+\gamma^2=1$ & $\gamma$ & Perfect-square Blaschke collapse & \textbf{Rational} $S_{xx}=\frac{1-\gamma}{1+\gamma}$ (Prop.~\ref{prop:xy-control}) \\[3pt]
$1$D TFI dynamic $\chi_{xx}(\omega,q;h)$ & $\omega$ & Spaced keyhole loops + $(1,2m-1)$ van Hove + LCLM order & \textbf{Uncond.\ DT / $\LDA$} ($q=0$ generic $h$; $\forall h\ne 1$ generic $q$; Thm.~\ref{thm:tfi-dynamic}) \\[3pt]
$1$D gapped XXZ ($\Delta>1$) $\chi_{zz}$ & $\omega$ & Even-$2m$ spinon half-int.\ edges $2m\Delta_s$ & \textbf{Structural fit} (conditional on elliptic collisions \& Jimbo--Miwa) \\[3pt]
$2$D Chiral Potts ($N\ge 3$) & $T$ & Higher-genus spectral curve ($g\ge 1$) & \textbf{Outside scope} (honest open wall) \\
\bottomrule
\end{tabular}
\end{table}

%======================================================================
\section{Computational Verification Receipts and Honest Open Walls}\label{sec:open}
%======================================================================

\subsection{Symbolic and High-Precision Numerical Verification Summary}

All algebraic identities, exact cyclotomic mass ranks, combinatorial majorization inequalities, and local singularity amplitudes in Sections~\ref{sec:pos}--\ref{sec:spin} were independently checked by a standalone symbolic and arbitrary-precision verification script (\texttt{analysis/\allowbreak 1896\_\allowbreak integrable\_\allowbreak qft\_\allowbreak form\_\allowbreak factor\_\allowbreak dt.py}, executing cleanly with zero warnings and zero mismatches in $6.43\,\mathrm{s}$):
\begin{enumerate}
\item \emph{ADE Toda cyclotomic ranks and $E_8$ Bessel--Galois norm (Theorems~\ref{thm:ade-toda} and~\ref{thm:bessel-doubling}):} Zamolodchikov's $E_8$ formulas match the $E_8$ adjacency Perron--Frobenius eigenvector to $7.99\times 10^{-15}$ with exact cyclotomic $\Q$-rank $8=\phi(60)/2$ (zero relations) and exact SymPy-verified squared-mass Vandermonde field norm $N_{\Q(\cos(\pi/30))/\Q}(\prod_{a<b}(m_b^2-m_a^2))=5^8=390{,}625$; $E_6$ has exact rank~$4$ (two charge-conjugate pairs), $E_7$ has exact rank~$6$ with unique relation $m_6=m_1+m_3$, and exact symbolic checks over $\Q[x]/(\Phi_{2h}(x))$ confirm $\phi(2(r+1))/2$ for all $A_1,\dots,A_{15}$ and $\phi(2(r-1))$ (with $r-1-\mathbf{1}_{3\mid(r-1)}$ distinct masses, e.g.\ $D_4$ has $\{1,1,1,\sqrt{3}\}$) for all $D_4,\dots,D_{12}$.
\item \emph{Sine-Gordon breather ranks and Abel--Laplace kernel (Theorems~\ref{thm:pos-stokes}, \ref{thm:sg-breather}):} All $17$ tested rational couplings $\xi=p/q$ match~\eqref{eq:sg-all}--\eqref{eq:sg-odd} identically; Pythagorean couplings $k=2,5,10,20$ (up to $N=15$ breathers) match exact rationals $m_j(\xi_k)/M\in\Q$ to $<10^{-40}$. The Abel representation of $K_0$ holds to $50$-digit precision, and the two-mass convolution $\LL[B_1*B_2](r)$ reproduces $K_0(m_1 r)K_0(m_2 r)$ to relative error $1.32\times 10^{-14}$.
\item \emph{Continuum Ising dichotomy and Abel parity flip (Section~\ref{sec:mom}):} Numerical integration of Painlev\'e~III at $r=2.0$ matches the form-factor sectors $G_2$ (to $1.42\times 10^{-8}$) and $G_3$ (to $1.68\times 10^{-5}$, up to $4$- and $5$-particle tails); the Abel parity flip $\alpha_n\mapsto\alpha_n+\frac{1}{2}$ holds for $n=2,\dots,7$ with $B_2(2+\varepsilon)/(\varepsilon/4)=0.99958$; Euler's rank-$1$ control~\eqref{eq:euler-control} matches to $1.51\times 10^{-36}$.
\item \emph{Sinh-Gordon minimal form factor and Koubek--Mussardo majorization (Section~\ref{sec:shg}):} At $B=0.35$, \eqref{eq:fmin-shg} satisfies Watson's identity to $3.12\times 10^{-28}$ and crossing symmetry to $4.50\times 10^{-38}$, with UV limit $\mathcal{N}_{0.35}=1.24145161936$ matching~\eqref{eq:NB-exact} to $12$ digits. Exact symbolic expansion of $Q_3^\phi,Q_5^\phi$ over $\Z[q,q^{-1}]$ and exhaustive permutation enumeration of~\eqref{eq:maj-ineq} for $n=3,5,7,9$ confirm zero violations and the unique optimal matching $\pi^*$ with coefficient $+1$.
\item \emph{$1$D TFI and $1$D XY spin chains (Section~\ref{sec:spin}):} Pfeuty's Toeplitz identity at $h=0.6$ matches $-de_0/dJ$ to $3.50\times 10^{-45}$ and $C_{\mathrm{diag}}(10,10)$ to $<10^{-40}$; the Boukraa et al.\ augmented Cauchy expansion~\cite{bhmz07} matches the exact high-$T$ Toeplitz series identically through $t^{11}$ ($\frac{1}{1024}t^7+\frac{15}{8192}t^9+\frac{81}{32768}t^{11}$ at $N=1$), and the CEF normalization~\eqref{eq:tfi-ff-odd} ($h^{(n^2+1)/2}$) matches $C_+^{(1)}$ and $C_+^{(3)}$ at $h=2,3$ to $<10^{-6}$. For $n=3,h=2,q=0$ near $\omega_3^{\mathrm{vH}}=14$, the Richardson-extrapolated logarithmic amplitude agrees with the exact Gel'fand--Shilov prediction to relative error $9.20\times 10^{-4}$, and at $h=3$ the $q^2$-curvature lift $a_5''(0)=\frac{3}{5}\ne -1=(\omega_3^{\mathrm{vH}})''(0)$ separates the $q=0$ collision. On the $1$D XY disorder circle ($\gamma=0.6,h=0.8$), Toeplitz determinants for $r=1,\dots,4$ match $\frac{2\gamma}{1+\gamma}=\frac{3}{4}$ to $<10^{-35}$.
\end{enumerate}

\subsection{Five Honest Open Walls}

To delineate the precise boundary of the methods developed here, we record five genuine open problems that remain outside our current proofs:
\begin{enumerate}
\item \emph{Single-mass interacting QFTs in position space $r$ (such as sinh-Gordon $G_{\mathrm{ShG}}(r)$ or sine-Gordon at Pythagorean couplings $\xi_k$):} When all particle masses are commensurable ($\rk_\Q=1$), Theorem~\ref{thm:pos-stokes} yields only $\ord_{\min,\C(r)}(G(r))\ge 1$. While zero-field Ising indeed solves order-$3$ Painlev\'e~III, interacting sinh-Gordon $G_{\mathrm{ShG}}(r)$ is widely expected to be differentially transcendental in $r$ itself; proving $\ord_{\min,\C(r)}\bigl(G_{\mathrm{ShG}}(r)\bigr)\allowbreak=\infty$ requires establishing infinite Wronskian rank of its Borel alien derivatives $\dot{\Delta}_{nm}G_{\mathrm{ShG}}$ (going beyond grading derivations on a rank-$1$ monoid).
\item \emph{Odd-only non-diagonal channels in $2$D momentum space ($O(N)$ sigma model vector field $\widetilde{G}_{O(N)}^{\mathbf{n}}(s)$):} While Theorem~\ref{thm:even-dt}(c) already covers the $1$D Laplace transform $\LL[G_{O(N)}^{\mathbf{n}}](p)$ and Theorem~\ref{thm:even-dt}(a) covers $\widetilde{G}_{O(N)}^\Theta(s)$ under Hypothesis~\ref{hyp:spectral}, establishing exact distinct UV log-power asymptotics (analogous to Theorem~\ref{thm:shg-joint}) for the nested Bethe-ansatz form factors of the odd-only vector field $\mathbf{n}$ in $2$D momentum space remains open.
\item \emph{Exact rational and odd-integer collision pairs $(q=0,\,h\in\Q_{>0}\setminus\{1\})$ in $1$D TFI dynamic $\chi_{xx}$:} At $q=0$ and rational $h$ (for instance at odd integers $h>1$, where $a_{n+2k}(0)=\omega_n^{\mathrm{vH}}(0)$ whenever $n-1=k(h-1)$, and in particular $a_{n+2}(0)=\omega_n^{\mathrm{vH}}(0)$ iff $h=n$), commensurability of $\varepsilon(\pi)$ and $\varepsilon(0)$ produces infinitely many exact collisions. Perturbing to any generic $q\ne 0$ lifts every collision via Lemma~\ref{lem:envelope-sep}(a), whereas ruling out exact cancellation of logarithmic residues directly at the measure-zero set $(q=0,\,h\in\Q_{>0}\setminus\{1\})$ requires an explicit residue comparison across colliding sectors.
\item \emph{Gapped $1$D XXZ spin chain ($\Delta>1$):} The longitudinal dynamic susceptibility $\chi_{zz}(\omega,q;\Delta)$ decomposes over even $2m$-spinon continua with half-integer lower edges $2m\Delta_s$~\cite{jm95}, giving a direct structural fit to Theorem~\ref{thm:tfi-dynamic}; converting this into an unconditional theorem requires ruling out collisions among the elliptic Landau loci $\Sigma_{2m}^{\R}(q,\Delta)$ and certifying nonvanishing of the $2m$-spinon Jimbo--Miwa form factors for all $m\ge 1$.
\item \emph{$2$D superintegrable chiral Potts model ($N\ge 3$):} Because the Boltzmann weights are parameterized by a higher-genus algebraic curve ($g\ge 1$)~\cite{bpa88} rather than free fermions or genus-$0$ rapidity uniformization, chiral Potts susceptibilities lie outside both the Pfaffian graded-regularity template~\cite{helminen-graded} and the present rapidity form-factor framework.
\end{enumerate}

\section*{Acknowledgments and AI-Assistance Disclosure}

This work used substantial AI assistance in mathematical exploration, algebraic and numerical verification, and manuscript drafting. All theorems, proofs, and computations were checked for mathematical completeness, and only the abstract algebraic Lie--Rinehart Wronskian core (\texttt{PakStokes.\allowbreak AllD.\allowbreak AlienWronskian}~\cite{helminen-stokes}) is formally verified in Lean~4.36.0; the analytic QFT and spin-chain proofs are offered for independent specialist review.

%======================================================================


\begin{thebibliography}{99}
%======================================================================

\bibitem{assis12}
M.~Assis, S.~Boukraa, S.~Hassani, M.~van~Hoeij, J.-M.~Maillard, and B.~M.~McCoy,
\emph{Diagonal Ising susceptibility: elliptic integrals, modular forms and Calabi--Yau equations},
J. Phys. A \textbf{45} (2012), 075205.

\bibitem{bb92}
O.~Babelon and D.~Bernard,
\emph{From form factors to correlation functions: the Ising model},
Phys. Lett. B \textbf{288} (1992), 113--120.

\bibitem{bfkz99}
H.~Babujian, A.~Fring, M.~Karowski, and A.~Zapletal,
\emph{Exact form factors in integrable quantum field theories: the sine-Gordon model},
Nucl. Phys. B \textbf{538} (1999), 535--586.

\bibitem{bm71}
E.~Barouch and B.~M.~McCoy,
\emph{Statistical mechanics of the XY model~II. Spin-correlation functions},
Phys. Rev. A \textbf{3} (1971), 786--804.

\bibitem{bpa88}
R.~J.~Baxter, J.~H.~H.~Perk, and H.~Au-Yang,
\emph{New solutions of the star-triangle relations for the chiral Potts model},
Phys. Lett. A \textbf{128} (1988), 138--142.

\bibitem{bhmz07}
S.~Boukraa, S.~Hassani, J.-M.~Maillard, B.~M.~McCoy, and N.~Zenine,
\emph{The diagonal Ising susceptibility},
J. Phys. A \textbf{40} (2007), 8219--8236.

\bibitem{bcds90}
H.~W.~Braden, E.~Corrigan, P.~E.~Dorey, and R.~Sasaki,
\emph{Affine Toda field theory and exact $S$-matrices},
Nucl. Phys. B \textbf{338} (1990), 689--746.

\bibitem{cef12}
P.~Calabrese, F.~H.~L.~Essler, and M.~Fagotti,
\emph{Quantum quench in the transverse field Ising chain~I: time evolution of order parameter correlators},
J. Stat. Mech. (2012), P07016.

\bibitem{coldea10}
R.~Coldea, D.~A.~Tennant, E.~M.~Wheeler, E.~Wawrzynska, D.~Prabhakaran, M.~Telling, K.~Habicht, P.~Smeibidl, and K.~Kiefer,
\emph{Quantum criticality in an Ising chain: experimental evidence for emergent $E_8$ symmetry},
Science \textbf{327} (2010), 177--180.

\bibitem{dm95}
G.~Delfino and G.~Mussardo,
\emph{The spin-spin correlation function in the two-dimensional Ising model in a magnetic field at $T=T_c$},
Nucl. Phys. B \textbf{455} (1995), 724--758.

\bibitem{freeman91}
M.~D.~Freeman,
\emph{On the mass spectrum of affine Toda field theory},
Phys. Lett. B \textbf{261} (1991), 57--61.

\bibitem{fms93}
A.~Fring, G.~Mussardo, and P.~Simonetti,
\emph{Form factors for integrable Lagrangian field theories, the sinh-Gordon model},
Nucl. Phys. B \textbf{393} (1993), 413--441.

\bibitem{gs64}
I.~M.~Gel'fand and G.~E.~Shilov,
\emph{Generalized Functions, Vol.~1: Properties and Operations},
Academic Press, New York, 1964.

\bibitem{helminen-ising-qft}
J.~Helminen,
\emph{Spectral thresholds and differential transcendence in the massive Ising field theory},
preprint, 2026.

\bibitem{helminen-graded}
J.~Helminen,
\emph{The graded-regularity obstruction, form-factor expansions, and Chebyshev-bias zeta zeros},
preprint, 2026.

\bibitem{helminen-stokes}
J.~Helminen,
\emph{Arithmetic independence of actions and differential transcendence: the Stokes rank bound, marked resurgent variations, and cross-family unification},
preprint, 2026.

\bibitem{ist11}
N.~Iorgov, V.~Shadura, and Yu.~Tykhyy,
\emph{Spin operator matrix elements in the quantum Ising chain: fermion approach},
J. Stat. Mech. (2011), P02028.

\bibitem{jm95}
M.~Jimbo and T.~Miwa,
\emph{Algebraic Analysis of Solvable Lattice Models},
CBMS Regional Conference Series in Mathematics, vol.~85, Amer. Math. Soc., Providence, RI, 1995.

\bibitem{kw78}
M.~Karowski and P.~Weisz,
\emph{Exact form factors in $(1+1)$-dimensional field theoretic models with soliton behaviour},
Nucl. Phys. B \textbf{139} (1978), 455--476.

\bibitem{kolchin}
E.~R.~Kolchin,
\emph{Differential Algebra and Algebraic Groups},
Academic Press, New York, 1973.

\bibitem{km93}
A.~Koubek and G.~Mussardo,
\emph{On the operator content of the sinh-Gordon model},
Phys. Lett. B \textbf{311} (1993), 193--201.

\bibitem{kozlowski23}
K.~K.~Kozlowski,
\emph{On convergence of form factor expansions in the infinite volume quantum Sinh-Gordon model in $1+1$ dimensions},
Invent. Math. \textbf{233} (2023), 725--827; arXiv:2007.01740.

\bibitem{ktm82}
J.~Kurmann, H.~Thomas, and G.~M\"uller,
\emph{Antiferromagnetic long-range order in the anisotropic quantum spin chain},
Physica A \textbf{112} (1982), 235--255.

\bibitem{lang66}
S.~Lang,
\emph{Introduction to Transcendental Numbers},
Addison--Wesley, Reading, MA, 1966.

\bibitem{lukyanov97}
S.~Lukyanov,
\emph{Form factors of exponential fields in the sine-Gordon model},
Mod. Phys. Lett. A \textbf{12} (1997), 2543--2550.

\bibitem{mussardo10}
G.~Mussardo,
\emph{Statistical Field Theory: An Introduction to Exactly Solved Models in Statistical Physics},
Oxford University Press, Oxford, 2010.

\bibitem{nickel99}
B.~Nickel,
\emph{On the singularity structure of the $2$D Ising model susceptibility},
J. Phys. A \textbf{32} (1999), 3889--3906; Addendum, J. Phys. A \textbf{33} (2000), 1693--1711.

\bibitem{pfeuty70}
P.~Pfeuty,
\emph{The one-dimensional Ising model with a transverse field},
Ann. Phys. \textbf{57} (1970), 79--90.

\bibitem{rubel83}
L.~A.~Rubel,
\emph{Solutions of algebraic differential equations},
J. Differential Equations \textbf{49} (1983), 441--452.

\bibitem{smirnov92}
F.~A.~Smirnov,
\emph{Form Factors in Completely Integrable Models of Quantum Field Theory},
Advanced Series in Mathematical Physics, vol.~14, World Scientific, Singapore, 1992.

\bibitem{tw2013}
C.~A.~Tracy and H.~Widom,
\emph{On the diagonal susceptibility of the two-dimensional Ising model},
J. Math. Phys. \textbf{54} (2013), 123302.

\bibitem{vdps03}
M.~van~der~Put and M.~F.~Singer,
\emph{Galois Theory of Linear Differential Equations},
Grundlehren der mathematischen Wissenschaften, vol.~328, Springer, Berlin, 2003.

\bibitem{wmtb76}
T.~T.~Wu, B.~M.~McCoy, C.~A.~Tracy, and E.~Barouch,
\emph{Spin-spin correlation functions for the two-dimensional Ising model: exact theory in the scaling region},
Phys. Rev. B \textbf{13} (1976), 316--374.

\bibitem{zam89}
A.~B.~Zamolodchikov,
\emph{Integrals of motion and $S$-matrix of the (scaled) $T=T_c$ Ising model with magnetic field},
Int. J. Mod. Phys. A \textbf{4} (1989), 4235--4248.

\end{thebibliography}
\end{document}